\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumerate}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tikz-cd}

\definecolor{amslink}{RGB}{18,58,118}
\usepackage[colorlinks=true,linkcolor=amslink,citecolor=amslink,urlcolor=amslink]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\HH}{\mathfrak{H}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\barY}{\overline{Y}}
\newcommand{\barYp}{\overline{Y'}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\psigma}{\boldsymbol{\sigma}}
\newcommand{\ptau}{\boldsymbol{\tau}}
\newcommand{\pnu}{\boldsymbol{\nu}}
\newcommand{\ptheta}{\boldsymbol{\theta}}
\newcommand{\pkappa}{\boldsymbol{\kappa}}
\newcommand{\perdom}{D}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\LB}{L_{\overline B}}
\newcommand{\MB}{M_{\overline B}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\Dcheck}{\check{D}}
\newcommand{\BB}{\mathrm{BB}}
\newcommand{\BBH}{\mathrm{BBH}}
\newcommand{\Ig}{\mathrm{Ig}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\val}{\mathrm{val}}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\free}{\mathrm{free}}
\newcommand{\gp}{\mathrm{gp}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\aug}{\mathrm{aug}}
\newcommand{\fix}{\mathrm{fix}}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\Stein}{Stein}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Sp}{Sp}

\newcommand{\arx}[1]{\texttt{arXiv:#1}}

\title[Projective toroidal completions of period maps]{Projective toroidal completions of period maps:\\
\normalfont\normalsize\itshape Finite descent, adjacent extensions and quintic threefolds}

\date{December 2026}

\begin{document}

\begin{abstract}
A generalized toroidal completion of a period map depends on a compatible subdivision of its local monodromy cones. Given any finite collection of such subdivisions, we construct a common refinement that yields simultaneously a projective completion of the Stein quotient and two projective compactifications of the actual period image. One identifies equal attained nilpotent orbits. The other is a maximal finite descent retaining the boundary functions needed for comparison with the Baily--Borel compactification. Subtracting a single effective rational boundary divisor from a sufficiently large multiple of the extended Griffiths bundle polarizes all three spaces. On every unchanged-weight boundary domain, both the graded pure periods and the adjacent mixed extensions descend to proper algebraic maps on the reduced boundary images. For a prescribed subdivision we give finite descent criteria at neat level. The connected completion is projective, even without neatness, whenever all local monodromy cones have dimension at most two. Finally, for degenerations of smooth quintic threefolds at full level three, we exhibit a complete elliptic curve along which all graded periods remain constant while a moving weight-three adjacent extension contributes an explicit positive degree, and compare it on the same completion with the cuspidal $A_2$ degeneration.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

In a degeneration of polarized pure Hodge structures, rescaling local normal parameters acts on the limiting Hodge filtration $F$ through the exponential $\exp(zN)$ of a local monodromy logarithm $N$. Because $N$ lowers the monodromy weight filtration $W$ by two ($N W_k \subset W_{k-2}$), the induced filtrations on the two-step subquotients $W_k/W_{k-2}$ are independent of local coordinate choices. These invariant data record both the graded pure Hodge structures $\Gr_k^W$ and the \emph{adjacent extensions} in $\operatorname{Ext}^1_{\mathrm{MHS}}(\Gr_k^W, \Gr_{k-1}^W)$ linking consecutive weights. A basic geometric problem is whether one can construct projective compactifications of the period image that retain these adjacent extension data—including their holomorphic and algebraic variation across singular boundary points.

Two recent developments frame this question.
\begin{enumerate}[(1)]
\item \emph{Generalized toroidal completions via nilpotent orbits.} Kato--Nakayama--Usui \cite{KNU} construct spaces of nilpotent orbits using weak fans $\Sigma$. Deng and Tsimerman \cite[Thms.~2.7, 2.8, 5.10]{DT} work with \emph{combinatorial monodromy complexes} (CMCX). A CMCX $\cT$ assigns a local fan $\Sigma_{\cT}(I)$ to each stratum, compatibly with incidences. On a compatible smooth logarithmic modification, contracting the connected components of fibers of the marked nilpotent-orbit datum $[\tau,\cN_{\tau,F}]_\Gamma$ gives a normal compact complex space $X_{\cT}$. Conjecture~2.12 of \cite{DT} asks for a projective choice of such a completion. The passage from the Stein quotient to the actual period image is a separate question raised in \cite[\S2.3.2]{DT}.
\item \emph{Baily--Borel compactifications via the Griffiths bundle.} Bakker, Filipazzi, Mauri and Tsimerman \cite[Thm.~5.2]{BFMT} construct the canonical projective compactification $Y^\BB$ from the ring $B_Y$ of moderate-growth sections of divisible powers of the Griffiths bundle $L_Y$. For a normal variety with a quasi-finite period map of Calabi--Yau type, the further contraction $Y^\BB\to Y^\BBH$ is available under the strict nefness, integrability and torsion combinatorial monodromy hypotheses on the Hodge bundle in \cite[Thm.~5.3 and Rem.~5.4]{BFMT}. The degree of the extended Griffiths bundle $\LB$ along a complete boundary curve on a smooth source $\overline B$ is computed from the graded variations (Lemma~\ref{lem:vertical}). Thus $Y^\BB$ contracts every such curve with fixed graded periods, even if an adjacent extension moves, as in Theorem~\ref{thm:F}.
\end{enumerate}

The purpose of this paper is to bridge these two theories. Let $B$ be a smooth connected complex quasi-projective variety carrying a polarized integral variation of pure Hodge structure $\mathbb V$ of weight $w$. Fix a smooth projective compactification $\widehat{B}$ with simple normal crossings (SNC) boundary $\widehat{B} \setminus B$ along which all local monodromy transformations are unipotent. Write $\perdom$ for the classifying period domain and $\Gamma$ for the actual monodromy group (which need neither be neat nor have finite index in the ambient arithmetic group). Extending the variation across boundary divisors with trivial monodromy gives an open pure locus $V \subset \widehat{B}$ on which the period map is proper onto its closed image $Y = \Phi(V) \subset \Gamma\backslash\perdom$ and admits a Stein factorization
\begin{equation}\label{eq:stein}
V \xrightarrow{\ \Phi'\ } M^+ \xrightarrow{\ f\ } Y = \Phi(V) \subset \Gamma\backslash\perdom, \qquad f \text{ finite}.
\end{equation}
In the notation of \cite[\S2.3]{DT}, applied to the proper period map on $V$, the image $\wp$ is $Y$ and its Stein space $\wp'$ is $M^+$. The normal space $M^+$ retains the finite sheets over the possibly nonnormal reduced image $Y$. Proposition~\ref{prop:openquot} identifies the prescribed interior Stein quotient $M$ with an open subset of $M^+$. If the period map on $B$ is proper, then $V=B$ and $M=M^+$. The inclusion can be strict, as the quintic family in Section~\ref{sec:laza} illustrates.

For a suitable common refinement we construct three projective varieties. The connected completion $X_{\cT}$ retains the Stein sheets. The maximal finite descent $\barY_{\cT}^+$ recovers the actual open image $Y$ with its local rings and maps to $Y^\BB$. The exact orbit image $\barY_{\cT}$ also identifies equal attained boundary orbits. This last identification can lose functions needed for comparison with $Y^\BB$. All three spaces recover the adjacent periods on the reduced images of the relevant boundary domains. When the CMCX is understood, we write $X$, $\barY^+$ and $\barY$ for these three spaces.

\subsection{Comparing the connected completions}\label{subsec:intro-order}

We follow \cite[\S4]{DT}. For a connected stratum $Z_I^*$ of $\widehat B$, the \emph{combinatorial monodromy cone} (CMC) $\psigma_I$ is the image of the coordinate orthant modulo the linear relations among the labelled meridian logarithms. The fan $\Sigma_{\cT}(I)$ of a CMCX $\cT$ has support $\psigma_I$. A marking identifies $\psigma_I$ with the actual monodromy cone $\sigma_I\subset\mathfrak g_\RR$ and each cell $\ptau\in\Sigma_{\cT}(I)$ with a cone $\tau\subset\sigma_I$. We reserve $\Sigma$ without a subscript for a fan or weak fan, as in \cite[\S1.5]{DR}.

On a compatible logarithmic modification $S\to\widehat B$, let $s\in S$ lie over $Z_I^*$. Its combinatorial carrier $\ptau_s$ is the smallest cell of $\Sigma_{\cT}(I)$ whose realization $\tau_s$ contains the meridian logarithms at $s$. For the untwisted flag $F_s\in\Dcheck$ we record, as in \cite[\S1]{DR},
\[
[\tau_s,\cN_{\tau_s,F_s}]_\Gamma,\qquad
  \cN_{\tau_s,F_s}=\exp(\CC\tau_s)F_s\subset\Dcheck.
\]
Contracting the connected components of the fibers of this datum gives the normal compact complex space $X_{\cT}$ compactifying $M^+$. At neat level this is the completion $\overline{\wp}$ of $\wp'$ in \cite[Thm.~2.8]{DT}. We first work with neat $\Gamma$. Sections~\ref{sec:level}--\ref{sec:adjacent-descent} give the finite-level constructions and specify which conclusions hold for general $\Gamma$.

\begin{mainthm}[Order of connected completions]\label{thm:A}
On a fixed initial SNC model $\widehat{B}$, the identity map on $M^+$ extends to a morphism $X_{\cT} \to X_{\cU}$ if and only if $\cT$ refines $\cU$, meaning that $\Sigma_{\cT}(I)$ refines $\Sigma_{\cU}(I)$ for every $I$. When this holds, the extension is unique, proper, and birational with connected fibers. For any two complexes $\cT$ and $\cU$, the completion associated to their common intersection subdivision $\cT \wedge \cU$ is canonically isomorphic to the normalization of the closure of the diagonal $\Delta(M^+) \subset X_{\cT} \times X_{\cU}$. Moreover, every $X_{\cT}$ admits a morphism over $M^+$ to the connected level-zero completion $M_0 = \Stein(\widehat{B} \to Y^\BB)$ defined by the extended Griffiths bundle.
\end{mainthm}

The key ingredient in the converse direction of Theorem~\ref{thm:A} is Lemma~\ref{lem:directions}, which shows that every rational interior direction of a carrier $\tau$ is realized by pure punctured disks passing through a \emph{single} point of $X_{\cT}$ with fixed leading units. Consequently, any wall cutting the interior of a carrier separates limits on one completion that coincide on the other. When the initial SNC models themselves vary, Corollary~\ref{cor:diffcrit} gives the corresponding comparison criterion on a common log resolution.

\subsection{Two compactifications of the actual period image}\label{subsec:intro-descent}

By a \emph{finite descent} of $X_{\cT}$ we mean a finite surjective morphism from $X_{\cT}$ onto a reduced proper compactification $Z$ of $Y$ that restricts to $f : M^+ \to Y$ and satisfies $\pi^{-1}(Y) = M^+$. Any such descent must contract the closure of the pure-period equivalence relation
\[
R = \overline{(M^+ \times_Y M^+)_\red} \subset X_{\cT} \times X_{\cT},
\]
and therefore also the equivalence relation $R^*$ generated by chains in $R$. Finiteness of its classes requires proof (Section~\ref{subsec:closing}). One may also ask to identify \emph{all} boundary points of $X_{\cT}$ having the same $\Gamma$-class of attained marked nilpotent orbit $[\tau, \cN]_\Gamma$, even when approached from unrelated branches of $M^+$.

Near a carrier $\sigma$ the Kato--Nakayama--Usui space $H_\sigma=\Gamma_\sigma\backslash\perdom_\sigma$ supplies an admissible locus. Here $\Gamma_\sigma$ is the translation group of the cone and $\perdom_\sigma$ is the space for its face fan (Section~\ref{subsec:onecone}). We use invariant coordinates in an affine toric variety times a flag slice $\cA_\sigma\times\cS_\sigma$ to study the reduced germs attained by our period map (Section~\ref{sec:charts}). A \emph{finite descent with period charts} admits finite local maps to these slice images. An \emph{exact orbit image} $\barY_{\cT}$ identifies precisely the $E_\orb$-classes and has the local rings of the reduced slice images (Definition~\ref{defn:charts}).

\begin{mainthm}[Finite descent for a prescribed complex]\label{thm:B}
Suppose $\Gamma$ is neat. For a prescribed complex $\cT$ the following criteria govern descent from $X_{\cT}$ to compactifications of $Y$.
\begin{enumerate}[\upshape(i)]
\item A finite descent with period charts exists if and only if, along every local irreducible branch of $R$ approaching from the pure locus, the two central carriers coincide ($\Ad\gamma\,\sigma_1 = \sigma_2$) under the element $\gamma \in \Gamma$ comparing the nearby lifted pure periods. When this condition \eqref{eq:P0} holds, there exists a unique maximal finite descent $\barY_{\cT}^+$ whose fibers are the $R^*$-equivalence classes.
\item When $Y$ is normal, condition \eqref{eq:P0} is equivalent to the existence of \emph{any} finite descent (with or without chart requirements), and also to finiteness of the projections $R \to X_{\cT}$. When $Y$ is nonnormal, existence of an arbitrary proper finite descent is equivalent to \eqref{eq:P0} on the components of $R$ dominating $Y$, together with a finite extension condition on the schematic closure of the conductor (Theorem~\ref{thm:conductor}); the latter conductor condition holds automatically whenever the nonnormal locus of $Y$ has dimension at most one.
\item The exact orbit image $\barY_{\cT}$ exists if and only if the analogous carrier-agreement condition \eqref{eq:Pall} holds across specializations of $E_\orb$-equivalent pairs on all pairs of boundary strata. Whenever $\barY_{\cT}$ exists, condition \eqref{eq:P0} holds as well, and $X_{\cT}$ factors through finite surjections
\begin{equation}\label{eq:tower}
X_{\cT} \xrightarrow{\ \pi_+\ } \barY_{\cT}^+ \longrightarrow \barY_{\cT}.
\end{equation}
Writing $\pi : X_{\cT} \to \barY_{\cT}$ for the composite and $j : Y \hookrightarrow \barY_{\cT}$ for the open immersion,
\[
\barY_{\cT}^+ = \Spec_{\barY_{\cT}}\!\left(j_*\cO_Y \cap \pi_*\cO_{X_{\cT}}\right).
\]
Both $\barY_{\cT}^+$ and $\barY_{\cT}$ restrict to $Y$ with its given (possibly nonnormal) local rings; when $Y$ is normal, $\barY_{\cT}^+$ is the normalization of $\barY_{\cT}$.
\end{enumerate}
\end{mainthm}

Maximality in Theorem~\ref{thm:B}(i) means that $\barY_{\cT}^+$ maps finitely and uniquely under $X_{\cT}$ onto every finite descent, including descents without period charts. The first arrow in \eqref{eq:tower} forgets the finite sheets over $Y$ and retains the boundary functions compatible with that descent. The second imposes the further identifications and local-ring conditions of the exact orbit image. Examples~\ref{ex:double} and~\ref{ex:node} isolate the two arrows in this order. The comparing marking matters in \eqref{eq:P0}. In Section~\ref{subsec:twosheet} we insert a diagonal cusp ray on just one sheet of a double cover of $Y(3)^2$. The limits of equal pure periods $(z,cz)$ fill a dense open subset of an exceptional line on one sheet and give a single point on the other. Taking the closure obstructs every finite descent.

The sheaf intersection defining $\barY_{\cT}^+$ is inspired by \cite[Lem.~5.13]{BFMT}, whose application requires establishing finiteness of $\pi : X_{\cT} \to \barY_{\cT}$ first. To construct matching refinements without assuming a global weak fan $\Sigma$ for $\perdom$, we impose partial linear comparisons between original stratum cones whenever their relative interiors meet after $\Gamma$-transport and admit a common nilpotent-orbit flag. Because every flag attained on a toroidal modification lifts to an orbit flag for the parent cone on $\widehat{B}$, the double-coset finiteness theorem of Deng and Robles \cite[Thm.~2.2]{DR} and an inductive word-closure argument (Lemma~\ref{lem:simultaneous}) produce a finite closed system of cone identifications.

\subsection{Projective refinements and adjacent period maps}\label{subsec:intro-choice}

Following \cite[\S1.1.1]{BFMT}, write $L_B=\bigotimes_p\det F^p$ for the Griffiths bundle and $\LB$ for its canonical Schmid extension. We use additive notation for rational line bundles. On a final smooth SNC model $\overline{B}$, each connected open boundary stratum $D_I^*$ determines an \emph{unchanged-weight domain} $U_I \subset D_I$—the union of $D_I^*$ and all deeper strata in $D_I$ sharing the monodromy weight filtration $W_I$—on which Green, Griffiths and Robles \cite[\S3]{GGR2} define the proper holomorphic \emph{adjacent period map}
\[
\Theta_I : U_I \longrightarrow \Gamma_I \backslash \cM_I^1,
\]
where $\cM_I^1$ classifies mixed Hodge filtrations modulo $\exp$-translations lowering $W_I$ by at least two, and $\Gamma_I \subset \Gamma$ is the \emph{pointwise} centralizer fixing every individual distinguished logarithm $N_i$ ($i \in I$); see \eqref{eq:GGRmaps}. Let $M_0 = \Stein(\overline{B} \to Y^\BB)$ as in \eqref{eq:levelzero}.

\begin{mainthm}[Simultaneous projectivity and adjacent extensions]\label{thm:C}
Assume only that $\widehat{B}$ has unipotent local boundary monodromy (with $\Gamma$ not required to be neat). Any finite collection of complexes on $\widehat{B}$ admits a common refinement $\cT$ enjoying the following simultaneous properties.
\begin{enumerate}[\upshape(i)]
\item All three spaces $X_{\cT}$, $\barY_{\cT}^+$, and $\barY_{\cT}$ in \eqref{eq:tower} exist and are projective varieties. More precisely, there exist a smooth projective compatible logarithmic modification $\overline{B} \to \widehat{B}$ and a single effective rational boundary divisor $E$ on $\overline{B}$ (supported with strictly positive coefficients precisely on the boundary divisors with nonzero monodromy logarithm) such that $-E$ is relatively semiample over $M_0$. For every sufficiently large and divisible integer $d > 0$, the rational line bundle $\cL = d\LB - E$ is semiample on $\overline{B}$,
\begin{equation}\label{eq:proj}
q : \overline{B} \longrightarrow X_{\cT} = \Proj \bigoplus_{m \ge 0} H^0(\overline{B}, mr\cL), \qquad r\cL = q^*H,
\end{equation}
for sufficiently divisible $r > 0$ and an ample line bundle $H$ on $X_{\cT}$, and $\cL$ descends to an ample rational line bundle on each of $X_{\cT}$, $\barY_{\cT}^+$, and $\barY_{\cT}$. For a prescribed quotient $f_B:B\to M$ as in Proposition~\ref{prop:openquot}, $q|_B$ is $f_B$ followed by the open immersions $M\hookrightarrow M^+\hookrightarrow X_{\cT}$.
\item For each of the three contractions $v : \overline{B} \to X_{\cT},\, \barY_{\cT}^+,\, \barY_{\cT}$ and every stratum $I$, the image $v(U_I)$ is locally closed and $\Theta_I$ admits a proper holomorphic factorization
\[
\Theta_I = h_I \circ v|_{U_I}, \qquad h_I : v(U_I)_\red \longrightarrow \Gamma_I \backslash \cM_I^1.
\]
The attained images $Z_{I,1} = \Theta_I(U_I)$ are quasi-projective algebraic varieties, the descended maps $h_I : v(U_I)_\red \to Z_{I,1}$ are algebraic morphisms, and they commute with all unchanged-weight stratum incidences.
\item Given finitely many presentations of the same period image $Y \subset \Gamma\backslash\perdom$, simultaneous refinements $\cT_i$ on the respective sources produce common projective targets $\barY$ and $\barY^+$ independent of the presentation, such that each connected completion $X_{\cT_i}$ is the normalization of $\barY$ in its Stein function field $\CC(M_i^+)$. Moreover, $\barY^+$ admits a canonical projective morphism to $Y^\BB$ extending $\mathrm{id}_Y$ and is realized as the $\Proj$ of the ring of sections of powers of the Griffiths bundle on $Y$ whose pullbacks to $\overline{B}$ vanish to at least the orders prescribed by $E$.
\end{enumerate}
\end{mainthm}

This gives a projective choice in the sense of \cite[Conj.~2.12]{DT}, with a polarization and a common refinement for any finite list of prescribed complexes. The comparison diagram is
\[
\begin{tikzcd}
X_{\cT} \arrow[r, "\pi_+"] \arrow[d] & \barY_{\cT}^+ \arrow[r] \arrow[d] & \barY_{\cT} \\
M_0 \arrow[r, "\nu"] & Y^\BB &
\end{tikzcd}
\]
The map $\barY_{\cT}^+\to Y^\BB$ need not factor through $\barY_{\cT}$ (Example~\ref{ex:node}). Section~\ref{subsec:fourrings} describes the four section rings in the square. A further regular projective toroidal refinement with the pulled-back carrier assignment and divisor preserves the conclusions of Theorem~\ref{thm:C}.

Part~(ii) recovers the \emph{actual} adjacent map on the reduced image. It allows $h_I$ to have positive-dimensional fibers. The Stein factor of the restriction of $v$ and the Stein factor of $\Theta_I$ are compared in Proposition~\ref{prop:twosteins} and Corollary~\ref{cor:criterion}. Requiring the latter Stein map itself to descend is stronger and can fail on every smooth model (Proposition~\ref{prop:twoell}).

We construct $E$ by a rational concave upper hull, using reciprocals $1/\ell_N(U)$ of Lefschetz trace forms across changes of weight filtration (Sections~\ref{sec:lefschetz}--\ref{sec:divisor}). The relatively ample class is $A_X=-D_X$ on $X_{\cT}$ over $M_0$. Its pullback $-E=q^*A_X$ is relatively semiample and has degree zero on curves contracted by $q$. On a resolution and marking cover of a subvariety $Z$ of a level-zero fiber, the contact formula \eqref{eq:contact} expresses $(-E)|_{\widetilde Z}\equiv A_Z+\Delta_Z$. The semipositive form $A_Z$ measures variation of adjacent extensions. The effective divisor $\Delta_Z$ records exactly where the carrier increases. Both terms occur already in genus two.

\subsection{Unrefined complexes, sharpness, and extension criteria}\label{subsec:intro-fixed}

A natural follow-up question is how much of Theorem~\ref{thm:C} already holds for a \emph{prescribed} complex $\cT$ without subdividing its cones.

\begin{mainthm}[Prescribed complexes in low cone dimension]\label{thm:D}
Suppose every local monodromy cone has dimension at most two. For every prescribed complex $\cT$, the connected completion $X_{\cT}$ is projective of the form \eqref{eq:proj}. When the exact orbit charts exist, both finite targets are projective as well. For neat $\Gamma$, condition \eqref{eq:P0} alone suffices for projectivity of $\barY_{\cT}^+$. For general $\Gamma$ the finite-target assertions use the level convention of Section~\ref{subsec:nonneat-prescribed}. The same conclusions hold for simplicial complexes in arbitrary dimension if each cell of dimension at least three changes weight on every facet.

Furthermore, when $\dim \widehat{B} = 2$, every prescribed connected completion $X_{\cT}$ recovers the adjacent period maps $\Theta_I$ on its reduced boundary images. When every local monodromy cone has dimension at most one, all three spaces $X_{\cT}, \barY_{\cT}^+, \barY_{\cT}$ exist unconditionally and recover $\Theta_I$ in arbitrary base dimension.
\end{mainthm}

The following examples explain the dimension restrictions and the limits of the conclusion.
\begin{itemize}
\item \emph{Cone dimension three vs.\ projectivity:} In Section~\ref{subsec:ninecones} we construct a smooth threefold modification of $X(3)^3$ over a single triple cusp (with nine unimodular 3-cones, trivial Stein cover, and neat monodromy) whose connected target $X_{\cT}$ is nonprojective, and repair it projectively with fifteen cones.
\item \emph{Cone dimension two on a threefold vs.\ adjacent maps:} One cannot replace $\dim \widehat{B} = 2$ by cone dimension two for recovering $\Theta_I$. Theorem~\ref{thm:folding} constructs a smooth threefold of cone dimension two (built from a free $\ZZ/7$-quotient of a level-seven genus-three Siegel compactification twisted by an $I_7$ elliptic surface) in which two points of the same boundary prime $E_0$ lie in a single connected limiting fiber of $X_{\cT}$ yet take distinct values under $\Theta_{\{E_0\}}$. Cutting by a very general ample hyperplane produces a smooth surface (Corollary~\ref{cor:cut}) on which $\Theta_I$ descends to $X_{\cT}$ as promised by Theorem~\ref{thm:D}, but fails to descend to $\barY_{\cT}^+$, $\barY_{\cT}$, or any Hausdorff compactification of the actual period image receiving that unmodified surface continuously; a barycentric subdivision repairs both phenomena.
\item \emph{Limits on discarding higher-order parameters:} Even when $\Theta_I$ descends to a proper morphism $h_I : v(U_I)_\red \to Z_{I,1}$, one cannot in general collapse $v(U_I)$ onto $Z_{I,1}$ (or even a finite cover thereof) simultaneously on all strata: Theorem~\ref{thm:nogo}(ii) proves that on $\cA_2(n)$ ($n \ge 3$), retaining the moving elliptic extensions on rank-one boundary strata forces every projective completion to map some constant-$\Theta_K$ rank-two stratum onto a positive-dimensional locus. Section~\ref{sec:surface-direct} also gives a direct Hodge-index intersection-matrix proof on surfaces and compares \cite[Thm.~1.12]{GGR3} with equal-ray-order obstructions (Example~\ref{ex:equalray}).
\end{itemize}

Once a projective target $\barY = \barY_{\cT}$ from Theorem~\ref{thm:C} is fixed, test maps into $Y$ obey a precise cone-and-orbit extension criterion generalizing Borel's extension theorem \cite[Thm.~5.5]{BFMT}.

\begin{mainthm}[Extension to a fixed target]\label{thm:E}
Fix $\barY=\barY_{\cT}$, $\barY^+=\barY_{\cT}^+$ and $X_{\cT}$ as in Theorem~\ref{thm:C}. Let $\psi$ be a period map into $Y$ on the complement of an SNC divisor in a smooth complex manifold, with markings modulo $\Gamma$. Write $T_i\in\Gamma$ for the unipotent meridians, $B_i=\log T_i\in\mathfrak g_{\QQ}$ for their nilpotent logarithms and $F_*$ for the untwisted limiting flag at a boundary point.
\begin{enumerate}[\upshape(i)]
\item The map $\psi$ extends holomorphically across the boundary point to $\barY$ if and only if, in some $\Gamma$-marking, there exists an attained pair $(\tau, \cN)$ of $\barY$ satisfying
\[
B_i \in \tau \text{ for all } i, \qquad \sum_i B_i \in \tau^\circ, \qquad F_* \in \cN.
\]
The exact same criterion governs holomorphic extension to $\barY^+$ and, for any given open lift to $M^+$, extension to $X_{\cT}$.
\item On a smooth projective test source with SNC boundary, a projective logarithmic modification suffices to extend $\psi$ to $\barY$ and to $\barY^+$. For any given lift on the open to $M^+$, the same modification extends that lift to $X_{\cT}$.
\item For fixed $Y \subset \Gamma\backslash\perdom$, any finite list of completions $\barY_i, \barY_i^+$ produced by Theorem~\ref{thm:C} (even from different presentations) is dominated over $\mathrm{id}_Y$ by projective birational morphisms $\barY_* \to \barY_i$ and $\barY_*^+ \to \barY_i^+$ from a common Theorem~\ref{thm:C} construction.
\end{enumerate}
\end{mainthm}

\subsection{Two degenerations of quintic threefolds}\label{subsec:intro-quintics}

For the coarse moduli space $\cQ$ of smooth quintic threefolds in $\PP^4$, the Griffiths bundle defines the Baily--Borel compactification $\cQ^\BB$ and the top Hodge line defines the Hodge compactification $\cQ^\BBH$ studied in \cite[\S7.3.2]{BFMT}. Working on a connected component $B$ of the full symplectic level-three cover of the parameter space of smooth quintic equations—whose GIT quotient $\cQ_3 = B // \PGL_5$ is the prescribed interior quotient $M$ of Proposition~\ref{prop:openquot}—we write $\LB$ and $\MB=\overline{F^3}$ for the corresponding Schmid extensions on $\overline B$. Theorem~\ref{thm:C} yields a comparison tower \eqref{eq:quintictower}
\[
X_{\cT} \longrightarrow M_0 \simeq \cQ_3^\BB \xrightarrow{\ \text{finite}\ } \cQ^\BB \longrightarrow \cQ^\BBH
\]
requiring no global Torelli theorem for quintic threefolds.

In the degeneration $lq_4 = tf_5$ of a smooth quintic to a hyperplane $L_0$ and a smooth quartic threefold $T_4$ meeting along a quartic K3 surface $S = L_0 \cap T_4$ with smoothing curve $C = \{f_5|_S = 0\} \in |\cO_S(5)|$ of genus $51$, the generic boundary image dimensions in $(\cQ^\BBH, \cQ^\BB, X_{\cT})$ are $(19, 49, 49)$ when one smoothing curve is chosen algebraically per pair $(T_4, L_0)$, and $(19, 100, 100)$ when $C$ varies freely in $|\cO_S(5)|$ (Proposition~\ref{prop:tyurin}). Two complete genus-one curves map to the same level-three completion. The first embeds by its adjacent periods. For the second we compute degrees on the parameter cover.

\begin{mainthm}[Complete curves in a single quintic completion]\label{thm:F}
At full symplectic level three, for each sufficiently large $k$ divisible by $3$, one can choose $(X_{\cT},\barY_{\cT}^+,\barY_{\cT},E)$ in Theorem~\ref{thm:C} for the global quintic family so that both assertions below hold simultaneously. The choice of boundary orders may depend on $k$.
\begin{enumerate}[\upshape(i)]
\item \emph{(Moving adjacent extension over fixed graded periods.)} Fixing a very general pair $(T_4, L_0)$ and degenerating the smoothing curve $C$ to an integral tacnodal curve resolved by attaching a fixed elliptic bridge $A$ at two points whose difference $p - o \in A$ varies, the normalized boundary locus $G_k$ on the surface $lq_4 = s^{21k}f_{s,p}$ embeds as a smooth complete elliptic curve ($G_k \to A$ isomorphic to $[3] : A \to A$) inside $\overline{B}$, $X_{\cT}$, $\barY_{\cT}^+$, $\barY_{\cT}$, and the adjacent period image $Z_{I,1}$. Both $\cQ^\BB$ and $\cQ^\BBH$ contract $G_k$ to a point, whereas on $\overline{B}$
\[
(d\LB - E) \cdot g(G_k) = 9k > 0.
\]
\item \emph{(Moving pure elliptic summand in the $A_2$ cuspidal family.)} In Laza's family \eqref{eq:laza} degenerating to a central quintic with an isolated $A_2$ cusp and varying slope parameter $m \in \PP^1_m$, the limiting weight-three Hodge structure is pure with a varying elliptic vanishing summand $H^1(E_m)(-1)$. At level three, the normalized completed slope cover $C_m \to \PP^1_m$ is a $\PSL_2(\mathbb{F}_3)$ Galois cover of degree $12$ and genus $1$ on which $\deg_{C_m}\MB = 0$, $\deg_{C_m}\LB = 6$, and $\deg_{C_m}(d\LB - E)$ is given explicitly by the twelve root-collision terms in \eqref{eq:slopedeg3}.
\end{enumerate}
\end{mainthm}

Notice that the degree $9k$ in Theorem~\ref{thm:F}(i) is intrinsic to the embedded elliptic curve in $X_{\cT}, \barY_{\cT}^+, \barY_{\cT}$ (since the adjacent period map $\Theta_I$ already separates the nine residual level-three bridge markings), whereas the degrees in Theorem~\ref{thm:F}(ii) are evaluated on the $\PSL_2(\mathbb{F}_3)$ slope cover $C_m$ prior to any finite quotient. Section~\ref{sec:bridge} and Section~\ref{sec:laza} establish the corresponding prime-level formulas for every odd prime $\ell$.

\subsection*{Organization of the paper}
Part~\ref{part:I} (Sections~\ref{sec:complex}--\ref{sec:obstructions}) establishes the refinement order on connected completions (Theorem~\ref{thm:A}), constructs local holomorphic KNU slices and valuative cardinality bounds, proves the descent criteria of Theorem~\ref{thm:B} (via Galois closures in Section~\ref{sec:galois} and Temkin--Tyomkin Ferrand pushouts on nonnormal conductors in Section~\ref{sec:conductor}), proves simultaneous cone subdivision via Deng--Robles double cosets (Section~\ref{sec:comparisons}), and presents the counterexamples and repairs of Section~\ref{sec:obstructions}. Part~\ref{part:II} (Sections~\ref{sec:boundarymaps}--\ref{sec:ampleness}) develops the positivity and rigidity theory: Lefschetz determinant concavity and multi-variable $\SL_2$-orbit continuity (Section~\ref{sec:lefschetz}), the rational upper-hull boundary divisor $E$ (Section~\ref{sec:divisor}), the BCH contact formula and drop-$k$ curve rigidity (Section~\ref{sec:contact}), and relative ampleness on algebraic spaces (Section~\ref{sec:ampleness}), proving the projectivity statements of Theorems~\ref{thm:C} and~\ref{thm:D}. Part~\ref{part:III} (Sections~\ref{sec:presentations}--\ref{sec:folding}) proves presentation independence (Section~\ref{sec:presentations}), removes the neatness assumption via normal neat covers (Section~\ref{sec:level}), proves algebraic descent of $\Theta_I$ onto $v(U_I)_\red$ via mixed o-minimal GAGA (Section~\ref{sec:adjacent-descent}), and constructs the level-seven genus-three / $I_7$ elliptic threefold counterexample (Section~\ref{sec:folding}). Part~\ref{part:IV} (Sections~\ref{sec:rings}--\ref{sec:discard}) establishes the Baily--Borel section-ring description $\barY_{\cT}^+ = \Proj R_h(Y)$ (Section~\ref{sec:rings}), the cone and disk extension theorems proving Theorem~\ref{thm:E} (Section~\ref{sec:extension}), and the information-loss obstructions on $\cA_2(n)$ and $X(7)^2 \times A$ (Section~\ref{sec:discard}). Finally, Part~\ref{part:V} (Sections~\ref{sec:tyurin}--\ref{sec:laza}) analyzes the two degenerations of quintic threefolds and proves Theorem~\ref{thm:F}.

\medskip
\noindent\textbf{Reading paths.} Readers primarily interested in finite descent for a fixed model may go directly from Section~\ref{sec:charts} to Theorem~\ref{thm:galois} (normal $Y$) and Theorem~\ref{thm:conductor} (nonnormal $Y$). For a self-contained route to projectivity in cone dimension at most two, combine Lemma~\ref{lem:strict}, Section~\ref{subsec:prescribed-walls}, the contact formula \eqref{eq:contact}, and Proposition~\ref{prop:ample}. Readers interested directly in the quintic threefold geometry may enter Part~\ref{part:V} using only the notation of \eqref{eq:tower}, \eqref{eq:GGRmaps}, and \eqref{eq:quintictower}.

\medskip
\noindent\begin{minipage}{\linewidth}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Notation} & \textbf{Meaning} & \textbf{Reference}\\
\midrule
$\Sigma,\ \perdom_\Sigma$ & Weak fan and nilpotent-orbit space & \cite[\S1.5]{DR}\\
$\cT,\ \Sigma_{\cT}(I)$ & CMCX and its local fan at $Z_I^*$ & \cite[\S4]{DT}\\
$\psigma_I,\ \ptau$ & Combinatorial cone and a cell of its subdivision & \S\ref{subsec:carriers}\\
$\sigma_I,\ \tau$ & Realizations $\iota_I(\psigma_I),\ \iota_I(\ptau)$ in $\mathfrak g_\RR$ & \S\ref{subsec:carriers}\\
$\cN_{\tau,F}$ & Nilpotent orbit $\exp(\CC\tau)F$ & \cite[\S1]{DR}\\
$Y,\ M^+,\ X_{\cT}$ & $\wp,\ \wp',\ \overline{\wp}$ for the proper map on $V$ at neat level & \cite[\S2.3]{DT}\\
$\barY_{\cT}^+,\ \barY_{\cT}$ & Maximal finite descent and exact orbit image & \S\ref{subsec:intro-descent}\\
$\LB,\ \MB$ & Extended Griffiths and Calabi--Yau Hodge bundles & \cite[\S5]{BFMT}\\
\bottomrule
\end{tabular*}
\end{minipage}\par

\part{Connected completions and finite descent}\label{part:I}

\section{How a complex determines the connected quotient}\label{sec:complex}

Write $w$ for the weight of the polarized integral variation of Hodge structure on $B$. Throughout this paper, all polyhedral complexes on logarithmic parameter spaces are finite on each labelled chart, rational, and conical.

\subsection{Boundary conventions}\label{subsec:conventions}

We use rational monodromy logarithms $N_i = \log T_i$ of positively oriented meridians around the boundary components of $\widehat{B}$, without a factor of $2\pi\mathrm{i}$. For any rational cone $\sigma$, we write $\QQ\sigma$, $\RR\sigma$, and $\CC\sigma$ for its respective linear spans, and $\sigma^\circ$ for its relative interior. We use closed real cones with their rational structures. Thus the positive rational span used in \cite[\S1]{DR} corresponds to the rational points of $\sigma^\circ$. By Schmid's nilpotent orbit theorem \cite[Thms.~4.9 and~4.12]{Sch}, in a flat marking over a punctured coordinate chart where the boundary is cut out by $t_1 \cdots t_a = 0$, any local lift of the period map takes the untwisted form
\begin{equation}\label{eq:untwist}
\widetilde{\Phi}(t,z) = \exp\!\left(\sum_{i=1}^a \frac{\log t_i}{2\pi\mathrm{i}}\,N_i\right) F(t,z),
\end{equation}
where $F$ is holomorphic into the compact dual $\Dcheck$. Specializing to a boundary stratum removes precisely the exponential factors corresponding to the coordinates vanishing along that stratum, so the resulting limiting flag is well defined up to the action of $\exp$ of the complex span of those vanishing logarithms. In particular, pulling back \eqref{eq:untwist} under a toroidal substitution of monomials times nonvanishing units pulls back the canonical Schmid extensions.

We index the connected components of every boundary stratum separately. Write $Z_I^*$ for such a stratum on $\widehat B$ and $Z_I$ for its closure. Fix a marked fiber $(V_\ZZ,Q)$ of $\mathbb V$ and write $\mathfrak g_\QQ$ for the Lie algebra of infinitesimal isometries of $(V_\QQ,Q)$. For $Z_I^*$, its local monodromy cone and centered monodromy weight filtration are
\[
\sigma_I = \sum_{i \in I} \RR_{\ge 0} N_i, \qquad W_I = W(N)[-w] \quad (N \in \sigma_I^\circ),
\]
where $W(N)$ on the right is centered at zero. Hereafter we write $W(N)$ for the filtration centered at $w$ on the underlying Hodge representation, and for the filtration centered at zero on its endomorphism algebra. By Cattani and Kaplan \cite[Thm.~3.3]{CK}, $W(N)$ is independent of $N \in \sigma_I^\circ$, and every generator $N_i$ ($i \in I$) lowers $W_I$ by two. In particular, each cone $\sigma_I$ is sharp ($\sigma_I \cap (-\sigma_I) = \{0\}$): any nontrivial nonnegative relation $\sum c_i N_i = 0$ would place $0$ in the relative interior of the face spanned by its positive support, forcing the associated weight filtration to be pure of weight $w$ and hence every summand with $c_i > 0$ to vanish. Boundary divisors with $N_i = 0$ are permitted.

\subsection{Combinatorial cones, carriers and connected limiting fibers}\label{subsec:carriers}

Let $\epsilon_i$ denote the $i$th coordinate vector. Following \cite[Defs.~4.1--4.4]{DT}, form the linear map and the quotient
\[
\lambda_I:\QQ^I\longrightarrow\mathfrak g_\QQ,\quad
 \epsilon_i\longmapsto N_i,\qquad
 p_I:\QQ^I\twoheadrightarrow\QQ^I/\ker\lambda_I.
\]
The kernel depends only on the labelled stratum, since a change of marking conjugates all $N_i$ simultaneously. After extension to $\RR$ we obtain the CMC and its marked realization
\[
 \psigma_I=p_I(\RR_{\ge0}^I),\qquad
 \iota_I:\psigma_I\xrightarrow{\ \sim\ }\sigma_I,\qquad
 \iota_I(p_I(a))=\lambda_I(a)=\sum_{i\in I}a_iN_i .
\]
For an incidence $Z_I\subset Z_{I'}$ the coordinate inclusion induces the adjacency map $\xi_{I,I'}:\psigma_{I'}\hookrightarrow\psigma_I$, since $\ker\lambda_{I'}=\QQ^{I'}\cap\ker\lambda_I$ in compatible markings. The image need not be a face of $\psigma_I$.

A \emph{combinatorial monodromy complex} $\cT$ assigns to each $I$ a rational fan $\Sigma_{\cT}(I)$ supported on $\psigma_I$. Each $\xi_{I,I'}$ must identify $\Sigma_{\cT}(I')$ with a subfan of $\Sigma_{\cT}(I)$. For $b\in Z_I^*$ we also write $\psigma_b=\psigma_I$ and $\Sigma_{\cT}(b)=\Sigma_{\cT}(I)$. We write $\ptau$ for a cell of this fan and $\tau=\iota_I(\ptau)$ for its realization. A change of marking acts by $\Ad\gamma$ on $\tau$ and leaves $\ptau$ unchanged. The collection of all marked realizations need not be a weak fan.

Let $S\to\widehat B$ be a smooth compatible toroidal modification as in \cite[Def.~4.10 and Thm.~4.12]{DT}. At $s\in S$ on a stratum $J$ over $Z_I^*$, write $\psigma_J$ for the CMC on $S$. The contact orders of the old equations along the new branches induce the descent map $\eta_{I,J}:\psigma_J\hookrightarrow\psigma_I$. Indeed the contact matrix sends each coordinate vector to its vector of orders, and composing with $\lambda_I$ gives $\lambda_J$ by \eqref{eq:untwist}. Compatibility singles out the \emph{carrier}
\[
 \ptau_s\in\Sigma_{\cT}(I),\qquad
 \eta_{I,J}(\psigma_J^\circ)\subset\ptau_s^\circ,\qquad
 \tau_s=\iota_I(\ptau_s).
\]
In particular $\sigma_J^\circ\subset\tau_s^\circ$ in compatible markings, even when $\RR\sigma_J\subsetneq\RR\tau_s$. Nearby carriers are faces of $\tau_s$. If $F_s\in\Dcheck$ is the untwisted flag at $s$, the marked pair is
\begin{equation}\label{eq:pair}
\mathfrak{p}_{\cT}(s)=(\tau_s,\cN_s),\qquad
 \cN_s=\cN_{\tau_s,F_s}=\exp(\CC\tau_s)F_s,
\end{equation}
with $\Gamma$ acting simultaneously on both entries. In a pair $(\tau,\cN)$ we suppress the subscripts on $\cN_{\tau,F}$ when the orbit is specified. The flag may be replaced by any point of this orbit.

Whenever finitely many complexes on $\widehat{B}$ are compared simultaneously, we may pass to a common smooth projective compatible modification $S \to \widehat{B}$ as follows. Extend the finitely many rational linear equations defining the inverse images $p_I^{-1}(\ptau)$ of the cells in the corresponding orthants to the ambient space indexed by all boundary primes of $\widehat{B}$ (assigning coefficient zero to absent primes), and cut each orthant by all restricted hyperplanes; equivalently, blow up the product of the two-generator monomial ideals formed from the positive and negative parts of the cleared integral equations and normalize. This blowup is projective (its walls coincide with the linearity domains of the sum of absolute values of the defining forms), and a further regular projective refinement exists by \cite[Chs.~I--II]{KKMS}. Any previously chosen toroidal source modifications are dominated in the same way by including their defining walls.

By \cite[Lem.~5.2, Defs.~5.4, 5.8 and Thm.~5.10]{DT}, contracting the \emph{connected limiting fibers} (CLFs) on $S$ yields a proper holomorphic surjection onto a normal compact complex space,
\[
q_{\cT} : S \longrightarrow X_{\cT}, \qquad (q_{\cT})_*\cO_S = \cO_{X_{\cT}}.
\]
In terms of the marked datum \eqref{eq:pair}, a CLF is characterized by locally constant continuation of $(\tau_s, \cN_s)$ across stratum incidences preserving the carrier: indeed, the local Kato--Nakayama--Usui values in the nilpotent cone closures of \cite{DT} record $(\tau_s, \cN_s)$ modulo the local neighborhood monodromy, so any connected fiber germ assumes at most countably many marked orbit values in a locally separated slice (such as \eqref{eq:sliceformula} below) and is therefore constant. Conversely, on any connected reduced compact analytic subspace $C \subset S$ along which the $\Gamma$-class $[\mathfrak{p}_{\cT}]_\Gamma$ is constant, constancy of $\dim \tau_s$ and the face specialization property force $\tau_s$ to remain locally constant, after which countability on each local branch again forces $\cN_s$ to be locally constant; analytic continuation along paths then places $C$ inside a single CLF. Thus, for every connected compact analytic subspace $C \subset S$,
\begin{equation}\label{eq:rule}
q_{\cT}(C) \text{ is a single point} \quad \Longleftrightarrow \quad [\mathfrak{p}_{\cT}]_\Gamma \text{ is constant on } C.
\end{equation}
Notice that local neighborhood monodromy enters only through path continuation; one never equates local neighborhood orbits globally with $\Gamma$-orbits.

Passing to any further regular toroidal modification $S' \to S$ pulls back $\mathfrak{p}_{\cT}$ via monomial-times-unit substitutions in \eqref{eq:untwist}: the new local logarithms have positive sum in $\tau_s^\circ$, the unit logarithms lie in $\CC\tau_s$, and preimages of CLFs remain connected because $S' \to S$ is proper with connected fibers. By \eqref{eq:rule} and the Stein sheaf identity, $X_{\cT}$ (together with its structure sheaf) is independent of the choice of compatible smooth source $S$. Over the zero-carrier locus, $X_{\cT}$ restricts to the normal Stein space $M^+$ of \eqref{eq:stein}, unaffected by blowups along trivial-monodromy strata.

\subsection{Realizing all interior directions through a single point}\label{subsec:directions}

\begin{lem}\label{lem:directions}
Fix $x \in X_{\cT}$ with marked pair $(\tau, \cN)$ and $\tau \neq 0$. On any compatible smooth source $S$, every rational direction in $\tau^\circ$ is realized (up to positive integral scaling) as the meridian logarithm of a holomorphic disk through $x$ whose punctured part lies in the pure locus, read in the marking of $(\tau, \cN)$. Over a fixed point $b$ on the initial stratum of $\widehat{B}$, the leading coordinate units of the disk may be held constant across all such directions.
\end{lem}

\begin{proof}
Choose $s \in q_{\cT}^{-1}(x)$ lying over $b \in \widehat{B}$. In initial boundary coordinates $(t_i)$ at $b$, the toric cone of $S$ corresponding to the stratum of $s$ contains an integral vector with strictly positive coordinates in every $t_i$, yielding an arc $t_i(z) = c_i z^{a_i}$ ($a_i > 0$). Because the torus acts transitively on the toric stratum of $s$, we may choose $c = (c_i) \in (\CC^*)^I$ so that this arc limits to $s$ at $z = 0$ while holding the tangential coordinates along the stratum of $b$ fixed. Fixing branches of $\log c_i$, the untwisted limit prior to quotienting by $\exp(\CC\tau)$ is
\[
F_c = \exp\!\left(\sum_{i \in I} \frac{\log c_i}{2\pi\mathrm{i}}\,N_i\right) F_b.
\]

The carrier $\ptau$ contains a point of $\psigma_I^\circ$ in its relative interior, since the original coordinates all have positive orders on the arc. Every face of $\psigma_I$ is a union of cells of $\Sigma_{\cT}(I)$. Thus $\ptau^\circ\subset\psigma_I^\circ$ and $\tau^\circ\subset\sigma_I^\circ$. Every rational vector in $\tau^\circ$ therefore lifts under $\lambda_I : \RR_{\ge 0}^I \to \sigma_I$ to a strictly positive rational vector (subtract a small positive multiple of $\sum_{i \in I} N_i$ first, express the remainder nonnegative-rationally, and add the uniform multiple back). Given two positive rational lifts of rational vectors in $\tau^\circ$, their connecting segment in $\RR_{>0}^I$ maps entirely into $\tau^\circ$ and traverses finitely many relative interiors of source fan cones over $b$.

Within any single source cone $\alpha$, the limit as $z \to 0$ of $t_i = c_i z^{a_i}$ for any integral $(a_i) \in \alpha^\circ$ is the fixed torus translate $c \cdot o_\alpha$ of the distinguished orbit point $o_\alpha$. Whenever the segment passes from a face $\alpha$ into an adjacent source cone $\beta \succ \alpha$, pick $v \in \beta^\circ \cap \ZZ^I$; the toric path $z \mapsto c z^v o_\alpha$ ($0 < z \le 1$) lies over $b$, converges to $c \cdot o_\beta$ as $z \to 0$, and modifies the untwisted flag only by an exponential multiple of $\lambda_I(v) \in \RR\tau$, which is absorbed into $\cN = \exp(\CC\tau)F_c$. Concatenating these bridges (on both sides if a transition point lies in a lower-dimensional face) connects all resulting arc limits inside a single CLF over $x$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{subsec:proofA}

Suppose $\cT$ refines $\cU$. Over $Z_I^*$ the carrier $\ptau_{\cU}\in\Sigma_{\cU}(I)$ of a point on a common compatible source $S$ is the smallest cell containing $\ptau_{\cT}\in\Sigma_{\cT}(I)$. The adjacency maps show that $\ptau_{\cU}$ stays constant along any incidence preserving $\ptau_{\cT}$. In compatible markings we have $\exp(\CC\tau_{\cT})\subset\exp(\CC\tau_{\cU})$. Every $\cT$-CLF therefore maps into a single $\cU$-CLF, and the Stein sheaf identity $(q_{\cT})_*\cO_S = \cO_{X_{\cT}}$ yields a unique proper birational morphism $X_{\cT} \to X_{\cU}$ extending $\mathrm{id}_{M^+}$, whose fibers are connected by normality of $X_{\cU}$.

Conversely, suppose $\pkappa\in\Sigma_{\cT}(I)$ lies in no single cell of $\Sigma_{\cU}(I)$. A segment joining points of $\pkappa^\circ$ in different relatively open cells of $\Sigma_{\cU}(I)$ gives two rational points of $\pkappa^\circ$ whose carriers in that fan have different dimensions. If necessary pass to the smallest face of $\psigma_I$ containing $\pkappa$. It is realized on an incident stratum, and adjacency preserves the discrepancy. In a marking, the two points give directions in the interior of $\kappa=\iota_I(\pkappa)$. Lemma~\ref{lem:directions} supplies two pure punctured disks with these directions and identical leading units. Their limits coincide in $X_{\cT}$ but have distinct carrier dimensions in $X_{\cU}$, ruling out any continuous extension of $\mathrm{id}_{M^+}$.

For the common refinement $\cW=\cT\wedge\cU$ take
\[
 \Sigma_{\cW}(I)
 =\{\,\ptau\cap\pnu:\ptau\in\Sigma_{\cT}(I),\
                       \pnu\in\Sigma_{\cU}(I)\,\}.
\]
At a point $s$ of the common source with carriers $\ptau_s,\pnu_s$, a positive sum of the local meridian logarithms lies in $\tau_s^\circ\cap\nu_s^\circ$. Thus the carrier for $\cW$ is $\ptau_s\cap\pnu_s$. Perturbing the common interior point inside $\RR\tau_s\cap\RR\nu_s$ gives
\[
\CC(\tau_s \cap \nu_s) = \CC\tau_s \cap \CC\nu_s.
\]
Along any connected component of a fiber of $(q_{\cT}, q_{\cU}) : S \to X_{\cT} \times X_{\cU}$, both marked pairs are locally constant in a common flat marking. Because commuting nilpotents in $\sigma_I$ have first Hodge degree $-1$ in the Deligne splitting of the limiting mixed Hodge structure, $\CC\sigma_I$ acts freely on the limiting flag (see also \eqref{eq:sliceformula}), so
\[
\exp(\CC\tau_s)F_s \cap \exp(\CC\nu_s)F_s = \exp(\CC\tau_s \cap \CC\nu_s)F_s.
\]
The connected components of fibers of $(q_{\cT}, q_{\cU})$ are therefore precisely the $\cW$-CLFs, identifying $X_{\cW}$ with the Stein factor of $S \to X_{\cT} \times X_{\cU}$—that is, the normalization of the reduced closure of $\Delta(M^+)$. The morphism $X_{\cT} \to M_0$ is established in Lemma~\ref{lem:toM0}, completing Theorem~\ref{thm:A}.

\begin{rem}\label{rem:diffmodels}
Theorem~\ref{thm:A} compares subdivisions on a fixed initial SNC model $\widehat{B}$. Given completions on two different smooth SNC compactifications $\widehat{B}_1, \widehat{B}_2$ of $B$, one obtains a common dominating completion by resolving the graph of $\mathrm{id}_B$ to a smooth SNC model $\widetilde{B}$ over both, pulling back local boundary parameters as monomials times units, pulling back the two local fans to each CMC on $\widetilde B$ by the induced maps of cones, taking their common intersection subdivision, and subdividing compatibly via Lemma~\ref{lem:simultaneous}. Passing to a common smooth resolution of the compatible sources as in Corollary~\ref{cor:diffcrit}, any new CLF maps into an old CLF on each side because constancy of the new carrier along an incidence forces constancy of the pulled-back subcomplex carriers. No factorization of a general birational map into toroidal blowups is required.
\end{rem}

\section{Local charts on a fixed completion}\label{sec:charts}

Assume throughout Sections~\ref{sec:charts}--\ref{sec:presentations} that $\Gamma$ is neat. Because a CMCX need not come from a weak fan $\Sigma$ in $\mathfrak g_\QQ$, we construct local coordinates on $X_{\cT}$ using Kato--Nakayama--Usui log period spaces one carrier cone at a time.

\subsection{The one-cone KNU space}\label{subsec:onecone}

For a marked carrier $\sigma$, let $F(\sigma)$ be its face fan and write $\perdom_\sigma=\perdom_{F(\sigma)}$ as in \cite[\S3]{DT}. Define
\[
\Gamma(\sigma)=\Gamma\cap\exp(\sigma),\qquad
 \Gamma_\sigma=\Gamma(\sigma)^{\gp},\qquad
 \fl_\sigma=\log\Gamma_\sigma,\qquad
 H_\sigma=\Gamma_\sigma\backslash\perdom_\sigma.
\]
Here $\Gamma_\sigma=\Gamma\cap\exp(\RR\sigma)$. Indeed the logarithms of integral unipotent matrices of fixed size have bounded denominators. Every rational ray of $\sigma$ contains a nonzero element of $\log\Gamma(\sigma)$, since its rational generators are rational linear combinations of commuting meridian logarithms. Translating any element of $\log(\Gamma\cap\exp(\RR\sigma))$ by a large multiple of an interior element of $\log\Gamma(\sigma)$ puts it in $\sigma$. This proves the equality and shows that $\fl_\sigma$ is a full lattice in $\RR\sigma$. For $\rho\preceq\sigma$ we have $\fl_\rho=\fl_\sigma\cap\RR\rho$. At neat level $\Delta$ we write $\Delta_\sigma$ and $\fl_\sigma(\Delta)$ for the corresponding group and lattice. The notation $H_\sigma$ always refers to the level in use.

Set $P_\sigma = \fl_\sigma^\vee \cap \sigma^\vee$ and $\cA_\sigma = \Spec \CC[P_\sigma]$. For $a \in \CC\sigma$, write $\mathbf{e}_\sigma(a)$ for the torus point with character values $\chi \mapsto \exp(2\pi\mathrm{i}\chi(a))$, and write $o_\rho \in \cA_\sigma$ for the distinguished orbit basepoint of $\rho \preceq \sigma$. Following \cite[\S\S2.3--2.5]{KNU}, a pair $(q_0, F) \in \cA_\sigma \times \Dcheck$ with $q_0 = \mathbf{e}_\sigma(a)o_\rho$ represents the nilpotent orbit class
\begin{equation}\label{eq:knupair}
\big(\rho,\; \exp(\CC\rho)\exp(a)F\big) \pmod{\Gamma_\sigma}
\end{equation}
whenever $(\rho, \exp(\CC\rho)\exp(a)F)$ is a polarized nilpotent orbit, modulo the free $\CC\sigma$-torsor action \cite[Thm.~2.5.3]{KNU}
\begin{equation}\label{eq:torsor}
(q_0, F) \longmapsto \big(\mathbf{e}_\sigma(v)q_0,\; \exp(-v)F\big), \qquad v \in \CC\sigma.
\end{equation}
For any face $\rho \preceq \sigma$, the natural map $H_\rho \to H_\sigma$ is a local homeomorphism onto an open subset \cite[Thm.~2.5.4]{KNU}.

Near a point of $S$ with carrier $\sigma$, the local untwisted lift \eqref{eq:untwist} defines a map to $\cA_\sigma \times \Dcheck$ prior to dividing by \eqref{eq:torsor}:
\begin{equation}\label{eq:chartlift}
q_0^\chi = \prod_i t_i^{\chi(N_i)} \quad (\chi \in P_\sigma), \qquad F = F(t,z).
\end{equation}
Because every nearby carrier on $S$ is the minimal face of $\sigma$ containing the remaining vanishing logarithms, \eqref{eq:knupair} strips away precisely those logarithms at each boundary stratum, landing in the admissible nilpotent-orbit locus and defining a continuous map to $H_\sigma$ in the KNU strong topology \cite[\S\S1.1, 2.4.1, 2.6.4]{KNU} (reducing to the ordinary lifted period map when $\sigma = 0$).

\subsection{Ordinary holomorphic slice coordinates and face transitions}\label{subsec:slices}

To endow local images in $H_\sigma$ with ordinary complex-analytic ambient coordinates, fix a limiting flag $F_*$ at a full-cone point ($\rho = \sigma$) and pass to the opposite Schubert cell determined by the Deligne splitting $\mathfrak{g}_\CC = \bigoplus_{p,q} \mathfrak{g}^{p,q}_{W(\sigma), F_*}$ (which is defined even when $(W(\sigma), F_*)$ is not $\RR$-split). Every flag $F$ near $F_*$ writes uniquely as $F = \exp(U)F_*$ with $U \in \mathfrak{u}_- = \bigoplus_{p < 0} \mathfrak{g}^{p,q}$. Since $\CC\sigma \subset \mathfrak{g}^{-1,-1} \subset \mathfrak{g}_{-1,\bullet}$, choose a $\CC$-linear projection $\rho_0 : \mathfrak{g}_{-1,\bullet} \to \CC\sigma$ restricting to the identity on $\CC\sigma$, and set
\begin{equation}\label{eq:sliceformula}
z(F) = \rho_0(U_{-1,\bullet}), \qquad F^\natural = \exp(-z(F))F, \qquad \cS_\sigma = \{F = \exp(U)F_* : z(F) = 0\}.
\end{equation}
Left multiplication of $F$ by $\exp(v)$ for $v\in\CC\sigma$ shifts $U_{-1,\bullet}$ by $v$. All commutators in the Baker--Campbell--Hausdorff formula for $\mathfrak u_-$ have first Hodge degree at most $-2$. Thus $z(\exp(v)F)=z(F)+v$ and $F^\natural$ is invariant. Applying \eqref{eq:torsor} with parameter $z(F)$ gives the invariant coordinates
\begin{equation}\label{eq:slicepair}
\big(\mathbf{e}_\sigma(z(F))q_0,\; F^\natural\big) \in \cA_\sigma \times \cS_\sigma,
\end{equation}
whose pullback along \eqref{eq:chartlift} is holomorphic across the boundary of $S$. These coordinates distinguish the torsor classes in this cell, since each representative is carried to the displayed pair with $z(F^\natural)=0$. The admissibility conditions still apply to that pair. In particular the flag at the closed toric point satisfies $NF^p\subset F^{p-1}$ for $N\in\sigma$. The torsor of \cite[Thms.~2.5.2--2.5.4]{KNU} is a torsor of log manifolds. We use the product in \eqref{eq:slicepair} as an ordinary analytic \emph{ambient space} for the reduced image germs of our source. The toric factor itself can be singular. For example, in a rank-two lattice with basis $e_1,e_2$, the cone generated by $e_1,e_1+2e_2$ gives the surface $uv=w^2$.

To compare slice coordinates at a point lying over a proper face $\rho \preceq \sigma$, choose a lattice splitting $\fl_\sigma = \fl_\rho \oplus \fl'$, which splits the open toric stratum locus where only $\rho$-characters may vanish as $\cA_{\sigma,\rho} \simeq \cA_\rho \times T_{\fl'}$. Writing a point in $\cA_{\sigma,\rho} \times \cS_\sigma$ as $\big((q_\rho, \mathbf{e}_{\fl'}(w)), F^\natural_\sigma\big)$ for a local holomorphic branch of the logarithm $w \in \CC \otimes \fl'$ near a central value $w_0$ (which fixes a lift of the face point to $H_\rho$), the mutually inverse holomorphic transition germs between the $\sigma$-slice and a $\rho$-slice $\cA_\rho \times \cS_\rho$ are given explicitly by
\[
\big((q_\rho, \mathbf{e}_{\fl'}(w)),\; F^\natural_\sigma\big) \;\longmapsto\; \Big(\mathbf{e}_\rho\!\big(z_\rho(\exp(w)F^\natural_\sigma)\big)q_\rho,\; \big(\exp(w)F^\natural_\sigma\big)^\natural_\rho\Big),
\]
with inverse germ at the matching lift
\[
(q'_\rho,\; F^\natural_\rho) \;\longmapsto\; \Big(\mathbf{e}_\sigma\!\big(z_\sigma(\exp(-w_0)F^\natural_\rho)\big)\big(q'_\rho, \mathbf{e}_{\fl'}(w_0)\big),\; \big(\exp(-w_0)F^\natural_\rho\big)^\natural_\sigma\Big).
\]
Indeed, replacing $w$ by $w_0$ and untwisting by $\exp(w - w_0) \in \exp(\CC\sigma)$ is absorbed by the $\sigma$-torsor invariance \eqref{eq:torsor}, while any residual $\CC\rho$-shift vanishes in the $\rho$-slice. Together with changes of $\Gamma$-marking and changes of basepoint $F_* \in \cN$ or projection $\rho_0$ in \eqref{eq:sliceformula}, these transitions are biholomorphic on ambient neighborhoods and realize the local isomorphisms at the chosen lifts for $H_\rho\to H_\sigma$.

\begin{lem}[Finite germs on the connected space]\label{lem:germ}
A choice of marked pair $(\sigma, \cN)$ at $x \in X_{\cT}$ determines a holomorphic map germ $a_x : (X_{\cT}, x) \to \cA_\sigma \times \cS_\sigma$, finite onto its reduced image germ, which lifts continuously to $H_\sigma$, pulls back to the local one-cone lift \eqref{eq:chartlift} in an aligned marking near the entire CLF $q_{\cT}^{-1}(x)$, and records at each nearby point its actual pair modulo $\Gamma_\sigma$. The germ $a_x$ is unique up to the ambient slice transitions above.
\end{lem}

\begin{proof}
First observe that $\operatorname{Stab}_\Gamma(\sigma, \cN) = \Gamma_\sigma$: for any $\gamma \in \Gamma$ stabilizing $(\sigma, \cN)$, the subgroup generated by $\gamma$ and $\Gamma_\sigma$ is neat and strongly compatible with $F(\sigma)$, so \cite[Thm.~5.3.5(ii)]{KNU} forces $\gamma \in \Gamma_\sigma$ (and at $\sigma = 0$, neat $\Gamma$ acts freely on $\perdom$).

Cover the compact fiber $C = q_{\cT}^{-1}(x)$ by small source charts aligned to the fixed representative $(\sigma, \cN)$. On overlaps meeting $C$, the transition markings stabilize $(\sigma, \cN)$ and therefore lie in $\Gamma_\sigma$, so the local maps to $\cA_\sigma \times \cS_\sigma$ agree on the pure open and hence everywhere by continuity. Passing to finitely many slightly smaller charts covering $C$ and shrinking to a $q_{\cT}$-saturated open neighborhood $U_S \supset C$ (using properness of $q_{\cT}$) eliminates all overlap discrepancies and yields a well-defined holomorphic map $\widetilde{a}_x : U_S \to \cA_\sigma \times \cS_\sigma$ lifting continuously to $H_\sigma$.

Along every nearby CLF in $U_S$, $\widetilde{a}_x$ takes connected and at most countable values in the Hausdorff analytic space $\cA_\sigma \times \cS_\sigma$, so $\widetilde{a}_x$ is constant on CLFs and descends via $(q_{\cT})_*\cO_S = \cO_{X_{\cT}}$ to a holomorphic map $a_x$ on an open neighborhood of $x \in X_{\cT}$. Finally, $x$ is isolated in $a_x^{-1}(a_x(x))$: otherwise, some irreducible positive-dimensional component of $\widetilde{a}_x^{-1}(a_x(x))$ meeting $C$ would not lie inside $C$, allowing us to cut a curve germ meeting $C$ and leaving $C$ along which $(\sigma, \cN)$ continues constantly, contradicting the definition of $C$ as a connected component of the fiber. The local finite mapping theorem now makes $a_x$ finite onto its reduced image germ, and the stabilizer calculation gives uniqueness.
\end{proof}

\begin{lem}[Comparison along a pure-period germ]\label{lem:germtest}
Let $(X_1, x_1)$ and $(X_2, x_2)$ be two connected-completion germs with central carriers $\sigma$ and $\nu$ in chosen chart markings, receiving holomorphic map germs $p_i : (R, r_0) \to (X_i, x_i)$ from an irreducible normal analytic germ $(R, r_0)$ that maps a dense open subset into the pure loci with equal $\Gamma\backslash\perdom$-periods. Let $\gamma \in \Gamma$ compare the two lifted period maps on the universal cover of that pure open. If $p_1$ is finite and surjective as a germ, then
\[
\Ad\gamma\,\sigma^\circ \subset \nu^\circ.
\]
If both $p_1$ and $p_2$ are finite and surjective, then $\Ad\gamma\,\sigma = \nu$.
\end{lem}

\begin{proof}
Choose small irreducible normal representatives and delete the union $p_1^{-1}(\partial X_1) \cup p_2^{-1}(\partial X_2)$ of the inverse images of the two boundary loci. Because $R$ is irreducible and normal and carries a dense open into both pure loci, this complement $R^\circ$ is connected and dense; on its universal cover, freeness and proper discontinuity of $\Gamma$ on $\perdom$ give a single $\gamma \in \Gamma$ relating the two period lifts, well defined up to left and right translations in $\Gamma_\nu$ and $\Gamma_\sigma$.

A disk through $x_1$ with pure punctured disk gives a cocharacter in $\fl_\sigma\cap\sigma^\circ$. Indeed the orders of the characters $\chi\in P_\sigma$ are additive and positive for all nonconstant characters, which vanish at $o_\sigma$. Taking logarithms of the unit factors identifies this cocharacter with the period logarithm. At $\sigma=0$ it is zero. For $\sigma\ne0$, Lemma~\ref{lem:directions} realizes every rational interior \emph{direction}, up to integral scaling.

Choose a finite representative of $p_1$ with $r_0$ the only point over $x_1$. Normalize a component of its pullback dominating the disk. This gives a lift through $r_0$ after finite ramification, multiplying its logarithm by a positive integer. The second chart reads the transported logarithm in $\nu^\circ$. This conclusion holds for the same $\gamma$ for every disk. Indeed, if a path gives $\Ad(g_2\gamma g_1)N\in\nu^\circ$ with $g_1\in\Gamma_\sigma$ and $g_2\in\Gamma_\nu$, then $g_1$ centralizes $N$ and $g_2^{-1}$ centralizes the resulting vector, so $\Ad\gamma N\in\nu^\circ$. When $\sigma=0$, this forces $\nu=0$. Otherwise rational density gives inclusion of the closed cones. Each facet inequality on $\nu$ is strict on the transported interior, since a nonnegative linear form vanishing at an interior point vanishes on the entire cone. Reversing the roles proves equality when both projections are finite and surjective.
\end{proof}

\begin{cor}[Comparison across different initial models]\label{cor:diffcrit}
Given completions $X_1, X_2$ built over two compatible smooth sources, choose a common smooth resolution $W$ isomorphic over $B$ with SNC boundary, and at each point of $W$ read the pulled-back carriers $\sigma, \nu$ in the same local marking. Then $\mathrm{id}_{M^+}$ extends to a morphism $X_1 \to X_2$ if and only if $\sigma^\circ \subset \nu^\circ$ at every point of $W$ (for which one test per connected boundary stratum of $W$ suffices).
\end{cor}

\begin{proof}
Necessity follows by applying Lemma~\ref{lem:germtest} to the graph of $X_1 \to X_2$ (isomorphic to the normal space $X_1$), comparing lifts on a local sector of $W$. Conversely, assume $\sigma^\circ \subset \nu^\circ$ everywhere on $W$. Along any connected fiber of $W \to X_1$, the first carrier $\sigma$ and its $\exp(\CC\sigma)$-orbit remain locally constant. Across any stratum incidence along that fiber, the two adjacent second carriers are a face and coface whose relative interiors both contain the nonempty set $\sigma^\circ$, so they coincide. In \eqref{eq:untwist}, monomial-times-unit substitution shows that the two untwisted flags differ from a common untwisting on $W$ by exponentials in $\CC\sigma$ and $\CC\nu$, respectively. Since $\CC\sigma\subset\CC\nu$, the larger orbit is locally constant along the fiber. The Stein sheaf identity gives the required map $X_1\to X_2$.
\end{proof}

\subsection{Uniform cardinality bound via valuative spaces}\label{subsec:bound}

Let $E_\orb \subset X_{\cT} \times X_{\cT}$ denote the equivalence relation equating points with the same $\Gamma$-class of marked pair \eqref{eq:pair}. Even when $X_{\cT} / E_\orb$ fails to be Hausdorff, its fibers are uniformly bounded:

\begin{lem}\label{lem:bound}
The equivalence classes of $E_\orb$ on $X_{\cT}$ have uniformly bounded finite cardinality. Moreover, if sequences in two one-cone charts converge to full-cone central points while corresponding terms remain $\Gamma$-equivalent, then after a change of marking the two central cones have intersecting relative interiors, their complex orbits share a common flag, and along a subsequence the comparing elements may be chosen equal to that single marking modulo left and right cone translations.
\end{lem}

\begin{proof}
For each carrier $\sigma$, write $\perdom_\sigma^\sharp$ and $\perdom_{\sigma,\val}^\sharp$ for the KNU sharp and sharp valuative spaces attached to $F(\sigma)$. By \cite[Prop.~5.3.2, Thm.~5.3.6(ii), Prop.~5.4.4 and Cor.~5.4.5]{KNU}, in the sequence
\[
\perdom_{\sigma,\val}^\sharp \longrightarrow \perdom_\sigma^\sharp \longrightarrow \Gamma_\sigma\backslash\perdom_\sigma^\sharp \longrightarrow H_\sigma,
\]
the outer maps are proper surjections and the middle map is a local homeomorphism realizing the $\Gamma_\sigma$-quotient. Covering the compact preimage in $\Gamma_\sigma\backslash\perdom_\sigma^\sharp$ of any compact subset $K \subset H_\sigma$ by finitely many compact sets admitting local sections to $\perdom_\sigma^\sharp$ and pulling back to $\perdom_{\sigma,\val}^\sharp$ yields a compact set $\widetilde{K} \subset \perdom_{\sigma,\val}^\sharp$ containing $\Gamma_\sigma$-translates of all valuative lifts over $K$.

Each $\perdom_{\sigma,\val}^\sharp$ maps continuously into the universal valuative space $\perdom_\val^\sharp$ of \cite[\S\S2.1--2.2]{Val}, which is Hausdorff with proper $\Gamma$-action \cite[Thm.~2.3]{Val}. Because the projection $\perdom_{\sigma,\val}^\sharp \to \perdom_\sigma^\sharp$ selects the minimal eligible face \cite[\S\S4.2.2--4.2.4]{KNU}, any $\gamma \in \Gamma$ carrying a projected face-orbit representative in the first chart to one in the second carries the corresponding valuative lift into the second valuative space in the same $\Gamma$-orbit on $\perdom_\val^\sharp$. In fact the translated face is eligible, and any smaller minimum on the second side would be a face of that translate and transport back to a smaller eligible face on the first. Applying the compact-lift observation to the two converging sequences together with their limits adjusts the comparing elements by $\Gamma_\sigma$ and $\Gamma_\nu$; properness of $\Gamma$ on $\perdom_\val^\sharp$ leaves only finitely many comparing elements, allowing us to pass to a subsequence with a single $\gamma \in \Gamma$ and then to a convergent subnet of paired lifts in the two compact valuative sets whose limits remain related by $\gamma$.

Transporting the first chart by $\gamma$, a single valuative point $(A, \cV, Z)$ projects to both central full-cone pairs $(\sigma, \cN_1)$ and $(\nu, \cN_2)$, where $A$ is a $\QQ$-space of commuting nilpotents, $\cV \subset A_\QQ^\vee$ is a sharp valuative submonoid, and $Z$ is an $\mathrm{i}A_\RR$-orbit. Intersecting a witnessing rational cone in $A_\RR$ \cite[\S4.2.1]{KNU} successively with $\sigma$ and $\nu$ preserves the dual test (the dual of an intersection is the sum of the duals, restricting the forms to $A_\RR$) and full dimension in $A_\RR$ by sharpness of $\cV$ \cite[Lem.~4.2.3, Claim~1]{KNU}, yielding a witnessing cone $\xi \subset \sigma \cap \nu$ for which every flag in $Z$ generates a nilpotent orbit (hence $\cN_1 \cap \cN_2 \neq \varnothing$). Because the smallest face of $\sigma$ (or $\nu$) containing $\xi$ also generates an orbit for $Z$ \cite[Lem.~2.2.4]{KNU} and passes the dual test, minimality of the full-cone projection forces that minimal face to be all of $\sigma$ (and all of $\nu$); hence $\xi^\circ \subset \sigma^\circ \cap \nu^\circ \neq \varnothing$ (and when $A = 0$, $\sigma = \nu = 0$).

To deduce the uniform bound on $|E_\orb\text{-class}|$, cover $X_{\cT}$ by finitely many compact neighborhoods $K_\alpha$ inside the finite slice germs $a_{x_\alpha}$ of Lemma~\ref{lem:germ}. For each pair $(\alpha, \beta)$, the compact valuative argument produces a finite set $\Gamma_{\alpha\beta} \subset \Gamma$ of possible transports modulo cone translations. Fixing a point in $K_\alpha$, choose \emph{one} valuative lift in $\widetilde{K}_\alpha$ and hold it fixed (avoiding right-translation changes of interior face orbits), translating only partner lifts in $\widetilde{K}_\beta$; then each $\gamma \in \Gamma_{\alpha\beta}$ determines at most one slice value in $\cA_{\sigma_\beta} \times \cS_{\sigma_\beta}$, and finiteness of the germs $a_{x_\beta}$ bounds the fiber multiplicity over each slice value uniformly on $K_\beta$.
\end{proof}

\subsection{Direct construction from assigned carriers}\label{subsec:assigned}

For finite-level covers in Sections~\ref{sec:level}--\ref{sec:adjacent-descent}, carriers pulled back from downstairs may have dimension strictly larger than the local meridian cones of the resolved upstairs source. The following direct construction produces the normal connected quotient without invoking \cite[Thm.~5.10]{DT} or assuming global closedness of $E_\orb$.

\begin{prop}\label{prop:assigned}
On a smooth projective source $S$ with neat group $\Gamma$, suppose a finite collection of assigned carriers equipped with full translation lattices $\fl_\sigma$ admits the local lift description \eqref{eq:chartlift}—so each assigned cone generates a nilpotent orbit, nearby assigned carriers are the minimal faces containing the remaining vanishing logarithms, and markings transform under $\Gamma$. Then every individual attained orbit class has a compact analytic preimage in $S$, and quotienting $S$ by the connected components of these preimages (with the direct-image structure sheaf) produces a compact normal complex space satisfying Lemma~\ref{lem:germ}.
\end{prop}

\begin{proof}
Applying the compact valuative lift argument of Lemma~\ref{lem:bound} directly on small relatively compact source charts shows that any single fixed orbit class assumes only finitely many local $H_\sigma$-values in each chart, so its preimage is locally a finite union of analytic slice fibers and hence globally a compact analytic subspace of $S$ with finitely many connected components.

For one connected component $F \subset S$, align local charts along $F$ to a common marked representative $(\sigma, \cN)$ as in Lemma~\ref{lem:germ} to obtain a holomorphic map $a : U_1 \to \cA_\sigma \times \cS_\sigma$ on an open neighborhood $U_1 \supset F$ satisfying $a^{-1}(a(F)) = F$. Choose an open neighborhood $U_2$ of $F$ with $F \subset U_2 \Subset U_1$, and let $W \subset \cA_\sigma \times \cS_\sigma$ be a connected open neighborhood of $a(F)$ disjoint from the compact set $a(\partial U_2)$. Then
\[
a|_{U_2 \cap a^{-1}(W)} : U_2 \cap a^{-1}(W) \longrightarrow W
\]
is proper, and $U_2 \cap a^{-1}(W)$ is saturated for connected components of orbit classes (any path in an orbit component starting in $U_2 \cap a^{-1}(W)$ has constant $a$-value by countability and therefore cannot meet $\partial U_2$). Its Stein factorization over $W$ is normal with the direct-image sheaf and has fibers equal to the connected components of orbit classes in $U_2 \cap a^{-1}(W)$. Because arbitrarily small saturated neighborhoods separate distinct compact components, the global quotient is compact Hausdorff and these local Stein charts glue cleanly; for a CMCX, path continuation in \cite[Lem.~5.2, Defs.~5.4, 5.8]{DT} identifies the result with $X_{\cT}$.
\end{proof}

\section{Descent by specializing equal pure periods}\label{sec:pure-descent}

Fix $X = X_{\cT}$. None of the descent results in Sections~\ref{sec:pure-descent}--\ref{sec:exact-orbit} requires an ample line bundle on $X$.

\begin{prop}[Finite ambiguity criterion]\label{prop:finiteamb}
A proper holomorphic surjection $v : S \to Z$ extending the pure period map onto a reduced compactification $Z$ of $Y$ factors as a finite descent under $X$ if and only if:
\begin{enumerate}[\upshape(i)]
\item each attained orbit class occurs at only finitely many points of $Z$; and
\item each fiber of $v$ meets only finitely many attained orbit classes.
\end{enumerate}
\end{prop}

\begin{proof}
Necessity of (i) and (ii) follows from \eqref{eq:rule} and Lemma~\ref{lem:bound}. Conversely, (i) forces $v$ to be constant on each connected $q_{\cT}$-fiber, descending $v$ to a proper morphism $X \to Z$ via $(q_{\cT})_*\cO_S = \cO_X$. Its fibers are finite by (ii) and Lemma~\ref{lem:bound}, hence $X \to Z$ is finite, and no boundary point maps into $Y$ by the small-ball test \eqref{eq:pureopen} below.
\end{proof}

\subsection{The pure-branch carrier test}\label{subsec:P0}

Consider the reduced closure of the pure-period equivalence relation
\begin{equation}\label{eq:Rdef}
R = \overline{(M^+ \times_Y M^+)_\red} \subset X \times X,
\end{equation}
retaining all irreducible components of $M^+ \times_Y M^+$ (including any supported over proper subvarieties of $Y$), and let $R^* \subset X \times X$ be the equivalence relation generated by $R$. Notice that $R$ is equally the proper image under $q_{\cT} \times q_{\cT}$ of the closure of the pure relation on $V_S = q_{\cT}^{-1}(M^+) \subset S$, and constructibility equates its Zariski and analytic closures.

\begin{defn}[Specialization of pure pairs]\label{defn:P0}
We say that $X_{\cT}$ satisfies condition \eqref{eq:P0} if at every point $(x_1, x_2) \in R$ and along every local irreducible branch of $R$ approaching $(x_1, x_2)$ from $M^+ \times_Y M^+$, passing to the normalization of the branch as in Lemma~\ref{lem:germtest} yields
\begin{equation*}\tag{$\mathrm{P}_0$}\label{eq:P0}
\Ad\gamma\,\sigma = \nu,
\end{equation*}
where $\sigma, \nu$ are the central carriers in the two chart markings and $\gamma \in \Gamma$ compares the two lifted pure period maps on that branch. (Left and right translations in $\Gamma_\nu$ and $\Gamma_\sigma$ leave \eqref{eq:P0} invariant, whereas mere abstract $\Gamma$-conjugacy of $\sigma$ and $\nu$ does not suffice.)
\end{defn}

Condition \eqref{eq:P0} requires only finitely many checks: resolving the closure of the pure relation in $S \times S$ so that the complement of the dense pure locus on each component together with the pulled-back boundaries is SNC, local comparison on sectors shows that \eqref{eq:P0} is locally constant along each connected stratum of the resolution and can be tested on one transverse disk per stratum.

\begin{defn}[Period charts and exact orbit image]\label{defn:charts}
A \emph{finite descent with period charts} is a reduced compactification $Z$ of $Y$ equipped with a finite surjection $\pi_Z : X \to Z$ extending $f : M^+ \to Y$ such that every $z \in Z$ admits a finite germ map $(Z, z) \to \cA_\sigma \times \cS_\sigma$ whose pullbacks to the finitely many preimages $x \in \pi_Z^{-1}(z)$ coincide (after aligning markings to a common central pair) with the finite germs $a_x$ of Lemma~\ref{lem:germ}. An \emph{exact orbit image} $\barY_{\cT}$ is a finite descent with period charts whose fibers are precisely the $E_\orb$-classes and whose local chart maps identify each germ $(\barY_{\cT}, z)$ isomorphically with its reduced image in $\cA_\sigma \times \cS_\sigma$.
\end{defn}

Any finite descent with period charts satisfies \eqref{eq:P0}, since equality on a pure branch in the common slice forces the lifted pure periods to differ by $\Gamma_\sigma$, fixing $\sigma$. Conversely, when \eqref{eq:P0} holds, transporting to the common carrier equates the one-cone slice values along each pure branch and hence at its limit by Hausdorffness, placing $R \subset E_\orb$; aligning the central markings forces $\gamma \in \operatorname{Stab}_\Gamma(\sigma, \cN) = \Gamma_\sigma$, so the aligned slice maps agree on the entire reduced germ of $R$.

\subsection{Closing the relation, recovering local rings, and algebraizing}\label{subsec:closing}

When \eqref{eq:P0} holds, $R \subset E_\orb$ and Lemma~\ref{lem:bound} uniformly bounds the size of every $E_\orb$-class, so loop deletion shortens every $R$-chain to uniformly bounded length. Consequently $R^*$ is a closed analytic equivalence relation on $X$ (being a finite union of iterated proper composition images of $R$) with finite projections, and the topological quotient $Z = X / R^*$ is compact Hausdorff, restricting on the pure locus to $Y$. Endow $Z$ with the subsheaf of functions descending to $\cO_Y$ on the pure open:
\begin{equation}\label{eq:analytic-intersect}
\cO_Z = j_*\cO_Y \cap (\pi_+)_*\cO_X \;\subset\; j_*f_*\cO_{M^+}, \qquad \pi_+ : X \longrightarrow Z, \quad j : Y \hookrightarrow Z.
\end{equation}

To verify that $(Z, \cO_Z)$ is a reduced complex space with period charts, fix an $R^*$-class $F \subset X$, align markings at its points to a single representative $(\sigma, \cN)$, and choose small pairwise disjoint neighborhoods carrying the finite germs $a_x$ of Lemma~\ref{lem:germ} into a common slice $\cA_\sigma \times \cS_\sigma$; these maps agree on $R$ near $F$ and hence along all $R$-chains inside a $R^*$-saturated open neighborhood $U_1 \subset X$ of $F$ (using closedness of $\pi_+$). Pick a smaller $R^*$-saturated open neighborhood $U_2$ with $F \subset U_2 \Subset U_1$, restrict the ambient slice to an open neighborhood $W$ of the common central value disjoint from $a(\partial U_2)$, and set $U = U_2 \cap a^{-1}(W)$. Then $U$ remains $R^*$-saturated and $a : U \to P \subset W$ is a finite holomorphic surjection onto a reduced analytic image $P$.

Over the torus open $P^0 \subset P$ (where no character of $P_\sigma$ vanishes), the slice reconstructs the lifted flag modulo $\Gamma_\sigma$, giving a local ambient isomorphism to $\Gamma\backslash\perdom$; because $a$ identifies precisely pure pairs in $R$, $P^0$ identifies biholomorphically (with its reduced structure, including branch tangencies) with an open analytic subspace of $Y$. Writing $i : P^0 \hookrightarrow P$ and $U^0 = a^{-1}(P^0)$, form the $\cO_P$-algebra
\begin{equation}\label{eq:localalgebra}
\cA = i_*\cO_{P^0} \cap a_*\cO_U \;\subset\; i_*(a|_{U^0})_*\cO_{U^0}.
\end{equation}
Because $P$ is reduced, $\cO_P \subset \cA \subset a_*\cO_U$, and $\cA / \cO_P$ is precisely the torsion subsheaf of $a_*\cO_U / \cO_P$ annihilated locally by powers of a defining equation of $P \setminus P^0$ (such as the toric character of any $\chi \in \fl_\sigma^\vee \cap (\sigma^\vee)^\circ$). By Noetherianity of coherent sheaves, the ascending chain of coherent torsion kernels stabilizes locally as soon as two consecutive powers have the same kernel on a neighborhood, proving that $\cA$ is coherent and defines a reduced finite analytic space $\Spec_P \cA \to P$ under $U$.

Moreover, the fibers of $U \to \Spec_P \cA$ are exact $R^*$-classes: partitioning $a^{-1}(p)$ into $R^*$-classes inside disjoint $R^*$-saturated opens and shrinking around $p \in P$, the characteristic indicator of each piece is holomorphic on $U$ and descends on $P^0$ (where the saturated partition is clopen over $P^0$), furnishing idempotents in $\cA$ that separate all $R^*$-classes over $p$ and isolate the individual stalks of \eqref{eq:analytic-intersect}. Gluing across $Z$ proves Theorem~\ref{thm:B}(i) with $\barY_{\cT}^+ = Z$.

\begin{prop}[Maximality of $\barY_{\cT}^+$]\label{prop:maximal}
Assume \eqref{eq:P0} holds (or more generally that at least one finite descent exists; see Remark~\ref{rem:maximal-general}). Then $\barY_{\cT}^+$ admits a unique finite morphism over $\mathrm{id}_Y$ under $X$ onto every finite descent $T$ of $X$, even when $T$ carries no period charts, given algebraically by
\begin{equation}\label{eq:intersect}
\barY_{\cT}^+ = \Spec_T\!\big((j_T)_*\cO_Y \cap \pi_*\cO_X\big), \qquad \pi : X \longrightarrow T, \quad j_T : Y \hookrightarrow T.
\end{equation}
When $Y$ is normal, $\barY_{\cT}^+$ is the normalization of $T$ in $\CC(Y)$.
\end{prop}

\begin{proof}[Proof and algebraization]
We first verify that every proper holomorphic surjection $u : S \to T$ from the smooth projective variety $S$ onto a reduced compact complex space $T$ (including $X_{\cT}$, $\barY_{\cT}^+$, $\barY_{\cT}$, and any finite descent $T$) algebraizes naturally as a proper algebraic space over $\CC$. The case $\dim T=0$ is immediate. Otherwise, cutting $S$ by $\dim S - \dim T$ general very ample hyperplanes transverse to a general fiber of $u$ produces an integral projective subvariety $Z_1 \subset S$ mapping generically finitely onto $T$ of some degree $e \ge 1$. Over a dense smooth open of $T$ where $Z_1 \to T$ is étale, the unordered $e$-tuple of preimages defines a generically injective holomorphic map to the projective variety $\Sym^e Z_1$, whose meromorphic graph closure (the proper image in $T \times \Sym^e Z_1$ of the $T$-dominating components of the $e$-fold fiber product with generically distinct entries) is bimeromorphic to $T$ by the proper mapping and Chow theorems. Thus $T$ is Moishezon, so Artin's algebraization theorem \cite[Thm.~7.3]{Art} and Hall's GAGA theorem for proper algebraic spaces \cite[Thm.~A.1 and Cor.~A.3]{Hal} endow these compact spaces and all proper morphisms among them with unique reduced proper algebraic-space structures. Furthermore, the complement $T \setminus Y = u(S \setminus V_S)$ is Zariski closed, and the graph of the identification between the open algebraic subspace $T \setminus u(S \setminus V_S)$ and $Y$ is constructible (as the image of $V_S$ under two algebraic morphisms) and analytically closed, hence Zariski closed. Give this graph the reduced structure. Its projections are analytic isomorphisms after analytification, so they are étale by comparison of completed local rings and bijective on complex points. They are therefore algebraic isomorphisms. This recovers the given algebraic structure of $Y$, and the same argument applies to $M^+\subset X$.

Returning to \eqref{eq:intersect}, any finite descent $\pi : X \to T$ contracts $R$ by closedness and hence contracts $R^*$, so $\cO_T^{\an}$ pulls back into \eqref{eq:analytic-intersect} and gives a finite morphism $\barY_{\cT}^+ \to T$. Because $j_T$ is quasi-compact, $(j_T)_*\cO_Y \cap \pi_*\cO_X$ is a quasi-coherent $\cO_T$-submodule of the finite coherent module $\pi_*\cO_X$, hence coherent; faithfully flat analytification matches its sections with \eqref{eq:analytic-intersect}, proving \eqref{eq:intersect}. When $Y$ is normal, normality of $X$ and $Y$ identifies $(j_T)_*\cO_Y \cap \pi_*\cO_X$ with the integral closure of $\cO_T$ in $\CC(Y)$.
\end{proof}

\section{Normal period images and the Galois criterion}\label{sec:galois}

Assume throughout this section that $Y$ is normal (no smoothness, generic injectivity, or unramifiedness of $f : M^+ \to Y$ is assumed). Let $L / \CC(Y)$ be a finite Galois closure of $\CC(M^+)/\CC(Y)$, set $G = \Gal(L/\CC(Y))$ and $H = \Gal(L/\CC(M^+))$, and let $\widetilde{X}$ be the normalization of $X = X_{\cT}$ in $L$.

\begin{thm}\label{thm:galois}
Suppose $Y$ is normal. For a prescribed complex $\cT$, the following conditions are equivalent:
\begin{enumerate}[\upshape(i)]
\item $X$ admits a finite descent to some proper compactification of $Y$;
\item both projections of $R$ in \eqref{eq:Rdef} to $X$ are finite (or equivalently one projection is finite, by symmetry);
\item every $g \in G$ extends to a regular automorphism of $\widetilde{X}$;
\item condition \eqref{eq:P0} holds;
\item every pair in $R$ has the same $\Gamma$-class of carrier and orbit ($R \subset E_\orb$).
\end{enumerate}
When these hold, $\barY_{\cT}^+ = \widetilde{X}/G$ is the unique normal finite descent of $X$, and $\barY_{\cT}^+$ is projective whenever $X$ is projective.
\end{thm}

\begin{proof}
If $X \to T$ is a finite descent, then $R \subset X \times_T X$ has finite projections, giving (i)~$\Rightarrow$~(ii), and normalizing $T$ in $L$ identifies $\widetilde{X}$ with that Galois normalization by transitivity of integral closure, giving (i)~$\Rightarrow$~(iii). Conversely, if $G$ acts regularly on $\widetilde{X}$, then $\widetilde{X}/H = X$ and $(\widetilde{X}/G)|_{\text{pure}} = Y$ by normality of $X$ and $Y$, so $\widetilde{X}/G$ (formed analytically and algebraized as in Section~\ref{subsec:closing}) provides a normal finite descent; when $X$ is projective with an ample line bundle, tensoring all $G$-translates on $\widetilde{X}$ with the permutation linearization and taking a power trivializing point-stabilizer characters descends an ample line bundle to $\widetilde{X}/G$ by finite pullback, proving (iii)~$\Rightarrow$~(i).

To check (ii)~$\Rightarrow$~(iii) directly, let $p_L : \widetilde{X} \to X$ be the finite projection and normalize the closed graph of the birational action of $g \in G$ on $\widetilde{X}$; under $p_L \times p_L$, this graph maps into $R$, so finiteness of $R \to X$ and of $p_L$ forces both projections of the normalized graph to $\widetilde{X}$ to be finite birational morphisms onto a normal space, hence isomorphisms.

Next, because $Y$ is normal, the preimage of $Y$ in $\widetilde{X}$ presents $Y$ as a geometric/finite quotient by $G$ and $M^+$ by $H$, so $M^+ \times_Y M^+$ is covered by the images of $z \mapsto (p_L(z), p_L(gz))$ ($g \in G$). Consequently, \emph{every} irreducible component of $R$ dominates both factors of $X$ (the exact property that can fail over a lower-dimensional nonnormal locus of $Y$). Under (ii), the normalization of every local branch of $R$ is therefore finite and surjective onto both normal germs of $X$, so Lemma~\ref{lem:germtest} implies (iv). We already saw in Section~\ref{subsec:P0} that (iv)~$\Rightarrow$~(v), while Lemma~\ref{lem:bound} gives (v)~$\Rightarrow$~(ii). Uniqueness of the normal descent $\widetilde{X}/G$ follows from Proposition~\ref{prop:maximal}, proving the normal case of Theorem~\ref{thm:B}(ii).
\end{proof}

\subsection{Minimal birational repair and least equivariant refinement}\label{subsec:repair}

Even when $X$ fails Theorem~\ref{thm:galois}, normalizing the closure of the diagonal Galois embedding $z \mapsto (gz)_{g \in G}$ inside $\widetilde{X}^G$ produces a $G$-equivariant normal space $W$ (projective whenever $X$ is projective) sitting in a diagram
\[
X \longleftarrow W/H \longrightarrow W/G,
\]
where $W/H \to X$ is the minimal normal modification over $M^+$ admitting a finite descent (any normal modification $X' \to X$ over $M^+$ admitting a finite descent normalizes in $L$ to a regular $G$-space mapping to $\widetilde{X}$, hence to $W$, and on $H$-quotients to $W/H$).

When the symmetry comes from geometry—specifically, when $M^+ \to Y$ is a quotient by a finite group $G_0$ acting on $(\widehat{B}, B)$ compatibly with the period map and its boundary log cones—equivariance of the CLF construction and Theorem~\ref{thm:A} show that $G_0$ extends regularly to $X_{\cT'}$ for a refinement $\cT'$ of $\cT$ if and only if $\cT'$ is $G_0$-invariant. By the universal property of common intersections,
\begin{equation}\label{eq:least-equiv}
\cT^{G_0} = \bigwedge_{g \in G_0} g\cT
\end{equation}
is then the unique coarsest toroidal refinement of $\cT$ admitting a finite descent to $Y$, and its connected space $X_{\cT^{G_0}}$ is projective whenever $X_{\cT}$ is projective.

\section{The conductor of a nonnormal image}\label{sec:conductor}

When $Y$ is nonnormal, asking for an arbitrary finite descent without requiring local KNU period charts yields a strictly weaker obstruction in low dimension, even inside the projective category.

Write $n : Y^\nu \to Y$ for the normalization of $Y$; because $M^+$ is normal, $f : M^+ \to Y$ factors through $Y^\nu$. Let $R_\gen \subset R$ be the union of those irreducible components of \eqref{eq:Rdef} that dominate $Y$ over the pure locus, retain the Galois notation $L, G, H, \widetilde{X}$ of Section~\ref{sec:galois} (since $\CC(Y^\nu) = \CC(Y)$), and define the conductor ideal and conductor subschemes
\[
\mathfrak{c} = \Ann_{\cO_Y}(n_*\cO_{Y^\nu} / \cO_Y), \qquad C = V(\mathfrak{c}) \subset Y, \qquad C' = Y^\nu \times_Y C.
\]
Both $C$ and $C'$ may be nonreduced; throughout this section, closures of subschemes denote schematic closures, and a compactification of a scheme contains it as a schematically dense open subscheme.

\begin{thm}[Finite descent without chart hypotheses]\label{thm:conductor}
A prescribed completion $X = X_{\cT}$ admits a finite descent to a proper compactification of $Y$ if and only if both of the following conditions hold:
\begin{enumerate}[\upshape(i)]
\item The projections of $R_\gen$ to $X$ are finite—equivalently, $G$ acts regularly on $\widetilde{X}$, or \eqref{eq:P0} holds on the $Y$-dominating branches of $R$. When this holds, $Z = \widetilde{X}/G$ is the unique normal finite descent compactifying $Y^\nu$.
\item For the schematic closure $\overline{C'} \subset Z$, there exist a proper compactification $K$ of $C$ and a finite morphism
\[
\overline{C'} \longrightarrow K
\]
extending $C' \to C$ such that the preimage of $C$ in $\overline{C'}$ is $C'$.
\end{enumerate}
Moreover, $X$ admits a finite descent to a \emph{projective} compactification of $Y$ if and only if $Z$ is projective and $(K, \overline{C'} \to K)$ in \textup{(ii)} can be chosen so that some ample line bundle on $Z$ restricts on $\overline{C'}$ to the pullback of a line bundle on $K$. In particular, whenever $\dim C \le 1$ (which includes every period image of dimension at most two, in arbitrary base dimension), condition \textup{(i)} alone is necessary and sufficient for proper finite descent.
\end{thm}

\begin{proof}
Because $R_\gen$ is precisely the closure in $X^2$ of $M^+ \times_{Y^\nu} M^+$, Theorem~\ref{thm:galois} applied to the normal variety $Y^\nu$ yields all equivalences in (i).

If $\pi_0 : X \to T_0$ is any finite descent compactifying $Y$, integral closure identifies the normalization of $T_0$ with $Z = \widetilde{X}/G$, proving (i), while taking $K \subset T_0$ to be the schematic closure of $C$ makes $\overline{C'} \to K$ finite with preimage $C'$ over $C$, proving (ii); when $T_0$ is projective, pulling back an ample line bundle from $T_0$ to $Z$ satisfies the restriction condition.

Conversely, assume (i) and (ii). Because $\mathfrak{c}$ is an ideal in both $\cO_Y$ and $n_*\cO_{Y^\nu}$, the map $C' \to C$ is schematically dominant, and schematic density makes $\overline{C'} \to K$ finite and schematically dominant. By Temkin and Tyomkin \cite[Thms.~6.1.1, 6.2.1(ii)(b), 6.3.2 and~6.3.5]{TT}, the Ferrand pushout (finite pinching)
\begin{equation}\label{eq:pinching}
T_0 = Z \amalg_{\overline{C'}} K
\end{equation}
exists as a separated algebraic space with a finite, surjective, schematically dominant morphism $Z \to T_0$. Universal closedness of $T_0$ follows from properness of $Z$, finite type over $\CC$ follows from the Artin--Tate lemma on affine étale charts, and reducedness follows from schematic dominance of $Z \to T_0$. Over $Y$, the inverse-image hypothesis $\overline{C'} \times_K C = C'$ restricts the pushout to the Cartesian conductor square $A = A^\nu \times_{A^\nu/J} A/J$ for each affine open $\Spec A \subset Y$ with normalization $A^\nu$ and conductor $J$, recovering $Y$ with its exact scheme structure; the composite $X \to Z \to T_0$ is the required finite descent. When an ample line bundle on $Z$ restricts on $\overline{C'}$ to a pullback from $K$, compatible powers glue across \eqref{eq:pinching} by \cite[Cor.~6.3.3]{TT} to a line bundle on $T_0$ that is ample by finite pullback \cite[Thm.~1.6]{FM}.

Finally, the composite $\widetilde{X} \to X \to M_0 \to Y^\BB$ is $G$-invariant on the dense pure open, so it descends to a morphism $Z \to Y^\BB$ mapping $Z \setminus Y^\nu$ into $Y^\BB \setminus Y$. Taking $K$ to be the schematic closure of $C$ in $Y^\BB$, the induced proper morphism $\overline{C'} \to K$ is finite over $C$; when $\dim C \le 1$, every curve component of $\overline{C'}$ meets $C'$ densely and dominates a curve in $K$, ruling out positive-dimensional fibers and making $\overline{C'} \to K$ finite automatically. This completes Theorem~\ref{thm:B}(ii).
\end{proof}

\begin{rem}\label{rem:maximal-general}
Whenever \emph{any} finite descent $\pi_0 : X \to T_0$ exists—even if \eqref{eq:P0} fails—the relative spectrum \eqref{eq:intersect} over $T_0$ still constructs the unique maximal finite descent of $X$: for any two finite descents $T_0, T_1$, the reduced image of $X$ in $T_0 \times T_1$ is finite over both with open $Y$, so its structure algebra over $T_0$ lies in $(j_{T_0})_*\cO_Y \cap (\pi_0)_*\cO_X$. Because $\pi_0$ has uniformly bounded finite fibers, it bounds $R$-chain lengths directly; replacing $P, P^0$ in \eqref{eq:localalgebra} by $T_0, Y$ and taking torsion killed by powers of the coherent ideal sheaf of $T_0 \setminus Y$ shows that this maximal descent again has topological fibers $R^*$ and analytic structure sheaf \eqref{eq:analytic-intersect}, whereas a conductor pushout \eqref{eq:pinching} may introduce further identifications at infinity through $K$.
\end{rem}

\subsection{A projective pinching that cannot carry period charts}\label{subsec:pinch-example}

Fix coordinates on three copies of the level-three modular curve $X(3) \simeq \PP^1$ with $\infty$ cuspidal on each, choosing identical cusp sets on the first two factors with $0$ cuspidal and $-1$ ordinary, and choosing an ordinary finite point $a$ on the third factor. On $\AAf^2_{t,y}$ consider the morphism
\begin{equation}\label{eq:pinchmap}
x = t^2 - 1, \qquad y = y, \qquad z = a + t(y - x),
\end{equation}
let $B \subset \AAf^2_{t,y}$ be the preimage of $Y(3)^3$, and pull back the ordered direct sum of the three universal elliptic variations. The monic equation $t^2=x+1$ proves finiteness. The image has equation $(z-a)^2=(x+1)(y-x)^2$, and $t=(z-a)/(y-x)$ off the diagonal proves birationality. Over $A=\CC[x,y]$, comparison of $A+(y-x)tA\subset A+tA$ gives conductor ideal $(y-x)(A+tA)$. Thus $C=\{y=x,z=a\}$ and $C'=\{y=t^2-1\}$ are reduced.

To see that $Y$ is the \emph{actual} period image under $\Gamma$ (with $M^+ = B$), observe that the block-diagonal period map lifts properly to the covering of $\Gamma(3)^3 \backslash \HH_1^3$ defined by $\Gamma$. Along the diagonal $y = x \neq -1$, a loop running to a small meridian around the ordinary point $x = -1$ and back lifts along $x = t^2 - 1$ to exchange $t$ and $-t$ while projecting to a null-homotopic loop in $Y(3)^3$; thus the two sheets over $C$ share identical $\Gamma$-lifted periods, and injectivity off $C$ together with properness identifies $Y$ algebraically with the hypersurface $(z-a)^2 = (x+1)(y-x)^2$ in $Y(3)^3$.

Choose a smooth projective SNC compactification of $B$ extending $(t,y)$ to $(\PP^1)^2$ that leaves neighborhoods of $(t,y) = (1,0)$ and $(-1,0)$—where only the cusp branches $x = 0$ and $y = 0$ meet transversely with independent logarithms and ordinary third coordinate $a$—unchanged. Take the CMCX $\cT$ with the face fan at every stratum except $(1,0)$, where we insert the diagonal ray. Thus $\Sigma_{\cT}(1,0)$ and $\Sigma_{\cT}(-1,0)$ differ even though the two marked cones agree. Because the variation on $B$ is proper ($V = B$) and all cones have dimension at most two, $X = X_{\cT}$ is projective by Theorem~\ref{thm:D}. On both branches of $C'$ with $x=y\to0$, the order vector is proportional to $(1,1)$. At $(1,0)$ it lies on the inserted ray, so the carrier has dimension one. At $(-1,0)$ it lies in the interior of the unsplit cone, so the carrier has dimension two. Equal pure periods therefore violate \eqref{eq:P0}, ruling out finite descent with the prescribed period charts.

Nevertheless, $Y^\nu = B$ gives $Z = X$ in Theorem~\ref{thm:conductor}(i), and the coordinate $t$ descends regularly to $X$: on any CLF, the first modular period $x$ is constant (either a fixed cusp or recorded by the orbit), so $x = t^2 - 1$ and connectedness force $t$ to be constant. The closure $\overline{C'} \subset X$ is therefore a section $\PP^1_t$ of $t : X \to \PP^1_t$. Taking $K = \PP^1_x$ with the double cover $t \mapsto t^2 - 1$, the square of any ample line bundle on $X$ restricts on $\overline{C'} \simeq \PP^1_t$ to an even-degree bundle pulled back from $\PP^1_x$, so Theorem~\ref{thm:conductor} produces a projective finite descent $T_0 = X \amalg_{\PP^1_t} \PP^1_x$ compactifying $Y$ by abandoning the one-cone period charts at $(\pm 1, 0)$. This shows that the period-chart hypothesis in Theorem~\ref{thm:B}(i) cannot be omitted.

\section{The exact orbit image}\label{sec:exact-orbit}

We next establish criteria for the existence of the exact orbit quotient $\barY_{\cT}$, testing only attained orbit flags without requiring a weak fan $\Sigma$ in the ambient Lie algebra.

\begin{defn}[Matching of attained pairs]\label{defn:matching}
A complex $\cT$ satisfies the \emph{matching condition} \eqref{eq:M} if for every pair of attained marked pairs $(\tau, \cN)$ and $(\nu, \cN')$ across all $\Gamma$-markings,
\begin{equation*}\tag{$\mathrm{M}$}\label{eq:M}
\tau^\circ \cap \nu^\circ \neq \varnothing \quad \text{and} \quad \cN \cap \cN' \neq \varnothing \quad \Longrightarrow \quad \tau = \nu.
\end{equation*}
\end{defn}

\begin{prop}\label{prop:rawcharts}
If $\cT$ satisfies \eqref{eq:M}, then the exact orbit image $\barY_{\cT}$ exists. More generally, $\barY_{\cT}$ exists if and only if $E_\orb \subset X_{\cT}^2$ is closed and, whenever finite germs of Lemma~\ref{lem:germ} are aligned to a common central pair, nearby $E_\orb$-equivalent points take equal slice values in \eqref{eq:slicepair}.
\end{prop}

\begin{proof}
Under \eqref{eq:M}, Lemma~\ref{lem:bound} forces any two aligned limit pairs of $E_\orb$-equivalent sequences to share a common carrier $\tau$ and flag (hence equal $\exp(\CC\tau)$-orbits), proving closedness of $E_\orb$, and forces the comparing element on a subsequence to stabilize $(\tau, \cN)$ and thus lie in $\Gamma_\tau$, forcing equal one-cone slice values near the center.

Assume now that $E_\orb$ is closed and aligned local slice values agree on $E_\orb$. Then $\barY_{\cT} = X_{\cT} / E_\orb$ is compact Hausdorff. Around any finite $E_\orb$-class, aligning the germs of Lemma~\ref{lem:germ} and shrinking to an $E_\orb$-saturated open neighborhood as in Section~\ref{subsec:closing} identifies $E_\orb$ with fiber equality of a proper finite map into $\cA_\sigma \times \cS_\sigma$, realizing the topological quotient locally as the reduced analytic image (with all branches included). On overlaps at a point corresponding to a face $\rho \preceq \sigma$, aligning representatives of the $\rho$-pair in both charts identifies the two reduced image germs biholomorphically via the ambient face transitions of Section~\ref{subsec:slices}, because Lemma~\ref{lem:germ} identifies each branch map with the canonical $\rho$-germ up to $\Gamma_\rho$. Thus the local reduced slice images glue to a compact reduced complex space $\barY_{\cT}$ restricting to $Y$ at $\sigma = 0$, with $X_{\cT} = \Stein(S \to \barY_{\cT})$ by \eqref{eq:rule}; necessity of the two conditions is immediate from Definition~\ref{defn:charts}.
\end{proof}

\begin{rem}[Self-intersections at deep principal level]\label{rem:self}
The proof of Proposition~\ref{prop:rawcharts} only needs \eqref{eq:M} for $\Gamma$-translates of \emph{one and the same} attained pair once $E_\orb$ is known to be closed. For any fixed finite cone system pulled back to a sufficiently deep principal congruence level, such self-matching holds automatically: by \cite[Thm.~2.2]{DR}, there are only finitely many nonidentity restrictions of $\Ad\gamma^{-1}$ to $\tau \cap \Ad\gamma\,\tau$ when relative interiors meet with a common orbit flag. Choosing a deep principal level $\Delta \triangleleft \Gamma$ eliminates all nonidentity integral moves on those finite lists, so any remaining self-comparison fixes a rational vector $N \in \tau^\circ$, preserves the common graded flags on $\Gr_\bullet^{W(N)}$, acts trivially on $\Gr_\bullet^{W(N)}$ by neatness and the positive-definite primitive Hodge metrics, and therefore satisfies $\Ad\gamma\,U = U$ for every $U \in \tau$ (since both $U$ and $\Ad\gamma\,U$ have pure type $(-1,-1)$ in the Deligne splitting of a common flag in $\cN \cap \Ad\gamma\,\cN$). Passing to a level cover does not, however, synchronize two \emph{distinct} cones without subdivision.
\end{rem}

\section{Finite comparisons of monodromy cones}\label{sec:comparisons}

Index the connected strata of $\widehat B$ by $i$, keeping separate labels even for identical cone images. For each $i$ fix a realization $\iota_i:\psigma_i\xrightarrow{\sim}\sigma_i\subset\mathfrak g_\RR$. The finiteness theorem of \cite[Thm.~2.2]{DR} concerns the realized cones. A \emph{comparison} is a partial linear isomorphism
\[
\Ad\gamma|_A : A \xrightarrow{\ \sim\ } A', \qquad A \subset \sigma_i,\quad A' \subset \sigma_j,\quad \gamma \in \Gamma,
\]
between closed rational polyhedral subcones. We retain only the restricted map. It acts on the corresponding parts of the CMCs by $\iota_j^{-1}\circ\Ad\gamma\circ\iota_i$. Stratum incidences supply such comparisons via the adjacency maps $\xi$ of Section~\ref{subsec:carriers}. Their images need not be faces of $\sigma_j$.

\begin{lem}[Simultaneous simplicial subdivision and coloring]\label{lem:simultaneous}
Any finite collection of comparisons on $\{\sigma_i\}$ containing all stratum incidences admits finite rational simplicial subdivisions of the cones $\sigma_i$ such that every comparison identifies subcomplexes, together with a piecewise linear map $c$ into a single fixed rational vector space that is invariant under all comparisons and linearly injective on the span of every simplex.
\end{lem}

\begin{proof}
Observe first that every rational subcone $C \subset \sigma_i$ generates a polarized nilpotent orbit: passing to the minimal face of $\sigma_i$ containing $C^\circ$ and translating a limiting flag on $\sigma_i$ by large fixed imaginary multiples of the omitted generators produces an orbit flag for that face, which restricts to an orbit flag for $C$ since a positive combination of generators of $C$ uses every generator of that face positively.

Adjoin identities and inverses to the given finite list of comparisons and consider all compositions (words) equipped with their maximal domains of definition. To see that this composition closure $\cA$ contains only finitely many partial linear maps, note first that for any fixed rational subcones $C, A$ in our charts, tests of the form
\begin{equation}\label{eq:fullint}
C \cap \Ad\gamma\,A \quad \text{with} \quad \dim(C \cap \Ad\gamma\,A) = \dim C > 0 \quad (\gamma \in \Gamma)
\end{equation}
produce only finitely many intersections and finitely many restricted linear maps $\Ad\gamma^{-1}|_{\RR C}$: replacing $A$ by its minimal face whose $\Ad\gamma$-translate contains the intersection puts the relative interior of $C \cap \Ad\gamma\,A$ inside both relative interiors, and an $\RR$-split orbit flag for $\Ad\gamma\,A$ restricts to one for the full-dimensional subcone $C \cap \Ad\gamma\,A \subset C$ and hence extends to one for $C$ by \cite[Lem.~3.4]{DR}, so Deng--Robles double-coset finiteness \cite[Thm.~2.2, Cor.~2.4 and Rem.~2.5]{DR} applies (using double cosets in the ambient integral group, with no finite-index assumption on $\Gamma$). Inducting now on $\dim C$, any word whose final domain on $C$ has full dimension $\dim C$ satisfies \eqref{eq:fullint} at every prefix, yielding finitely many domains and final linear maps; if instead the domain dimension drops at some step, there are finitely many possibilities right before the first dimension drop, finitely many next letters, and induction applies to the suffixes on each lower-dimensional image. Thus $\cA$ is finite.

Cut each $\sigma_i$ by all hyperplanes defining domains, images, and linear spans of maps in $\cA$ to form preliminary rational fans $\cP_i$, writing $P_i(x) \in \cP_i$ for the minimal closed cone containing $x \in \sigma_i$. For each $x \in \sigma_i$, set
\[
\Omega(x) = \bigcap_{\substack{\alpha : i \to j \text{ in } \cA \\ x \in \dom\alpha}} \big\{y \in \dom\alpha : \alpha(y) \in P_j(\alpha(x))\big\}.
\]
The identity is among the tests and $P_i(x)$ lies in each tested domain. The strict relative inequalities in the cut span put $x$ in $\Omega(x)^\circ$. At any point of that relative interior the same maps are active, with the same minimal cones. Indeed each tested domain is a subcomplex, and an active facet inequality can become an equality in the relative interior only if it vanishes identically. Thus these interiors partition each chart into finitely many pieces. At a boundary point the previous tests persist, some with smaller minimal cones, and additional comparisons can become active. The equalities among the previous inequalities cut out the minimal face through that point. Each face is therefore a union of pieces. For $x\in\dom\alpha$, composing the tests at $\alpha x$ with $\alpha$ shows $\alpha(\Omega(x))\subset\Omega(\alpha x)$. Applying the same argument to $\alpha^{-1}$ gives equality.

Triangulate the pieces in increasing dimension. Once their boundaries have a common triangulation, cone each boundary simplex to the ray through the sum of the primitive extremal generators of the piece in the integral endomorphism lattice. Distinct pieces of the same dimension meet along unions of already triangulated boundary pieces. Hence the resulting simplices form fans. Every comparison respects the construction, since $\Ad\gamma$ preserves the lattice. Take one further barycentric subdivision. For each nonzero cell $\beta$ of the triangulation let $b_\beta$ be the primitive generator of the ray of the sum of its primitive extremal generators. On the simplex indexed by $\beta_1\prec\cdots\prec\beta_l$ define $c$ by
\begin{equation}\label{eq:color}
c\!\left(\sum_{j=1}^l a_j b_{\beta_j}\right) = \sum_{j=1}^l a_j \mathbf{e}_{\dim \beta_j}, \qquad c(0) = 0,
\end{equation}
where $\mathbf{e}_1, \dots, \mathbf{e}_d$ is the standard basis in dimension $d = \max_i \dim\sigma_i$. Because strict flags have strictly increasing dimensions, $c$ is linearly injective on the span of every simplex and invariant under all comparisons in $\cA$.
\end{proof}

\subsection{Cofinality of matching subdivisions}\label{subsec:cofinal}

Collect all original cones $\sigma_i$ and their faces on $\widehat{B}$, and for every pair of faces $\alpha, \beta$ and every $\gamma \in \Gamma$ satisfying
\begin{equation}\label{eq:pairtest}
\alpha^\circ \cap \Ad\gamma\,\beta^\circ \neq \varnothing \quad \text{and} \quad (\alpha, F),\; (\Ad\gamma\,\beta, F) \text{ are nilpotent orbits for some } F \in \Dcheck,
\end{equation}
include the comparison $\Ad\gamma^{-1}$ on the entire closed intersection $\alpha \cap \Ad\gamma\,\beta$. Because pointwise centralizers fix both the intersection and the restricted linear map, \cite[Thm.~2.2]{DR} ensures that \eqref{eq:pairtest} yields only finitely many partial comparisons. For each prescribed CMCX $\cU$ include the partial identities on the cones $\iota_i(\ptau)$ for $\ptau\in\Sigma_{\cU}(i)$. Lemma~\ref{lem:simultaneous} produces a simplicial fan on each $\sigma_i$. Transport these fans back by $\iota_i^{-1}$ to obtain the local fans $\Sigma_{\cT_{\mathrm{ini}}}(i)$ of a common refining CMCX $\cT_{\mathrm{ini}}$. We call their marked realizations the \emph{initial cells}.

The reason \eqref{eq:pairtest} needs only original faces on $\widehat{B}$ is that every untwisted limiting flag $F_s$ attained on a toroidal modification over $b \in \widehat{B}$ differs from $F_b$ by exponentials in the original span $\CC\sigma_I$ via \eqref{eq:untwist}, and is therefore automatically an orbit flag for the \emph{entire} original cone $\sigma_I$ (whereas an arbitrary theoretical orbit flag for a small subcone need not extend to $\sigma_I$).

\begin{prop}[Cofinality of matching complexes]\label{prop:cofinal}
The CMCX $\cT_{\mathrm{ini}}$ of initial cells constructed from \eqref{eq:pairtest} and Lemma~\ref{lem:simultaneous}—as well as any further subdivision respecting the chosen partial comparisons—satisfies \eqref{eq:M}.
\end{prop}

\begin{proof}
At any point $s$ on a compatible toroidal modification, strict positivity of old boundary contact orders places $\tau_s^\circ$ inside the relative interior $\alpha^\circ$ of the original cone at the image of $s$ in $\widehat{B}$, and any common flag in $\cN_1 \cap \cN_2$ for two attained orbits is an orbit flag for both original cones $\alpha$ and $\Ad\gamma\,\beta$. Hence $\alpha \cap \Ad\gamma\,\beta$ was included in \eqref{eq:pairtest} and is a common subcomplex; two cells whose relative interiors meet inside $\alpha^\circ \cap \Ad\gamma\,\beta^\circ$ both belong to that subcomplex and therefore coincide.
\end{proof}

If one asks only for \eqref{eq:P0} rather than \eqref{eq:M}, a shorter list suffices: resolving the pure relation on $V \times_Y V$ as in Section~\ref{subsec:P0}, the common meridian logarithms along each connected stratum of the resolution give finitely many partial identifications between rational subcones of the original cones, and applying Lemma~\ref{lem:simultaneous} forces the minimal cells containing the common logarithm of any pair of pure-equivalent arcs to match directly.

\subsection{Constructibility of $E_\orb$ and the all-strata criterion}\label{subsec:Pall}

Return now to an arbitrary prescribed complex $\cT$.

\begin{lem}\label{lem:constructible}
Whether or not $E_\orb$ is closed, $E_\orb$ is a constructible subset of $X_{\cT} \times X_{\cT}$.
\end{lem}

\begin{proof}
Choose a matching refinement $\cU$ of $\cT$ via Proposition~\ref{prop:cofinal}, giving algebraic morphisms $X_{\cT} \xleftarrow{\,b\,} X_{\cU} \xrightarrow{\,\pi\,} \barY_{\cU}$ (Theorem~\ref{thm:A}, Proposition~\ref{prop:rawcharts}, and Section~\ref{subsec:closing}). Stratify a common smooth source $S$ over each $Z_I^*$ by the carriers $(\ptau,\ptheta)\in\Sigma_{\cT}(I)\times\Sigma_{\cU}(I)$. Write $\tau,\theta$ for their realizations and retain strata with $\dim\theta=\dim\tau$. For each pair of such strata admitting an element of $\Gamma$ carrying $(\tau_1, \theta_1)$ to $(\tau_2, \theta_2)$, take the fiber product locus over $\barY_{\cU}$ and project to $X_{\cT}^2$. Because neatness forces any stabilizer of $\theta_2$ to fix its primitive extremal rays and hence fix $\RR\theta_2 = \RR\tau_2$ pointwise, every projected point lies in $E_\orb$; conversely, for any pair in $E_\orb$, choosing a realized cell $\theta\subset\tau$ of the finer fan with $\dim\theta=\dim\tau$ and $\theta^\circ \subset \tau^\circ$ and taking arcs in direction $\theta^\circ$ preserving leading units via Lemma~\ref{lem:directions} leaves the $X_{\cT}$-points unchanged while matching their $\barY_{\cU}$-images ($\CC\theta = \CC\tau$). By Chevalley's theorem, $E_\orb$ is constructible.
\end{proof}

Pulling $E_\orb$ back to $S \times S$, decomposing by pairs of generic strata and decomposing each constructible piece into finitely many smooth locally closed strata, choose an SNC resolution of the closure of each piece. On a dense simply connected sector near a boundary stratum of the resolution, generic $E_\orb$-equality provides a comparing element $\gamma \in \Gamma$ carrying the generic carrier $\rho_1$ and generic orbit to $\rho_2$ and its orbit, where $\rho_1 \preceq \sigma$ and $\rho_2 \preceq \nu$ are faces of the special carriers at the center. Require on every such piece and connected resolution stratum
\begin{equation*}\tag{$\mathrm{P}_{\mathrm{all}}$}\label{eq:Pall}
\Ad\gamma\,\sigma = \nu.
\end{equation*}
(Restricting \eqref{eq:Pall} to the pure pieces recovers \eqref{eq:P0}.)

\begin{prop}\label{prop:charttest}
For a prescribed complex $\cT$, the exact orbit image $\barY_{\cT}$ exists if and only if \eqref{eq:Pall} holds, for which one test per connected resolution stratum on each piece suffices.
\end{prop}

\begin{proof}
On a dense simply connected sector of a piece, as $\gamma$ ranges over the countable set carrying $\rho_1$ to $\rho_2$, equality of the generic $\exp(\CC\rho_2)$-orbits in the Hausdorff $\rho_2$-slice \eqref{eq:slicepair} cuts out a countable cover by closed analytic subsets; one of them contains a nonempty open set and therefore holds across the entire connected sector. Any two such generic comparisons differ on the left by $\operatorname{Stab}_\Gamma(\rho_2, \cN_{\rho_2}) = \Gamma_{\rho_2} \subset \Gamma_\nu$, which centralizes $\nu$ pointwise, while changing branches around the resolution boundary multiplies by translations in $\Gamma_\sigma$ and $\Gamma_\nu$; hence \eqref{eq:Pall} is well defined and locally constant along each connected resolution stratum.

When \eqref{eq:Pall} holds, the aligned special slice maps agree on the dense open piece and hence at the boundary by continuity; properness of the finitely many resolutions implies that $E_\orb$ is closed and that aligned central markings force the surviving transport into $\Gamma_\sigma$, so nearby equivalent pairs share identical slice values and Proposition~\ref{prop:rawcharts} constructs $\barY_{\cT}$. Conversely, if $\barY_{\cT}$ exists, equality in the special slice on the dense piece forces the generic pairs to agree modulo $\Gamma_\nu$, and any other generic comparing element differs by $\Gamma_{\rho_2}$, proving \eqref{eq:Pall} and completing Theorem~\ref{thm:B}(iii).
\end{proof}

\section{Two independent obstructions and their repairs}\label{sec:obstructions}

\subsection{A surface failing finite descent}\label{subsec:twosheet}

Let $Y(3) \subset X(3) \simeq \PP^1$ be the fine level-three modular curve, choose a smooth connected double cover $C \to X(3)$ branched at two interior points and unramified over the cusps \cite[\S2.1]{HW}, set $C^0 = C \times_{X(3)} Y(3)$, and equip
\[
B = C^0 \times Y(3) \longrightarrow Y = Y(3) \times Y(3)
\]
with the pulled-back ordered direct sum of the two universal elliptic variations. Composing loops in $C^0$ with contractible branch-point meridians when needed shows that the actual monodromy group is the full product $\Gamma(3) \times \Gamma(3)$, so the period map on $B$ is finite onto $Y$ and $M^+ = B$.

Over a fixed cusp pair of $X(3)^2$, $C \times X(3)$ contains two points $a$ and $b$. The CMCs $\psigma_a$ and $\psigma_b$ have the same realization in compatible markings. Insert the diagonal ray in $\Sigma_{\cT}(a)$ and leave $\Sigma_{\cT}(b)$ unsubdivided, as permitted by \cite[Def.~4.4]{DT} for distinct strata. The compatible smooth surface is $\operatorname{Bl}_a(C \times X(3))$, and along the open exceptional curve $\{q_2 = c q_1\}$ ($c \in \CC^*$) quotienting by the diagonal logarithm retains the invariant difference $\frac{3}{2\pi\mathrm{i}}\log c$ modulo cusp translations; thus no positive-dimensional CLFs exist and $X_{\cT} = \operatorname{Bl}_a(C \times X(3))$. Approaching $a$ and $b$ on the two sheets along identical pure periods $(q_1, q_2) = (z, cz)$ ($z \to 0$, $c \in \CC^*$), the limits fill the dense torus of the exceptional $\PP^1$ over $a$ and give the single point $b$ on the second sheet. Closure adds both endpoints, so $R\supset\PP^1\times\{b\}$, violating Theorem~\ref{thm:galois}(ii) and excluding \emph{every} finite descent (even to singular targets). Passing to the least equivariant refinement \eqref{eq:least-equiv} inserts the diagonal ray at $b$ as well, repairing finite descent via the degree-two flat base change $\operatorname{Bl}_{\{a,b\}}(C \times X(3)) \to \operatorname{Bl}_{\mathrm{cusp}}(X(3)^2) = \barY_{\cT} = \barY_{\cT}^+$.

\subsection{A smooth threefold with nonprojective connected completion}\label{subsec:ninecones}

Take $B = Y(3)^3 \subset X(3)^3$ with the ordered direct sum of three elliptic variations, and fix one triple cusp $b$. Take the face fans elsewhere. We describe $\Sigma_{\cT}(b)$ by giving the realizations of its maximal cells. Letting $e_1, e_2, e_3$ be the primitive cusp logarithms in the three factors, set $w = e_1 + e_2 + e_3$ and $u_i = w + e_i$, and subdivide the positive octant into the nine 3-cones
\begin{equation}\label{eq:ninecones}
\langle e_i, e_j, u_j\rangle, \qquad \langle e_i, u_j, u_i\rangle, \qquad \langle w, u_i, u_j\rangle
\end{equation}
as $(i,j,k)$ runs over the three cyclic permutations of $(1,2,3)$ (Figure~\ref{fig:cones}, left). On the simplex slice $\sum x_i = 1$, the inner triangle with vertices $u_i/4$ is homothetic to $(e_1, e_2, e_3)$ about $w/3$ and the outer trapezoids carry cyclic diagonals $[e_i, u_j/4]$. Every cone in \eqref{eq:ninecones} has determinant $\pm 1$, defining a smooth proper algebraic toroidal modification $Z \to X(3)^3$ (glued étale-locally over the chosen triple cusp). Because residual torus characters orthogonal to each carrier span together with nondegenerating modular coordinates separate points on every toric stratum of $Z$, $Z$ has no positive-dimensional CLFs and $X_{\cT} = Z = \barY_{\cT}^+ = \barY_{\cT}$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=1.18, every node/.style={font=\small}]
  \begin{scope}[xshift=0cm]
    \coordinate (E1) at (2, 3.4641);
    \coordinate (E2) at (0, 0);
    \coordinate (E3) at (4, 0);
    \coordinate (W)  at (2, 1.1547);
    \coordinate (U1) at (2, 1.7321);
    \coordinate (U2) at (1.5, 0.8660);
    \coordinate (U3) at (2.5, 0.8660);

    \draw[thick, black!80] (E1) -- (E2) -- (E3) -- cycle;
    \draw[thick, black!80] (U1) -- (U2) -- (U3) -- cycle;
    \draw[thick, black!80] (E1) -- (U1) (E2) -- (U2) (E3) -- (U3);
    \draw[thick, black!80] (W) -- (U1) (W) -- (U2) (W) -- (U3);

    \draw[very thick, orange!85!red] (E1) -- (U2);
    \draw[very thick, orange!85!red] (E2) -- (U3);
    \draw[very thick, orange!85!red] (E3) -- (U1);

    \foreach \p in {E1,E2,E3,W,U1,U2,U3} {
      \fill[black!85] (\p) circle (1.7pt);
    }
    \node[above] at (E1) {$e_1$};
    \node[below left] at (E2) {$e_2$};
    \node[below right] at (E3) {$e_3$};
    \node[below=8pt] at (2, 0) {Nine cones (nonprojective)};
  \end{scope}

  \begin{scope}[xshift=5.8cm]
    \coordinate (E1) at (2, 3.4641);
    \coordinate (E2) at (0, 0);
    \coordinate (E3) at (4, 0);
    \coordinate (W)  at (2, 1.1547);
    \coordinate (U1) at (2, 1.7321);
    \coordinate (U2) at (1.5, 0.8660);
    \coordinate (U3) at (2.5, 0.8660);
    \coordinate (V1) at (1.6, 1.3856);
    \coordinate (V2) at (2.0, 0.6928);
    \coordinate (V3) at (2.4, 1.3856);

    \draw[thick, black!80] (E1) -- (E2) -- (E3) -- cycle;
    \draw[thick, black!80] (U1) -- (U2) -- (U3) -- cycle;
    \draw[thick, black!80] (E1) -- (U1) (E2) -- (U2) (E3) -- (U3);
    \draw[thick, black!80] (W) -- (U1) (W) -- (U2) (W) -- (U3);

    \draw[thick, black!80] (E1) -- (U2) (E2) -- (U1);
    \draw[thick, black!80] (E2) -- (U3) (E3) -- (U2);
    \draw[thick, black!80] (E3) -- (U1) (E1) -- (U3);

    \foreach \p in {E1,E2,E3,W,U1,U2,U3} {
      \fill[black!85] (\p) circle (1.7pt);
    }
    \foreach \v in {V1,V2,V3} {
      \fill[orange!85!red] (\v) circle (2.2pt);
    }
    \node[above] at (E1) {$e_1$};
    \node[below left] at (E2) {$e_2$};
    \node[below right] at (E3) {$e_3$};
    \node[below=8pt] at (2, 0) {Fifteen cones (projective repair)};
  \end{scope}
\end{tikzpicture}
\caption{Cross-sections by $\sum x_i = 1$ in Section~\ref{subsec:ninecones}. The inner vertices are $u_i/4$ and the center is $w/3$. On the left, the three cyclic diagonals $\langle e_i, u_j\rangle$ yield incompatible curve degrees summing to zero; on the right, star-subdividing at $v_i/5$ (orange) restores projectivity.}
\label{fig:cones}
\end{figure}

Any Cartier divisor class on $Z$ differs from a pullback from $X(3)^3$ by $\sum_{i=1}^3 a_i D_{u_i} + a_w D_w$. Along the complete toric curve $P_i \simeq \PP^1$ corresponding to the internal wall $\langle e_i, u_j\rangle$, the wall relation $u_i + e_j = e_i + u_j$ gives $D_{u_i}\cdot P_i = D_{e_j}\cdot P_i = 1$, $D_{e_i}\cdot P_i = D_{u_j}\cdot P_i = -1$, and zero against all remaining boundary divisors, so the intersection degrees of the divisor on $P_1, P_2, P_3$ are
\[
a_1 - a_2, \qquad a_2 - a_3, \qquad a_3 - a_1.
\]
Because their sum is zero, they cannot all be strictly positive, proving that $X_{\cT} = Z$ is nonprojective and showing that the dimension-two bound in Theorem~\ref{thm:D} is sharp.

\emph{Projective repair.} Performing regular two-ray star subdivisions on the three walls by inserting $v_i = e_i + u_j = e_j + u_i$ produces fifteen unimodular cones (Figure~\ref{fig:cones}, right). Interpolating the ray heights
\[
h(e_i) = 0, \qquad h(u_i) = 1, \qquad h(w) = \tfrac{9}{10}, \qquad h(v_i) = \tfrac{101}{100}
\]
linearly on each cone gives (after scaling by $100$) the linear forms $(10,10,70)$ on $\langle w, u_1, u_2\rangle$ and $(0,0,101)$, $(1,0,99)$, $(1,1,97)$, $(0,1,99)$ cyclically around $v_1$ on the trapezoid $(e_1, e_2, u_2, u_1)$. Evaluating on all ten rays yields equality on each cone's three generators and strict excess $\ge 1$ on every non-generator ray, so $h$ is strictly concave across the fifteen cones and realizes the projective repair via the monomial blowup \eqref{eq:monomial-ideal} (trivial off the chosen cusp).

\subsection{A finite descent retaining moving adjacent extensions}\label{subsec:A2check}

Equip $C^0 \times \cA_2(3) \to Y(3) \times \cA_2(3)$ (where $C^0 \to Y(3)$ is the double cover of Section~\ref{subsec:twosheet}) with the direct-sum variation, cusp rays on the first factor, and the Igusa toroidal fan on $\cA_2(3)$ \cite[Ch.~III]{AMRT}. The connected and exact orbit spaces form the degree-two cover
\[
X_{\cT} = C \times \overline{\cA}_2(3)_\Ig \longrightarrow X(3) \times \overline{\cA}_2(3)_\Ig = \barY_{\cT}^+ = \barY_{\cT}.
\]
Over a rank-one cusp with period matrix $\begin{psmallmatrix}\tau & z \\ z & \omega\end{psmallmatrix}$ and normal coordinate $\exp(2\pi\mathrm{i}\omega/3)$, holding the first factor and a general $\tau \in \HH_1$ fixed lets $z/3$ sweep out a smooth complete elliptic fiber of the Igusa boundary surface \cite[\S2]{HW}, along which the limiting weight-one Hodge line $\CC(a_1 + \tau b_1 + zb_2)$ ($W_0 = \CC b_2$) has fixed graded period $\tau$ and moving adjacent extension $z$. Taking $E$ to be the reduced Igusa boundary pulled back from $\overline{\cA}_2(3)_\Ig$, each boundary polygon line has self-intersection $-2$ in both incident boundary surfaces and meets the third boundary surface at two triple points \cite[Prop.~2.8]{HW}, giving $(-E)\cdot P_0 = -(-2-2+1+1) = 2$ on polygon lines and $(-E)\cdot F_\tau = 6$ on smooth elliptic fibers. Since these exhaust the curves contracted at level zero, $-E$ is relatively ample over the Satake--Baily--Borel base, illustrating \eqref{eq:proj} with a positive-dimensional moving adjacent locus preserved under finite descent.

\subsection{Two local-ring comparisons}\label{subsec:localrings}

\begin{ex}[Interior cusp of the open period image]\label{ex:cuspcurve}
Map $\PP^1_t$ into $X(3)^2$ (with $0 \in X(3)$ ordinary) via $t \mapsto (t^2, t^3)$, delete preimages of cusps, and pull back the ordered sum of elliptic variations. Because $\Gamma(3)^2$ acts freely on $\HH_1^2$, the block-diagonal lift to the actual monodromy quotient is a covering over its image, so $Y$ has the cuspidal local ring $\CC\{t^2, t^3\}$ at $t = 0$ while $M^+$ is smooth. Here \eqref{eq:intersect} imposes the derivative condition $f'(0) = 0$ on $\CC\{t\}$—an interior local-ring condition invisible to set-theoretic fiber cardinalities.
\end{ex}

\begin{ex}[Boundary node obstructing $\barY_{\cT} \to Y^\BB$]\label{ex:node}
Even when $Y$ is smooth, the second arrow $\barY_{\cT}^+ \to \barY_{\cT}$ in \eqref{eq:tower} can be nontrivial and obstruct comparison with $Y^\BB$. Fix coordinates $x, y$ on two copies of $X(3)$ with $0, \infty$ cuspidal, and consider on $\PP^1_t$ (with cusp preimages deleted)
\begin{equation}\label{eq:nodecurve}
x = \epsilon(t^2 - 1), \qquad y = x + tx^2 \qquad (0 < \epsilon \ll 1).
\end{equation}
Since $t = (y - x)/x^2$ is regular on the image, $Y \simeq B$ is smooth, $X_{\cT} = \PP^1_t$, and the uncorrected moderate-growth ring \cite[Def.~5.1]{BFMT} gives $Y^\BB = \PP^1_t$. At $t = \pm 1$, both factors degenerate simultaneously to $x = y = 0$ with meridian logarithm $N_1 + N_2$ and width-three cusp coordinates $q_1 = c_1 x(1 + d_1 x + \cdots)$, $q_2 = c_2 y(1 + d_2 y + \cdots)$ ($c_1 c_2 \neq 0$). Continuing logarithms along the real interval $-1 < t < 1$ (where $y/x = 1 + tx > 0$), $\log(q_2/q_1)$ approaches the same limit $\log(c_2/c_1)$ as $t \to \pm 1$, so the two boundary points share the exact same marked pair in $E_\orb$.

In the slice coordinates $(q_1, \log(q_2/q_1))$ of \eqref{eq:slicepair}, the two branches $t = \pm 1$ meet transversely at $x = 0$ because
\[
\frac{q_2}{q_1} = \frac{c_2}{c_1}\Big(1 + (d_2 - d_1 \pm 1)x + O(x^2)\Big).
\]
By Proposition~\ref{prop:rawcharts}, $\barY_{\cT}$ glues $t = 1$ and $t = -1$ into an ordinary boundary node, admitting no morphism $\barY_{\cT} \to Y^\BB = \PP^1_t$ extending $\mathrm{id}_Y$, whereas $\barY_{\cT}^+ = \PP^1_t$ keeps the two ends separate.

Comparing the normalization quotients in Examples~\ref{ex:cuspcurve} and~\ref{ex:node} isolates the two length-one local-ring conditions:
\begin{align*}
0 &\longrightarrow \CC\{t^2, t^3\} \longrightarrow \CC\{t\} \xrightarrow{\ f \mapsto f'(0)\ } \CC \longrightarrow 0,\\
0 &\longrightarrow \CC\{s, r\}/(sr) \longrightarrow \CC\{s\} \oplus \CC\{r\} \xrightarrow{\ (f,g) \mapsto f(0) - g(0)\ } \CC \longrightarrow 0 \qquad (s = t - 1,\; r = t + 1).
\end{align*}
In \eqref{eq:intersect}, the interior derivative condition $f'(0) = 0$ is mandatory because the cusp lies inside $Y$, whereas at the boundary node $t = \pm 1 \notin Y$ the two smooth branches are permitted independent boundary values on $\barY_{\cT}^+$, enabling $\barY_{\cT}^+ \to Y^\BB$. Proposition~\ref{prop:derivative} will later exhibit an analogous derivative obstruction on a boundary adjacent image.
\end{ex}

\part{The projective construction}\label{part:II}

\section{The pure and boundary period maps}\label{sec:boundarymaps}

We turn now to the positivity and adjacent-period statements of Theorems~\ref{thm:C} and~\ref{thm:D}. Except where finite descent to $\barY_{\cT}^+$ or $\barY_{\cT}$ is explicitly invoked, the arguments in Part~\ref{part:II} depend only on a smooth projective compatible model $\overline{B} = S$. Write $V \subset \overline{B}$ and $\Phi$ for the filled pure locus and its period map on $\overline{B}$, $q = q_{\cT} : \overline{B} \to X = X_{\cT}$ for the connected contraction, and $\LB$ (in additive notation) for the canonical Schmid extension of the Griffiths determinant line bundle \cite[Def.~2.11]{BFMT},
\[
L_B = \bigotimes_p \det F^p.
\]
Since tensoring by $\det \mathbb{V}$ alters $L_B$ only by a torsion character, we may apply a Tate twist whenever convenient so that the Hodge structures are effective.

We use $D_i,D_I,D_I^*$ on the final model to distinguish its boundary strata from $Z_i,Z_I,Z_I^*$ on $\widehat B$. For each connected open boundary stratum $D_I^*$ of $\overline{B}$ (allowing $I = \varnothing$ with $D_\varnothing = \overline{B}$), let $D_I$ be its closure and $U_I = D_I^{\mathrm{w}} \subset D_I$ be the union of strata in $D_I$ sharing the monodromy weight filtration $W_I$ in an incidence marking. Let $C_I$ be the pointwise centralizer in the rational isometry group fixing every individual $N_i$ ($i \in I$), set $\Gamma_I = C_I(\QQ) \cap \Gamma$, and define the unipotent normal subgroups
\[
C_{I,\CC}^{-a} = \big\{g \in C_I(\CC) : g \text{ acts as the identity on } W_{I,k}/W_{I,k-a} \text{ for all } k\big\}.
\]
Writing $\cM_I \subset \Dcheck$ for the complex submanifold of flags defining mixed Hodge structures polarized by $\sigma_I$, the Green--Griffiths--Robles adjacent and graded boundary period maps \cite[\S\S2.3--2.4, (2.6), (2.16)--(2.21)]{GGR2} take the form
\begin{equation}\label{eq:GGRmaps}
U_I \xrightarrow{\ \Theta_I\ } \Gamma_I \backslash \cM_I^1 \longrightarrow \Gamma_I \backslash \cD_I, \qquad \cM_I^1 = C_{I,\CC}^{-2}\backslash\cM_I, \quad \cD_I = C_{I,\CC}^{-1}\backslash\cM_I,
\end{equation}
with graded composite $\Phi_I : U_I \to \Gamma_I\backslash\cD_I$. Because flat continuation along $D_I^*$ (or orientation of normal circle bundles \cite[Lem.~2.11]{GGR2}) preserves the individual labels $i \in I$, the monodromy ambiguity along $D_I^*$ lies in the pointwise centralizer $\Gamma_I$ even when two distinct generators $N_i, N_j$ happen to be conjugate in $\Gamma$. Whenever $I \subset J$ with $W_I = W_J$, compatible markings embed $\cM_J \subset \cM_I$ and the extra exponentials act through $C_{I,\CC}^{-2}$; by \cite[App.~B, (B.19)]{GGR1} and \cite[Lems.~3.1, 3.7, 3.8]{GGR2}, $U_I$ is Zariski open in $D_I$ and both maps in \eqref{eq:GGRmaps} extend holomorphically and properly across $U_I$.

The index matters here. The group $\Gamma_I$ centralizes every labelled logarithm, whereas $\Gamma_\sigma$ in Section~\ref{subsec:onecone} is the translation group of a single realized cone.

Two structural properties of \eqref{eq:GGRmaps} allow arbitrary subgroups $\Gamma$ (with torsion or infinite index) and trivial meridians:
\begin{enumerate}[(1)]
\item \emph{Proper discontinuity on $\cM_I^1$.} Fix a rational polarizing vector $N \in \sigma_I^\circ$. Over any compact set of graded flags, the positive-definite primitive $N$-Hodge metrics are uniformly comparable to a fixed Euclidean metric, leaving only finitely many graded integral actions meeting two compact sets. For a fixed graded action, rational splittings place the weight-drop-one translational difference in a bounded-denominator lattice inside a weight $-1$ real Hodge structure $H_\RR$, on which projection $H_\RR \to H_\CC / F^0 H_\CC$ is an $\RR$-linear isomorphism uniformly bounded below over compact graded sets, while $C_{I,\CC}^{-2}$ acts trivially on $\cM_I^1$. Thus the effective quotient of $\Gamma_I$ acts properly discontinuously on $\cM_I^1$.
\item \emph{Properness of $\Phi_I$ on $U_I$.} By \cite[Lem.~B.10]{GGR1}, $U_I \subset D_I$ is precisely the common trivial-monodromy locus for the polarized primitive graded pure variations on $D_I^*$. Applying the interior properness argument below to the product of their arithmetic period quotients and lifting continuously to the Hausdorff quotient $\Gamma_I\backslash\cD_I$ establishes properness of $\Phi_I$ (and hence of $\Theta_I$), including across boundary divisors with $N_i = 0$.
\end{enumerate}

\subsection{The level-zero contraction and interior filling}\label{subsec:levelzero}

By \cite[Thm.~1.1]{BBT} and \cite[Cor.~2.11]{BBTm} (see also Lemma~\ref{lem:ordinarylift} and Section~\ref{subsec:actualim} for finiteness over the arithmetic quotient at arbitrary index), $Y = \Phi(V) \subset \Gamma\backslash\perdom$ is a quasi-projective algebraic variety, $\Phi$ is algebraic and Griffiths transverse in the sense of \cite[\S5]{BFMT}, and \cite[Thm.~5.2]{BFMT} yields the level-zero Stein factorization
\begin{equation}\label{eq:levelzero}
\overline{B} \xrightarrow{\ p\ } M_0 \xrightarrow{\ \nu\ } Y^\BB, \qquad p_*\cO_{\overline{B}} = \cO_{M_0}, \qquad s\LB = p^*H_0,
\end{equation}
where $M_0$ is normal projective, $\nu$ is finite, and $H_0$ is the pullback of an ample line bundle on $Y^\BB$ for a sufficiently divisible integer $s > 0$. By \eqref{eq:untwist} and normality of $M_0$, \eqref{eq:levelzero} persists unchanged across all logarithmic modifications of $\overline{B}$.

Writing $D_+ \subset \overline{B}$ for the union of boundary divisors with nonzero monodromy logarithm, we have
\begin{equation}\label{eq:pureopen}
V = \overline{B} \setminus D_+ = (\nu p)^{-1}(Y), \qquad M^+ = p(V) = \nu^{-1}(Y).
\end{equation}
Indeed, \eqref{eq:untwist} extends the pure period map across $N_i = 0$ into $Y$; conversely, around any period lift of a point of $Y$, choose a small $\perdom$-ball meeting only finite-stabilizer translates, so that a punctured chart mapping near that point in $Y$ lifts on its universal cover into that single ball, forcing its unipotent local monodromies to lie in a finite stabilizer and hence to be trivial. Thus $V \to Y$ is proper and surjective, and $\pi_1(B) \twoheadrightarrow \pi_1(V)$ preserves $\Gamma$.

\begin{prop}[Prescribed interior Stein quotient]\label{prop:openquot}
Let $f_B : B \to M$ be a surjection with connected fibers through which $\Phi|_B$ factors holomorphically with discrete fibers, assuming either that $f_B$ is algebraic with $M$ normal or that $f_B$ is an analytic Stein quotient with $(f_B)_*\cO_B^\an = \cO_M^\an$. Then $p|_B = \eta \circ f_B$ for a canonical Zariski open immersion $\eta : M \hookrightarrow M^+$ (which endows $M$ with its algebraic structure in the analytic case, and is an isomorphism whenever $\Phi|_B$ is proper).
\end{prop}

\begin{proof}
Let $\alpha:M\to Y$ be the induced map. Each connected $f_B$-fiber maps by $p$ to one point of a finite $\nu$-fiber. This defines $\eta$ set-theoretically. In the algebraic case the reduced closure of the image of $(f_B,p|_B)$ in $M\times M_0$ is proper over $M$. The image is constructible, so its analytic and algebraic closures agree. By continuity the closure lies over the graph of $\alpha$ under $\mathrm{id}\times\nu$. Thus its projection to $M$ is finite, and it is generically of degree one since the constructible image contains a dense open of the closure. Normality gives a morphism $\eta:M\to M^+$. Its fibers are discrete, hence finite. Over a dense open of $M_0$ the smooth connected fibers of $p$ meet $B$. Each such fiber is irreducible and its intersection with $B$ maps onto the discrete $\eta$-fiber. Thus $\eta$ is birational and the assertion follows from Zariski's main theorem.

In the analytic case the Stein sheaf identity implies normality of $M$. Indeed $M$ is reduced and irreducible. Surjectivity and Sard's theorem give full rank over a smooth point of $M$, hence on a dense open of $B$. A meromorphic germ integral over the local holomorphic functions therefore pulls back meromorphically, extends by normality of $B$, and descends by the sheaf identity. The map from $B$ to the finite space $M\times_{Y^\BB}M_0$ over $M$ induces a homomorphism of its finite algebra to $\cO_M$, defining a section. Thus $\eta$ is holomorphic. The preceding dense-open argument gives generic degree one. At each point the local finite mapping theorem gives a finite germ, surjective by dimension and local irreducibility. Its degree is one, so normality makes it an isomorphism. Two distinct preimages would give two disjoint inverse charts over a common open. Finally the constructible image $p(B)$ is analytically open and hence Zariski open, by taking the closure of its constructible complement. If $\Phi|_B$ is proper, then $V=B$ and $\eta$ is onto.
\end{proof}

\begin{prop}[Actual open image prior to filling]\label{prop:unfilled}
The unfilled image $Y_B = \Phi(B)$ (with its reduced subspace structure) embeds as a Zariski open subvariety of some projective variety if and only if $Y_B$ is topologically open in $Y$, in which case every compactification of $Y$ in Theorem~\ref{thm:C} also compactifies $Y_B$, and the preimage of $Y_B$ in $X$ equals $\eta(M)$ if and only if $\eta(M) = f^{-1}(Y_B)$ (which holds whenever $M \to Y_B$ is finite).
\end{prop}

\begin{proof}
Since $Y_B$ is dense in $Y$, any open embedding of $Y_B$ into a projective variety makes $Y_B$ locally compact, hence open in its Hausdorff closure $Y$; conversely, openness in $Y$ plus constructibility of $Y \setminus Y_B$ makes $Y_B \subset Y$ Zariski open. When $M \to Y_B$ is finite, $\eta(M) \hookrightarrow f^{-1}(Y_B)$ is both proper and dense over $Y_B$, hence surjective. (Deleting the curve $t = t_0 \neq 0$ with $x_0 = t_0^2 - 1$ ordinary from \eqref{eq:pinchmap} leaves $\Gamma$ unchanged while omitting all of $\{t = t_0\}$ from $Y_B$ except the single point $(x_0, x_0, a)$ still hit at $-t_0$, showing that $Y_B$ need not be open in $Y$ without filling.)
\end{proof}

\begin{lem}[Vertical subvarieties of $p$]\label{lem:vertical}
Let $Z \subset \overline{B}$ be an integral projective subvariety whose general point lies in $D_I^*$ (allowing $I = \varnothing$). Then $p(Z)$ is a single point if and only if the marked graded flags on $\Gr_\bullet^{W_I}$ are locally constant along $Z \cap D_I^*$, in which case $Z \subset U_I$. Conversely, $p$ is constant on every connected fiber of $\Phi_I$ on $U_I$.
\end{lem}

\begin{proof}
At any deeper boundary contact of $D_I$ with limiting flag $F_*$, writing the holomorphic factor in \eqref{eq:untwist} on the opposite Deligne cell as $g(t,z)F_*$ ($\log g \in \mathfrak{u}_-$), logarithmic horizontality along $D_I$ forces $\Ad(g^{-1})N_i - N_i \in F_*^{-1}\mathfrak{g}_\CC \cap \mathfrak{g}_{\le -2,\bullet} = 0$ for every $i \in I$, so $g$ (as well as the remaining contact exponentials) commutes with all $N_i$ ($i \in I$). Thus $W_I$ has constant Hodge filtration ranks along $D_I$ and the induced flags on $\Gr_\bullet^{W_I}$ coincide with the untwisted canonical extensions of the graded pure variations on $D_I^*$ (cf.\ \cite[\S2.5.2]{BFMT}), with no parabolic jump at extra contacts.

On the normalization $\widetilde C$ of a complete integral curve meeting $D_I^*$ generically, taking determinants now expresses $\deg_{\widetilde C}\LB$ as the sum of extended Griffiths degrees of the \emph{full} graded variations. Equivalently, the primitive part in weight $w+r$ contributes $r+1$ copies of its degree, one for each term in the Lefschetz string. The Tate shifts change the determinant products only by powers of flat determinants of degree zero. Apply \cite[Thm.~5.2]{BFMT} to the polarized primitive variations. Each term is nonnegative, with equality precisely for constant periods, whose marked lifts are locally constant by countability. In that case properness of $\Phi_I$ on $U_I$ places the entire curve in $U_I$.

For higher-dimensional $Z$, take curves on a resolution through a general point and any given point, meeting the generic stratum. Equivalently, one can use successive general ample sections through these points, with irreducibility by Bertini. The degree test and \eqref{eq:levelzero} give the first assertion, including $Z\subset U_I$. Conversely, a connected $\Phi_I$-fiber is compact analytic in $\overline B$ and hence projective. On each smooth stratum lying in $U_I$, the marked graded flags agree with those computed with the common weight filtration. Applying the same test to curves in the fiber shows that $p$ contracts it.
\end{proof}

\begin{lem}\label{lem:toM0}
For every complex $\cT$, there is a unique morphism $b : X_{\cT} \to M_0$ satisfying $p = b \circ q_{\cT}$, restricting to an isomorphism over $M^+$.
\end{lem}

\begin{proof}
Along any stratum of a connected fiber of $q_{\cT}$, $\exp(\CC\tau)$ lowers the weight filtration by two and therefore acts trivially on the graded flags, leaving at most countably many marked graded values; since proper $\Phi_I$-fibers have finitely many connected components and $p$ is constant on each by Lemma~\ref{lem:vertical}, $p(q_{\cT}^{-1}(x))$ is connected and countable, hence a single point. Descent via $(q_{\cT})_*\cO_{\overline{B}} = \cO_{X_{\cT}}$ yields $b$, which restricts to an isomorphism over $M^+$ because both $q_{\cT}|_V$ and $p|_V$ are the Stein factor of $V \to Y$ by \eqref{eq:pureopen}.
\end{proof}

\begin{rem}[Role of the carrier construction]\label{rem:whycarriers}
Two normal proper connected contractions of $\overline{B}$ sharing $M^+$ compare by a morphism if and only if every complete curve contracted by the first is contracted by the second. Blowing up a smooth point of a single-factor cusp divisor on $X(3)^2$ (where the second elliptic period is fixed and the local cone is a ray) produces an exceptional $\PP^1$ along which the marked ray pair is constant—so every carrier completion $X_{\cT}$ contracts it back down—even though the blown-up surface itself is polarized by a large pullback of $\LB$ minus the exceptional curve and retains all adjacent maps. Theorem~\ref{thm:C} specifically characterizes the carrier completions $X_{\cT}$.
\end{rem}

\subsection{Direct Hodge-index contraction on surfaces}\label{sec:surface-direct}

\begin{prop}\label{prop:surfacethm}
Suppose either $\dim M_0 \le 1$ or $\dim \overline{B} = 2$. On the given smooth projective SNC model $\overline{B}$ (without further blowup or choice of $\cT$), there exists an effective rational boundary divisor $E$ defining a projective connected contraction $q : \overline{B} \to X$ via the full section ring \eqref{eq:proj} that satisfies the interior and adjacent-period assertions of Theorem~\ref{thm:C}. Specifically, when $\dim M_0 \le 1$ one may take $E = 0$ ($X = M_0$), and when $\dim \overline{B} = \dim M_0 = 2$ one may choose $q$ to be an isomorphism on an open neighborhood of $D_+$.
\end{prop}

\begin{proof}
If $\dim M_0 = 0$, \eqref{eq:pureopen} gives $V = \overline{B}$ and $D_+ = \varnothing$. Suppose $\dim M_0 = 1$, so the normal projective curve $M_0$ is smooth and every component of $D_+$ lies in a fiber of $p$ over $M_0 \setminus M^+$. Near a point of $D_I^*$ mapping to $y_0 \in M_0 \setminus M^+$, a local uniformizer $\varpi$ at $y_0$ pulls back to $\varpi = u(t,z)\prod_{i=1}^k t_i^{a_i}$ where $t_1, \dots, t_k$ cut out the divisors of $I$ belonging to $D_+$ (all having $a_i > 0$, while any divisor of $I$ outside $D_+$ has $N_j = 0$ and may be grouped into the tangential coordinates $z$) and $u$ is a nonvanishing unit. Absorbing a local $a_1$-th root by setting $\tilde{t}_1 = u(t,z)^{1/a_1} t_1$ and $\tilde{t}_i = t_i$ ($i \ge 2$) writes $\varpi = \prod_{i=1}^k \tilde{t}_i^{a_i}$. Holding $(\tilde{t}_1, \dots, \tilde{t}_k) \in (\CC^*)^k$ fixed while varying $z$ keeps $\varpi$—hence the point in $M^+$ and the local lifted pure period $\widetilde{\Phi}$—constant; substituting $t_1 = u^{-1/a_1}\tilde{t}_1$ into \eqref{eq:untwist} and passing to $\tilde{t} \to 0$ forces
\[
F(0,z) = \exp\!\left(\frac{\log u(0,z)}{2\pi\mathrm{i}\,a_1}\,N_1\right) F_0
\]
for a constant flag $F_0$. Because $N_1 \in \sigma_I$ lowers $W_I$ by two, $\exp(\CC N_1) \subset C_{I,\CC}^{-2}$, so $\Theta_I$ is identically constant on $D_I^*$ (and by continuity on $U_I$), allowing $E = 0$ and $X = M_0$.

Assume finally that $\dim \overline{B} = \dim M_0 = 2$, so $p : \overline{B} \to M_0$ is birational and every $p$-exceptional curve lies either in $V$ or in $D_+$ by \eqref{eq:pureopen}. List the $p$-exceptional curves contained in $D_+$ as $C_1, \dots, C_a$ (taking $E = 0$ if $a = 0$). By the Hodge index theorem orthogonal to $p^*H_0$, the intersection matrix $A = (C_i \cdot C_j)$ is strictly negative definite with nonnegative off-diagonal entries. Minimizing the strictly convex quadratic functional $\frac{1}{2}x^t(-A)x - \sum_i x_i$ (whose value can only decrease on replacing $x_i$ by $|x_i|$) yields a unique rational solution $b = (-A)^{-1}\mathbf{1}$ with strictly positive entries $b_i > 0$. Setting $E = \sum_{i=1}^a b_i C_i$, we have $(-E)\cdot C_i = 1$ for every $i$, making $-E$ relatively ample over $M_0$ outside the finitely many images of $p$-exceptional fibers in $V$ and trivial over $M^+$. Thus $-mE$ ($m \gg 0$ divisible) is $p$-globally generated; its relative Stein contraction $q : \overline{B} \to X$ (with $p = b_0 \circ q$ and $-mE = q^*A_0$ for $A_0$ $b_0$-ample) is polarized by $A_0 + (md/s)b_0^*H_0$ for $s \mid d \gg 0$, restricts to $p$ over $M^+$, and is an isomorphism near $D_+$ (preserving all nonpure $U_I$ isomorphically, while algebraicity of $h_I$ follows from Proposition~\ref{prop:actualim}).
\end{proof}

\subsection{Surface ampleness versus ray-homogeneous boundary orders}\label{subsec:surface-orders}

Green, Griffiths and Robles \cite[Thm.~1.12 and \S2.1]{GGR3} prove ampleness of a large multiple of the augmented Hodge bundle $A_\aug = \sum_{p \ge \lceil(w+1)/2\rceil} \det \overline{F^p}$ minus an effective combination of $p$-exceptional boundary curves on a surface whose open period differential is everywhere injective. By polarization duality $(\overline{F^p})^\perp = \overline{F^{w+1-p}}$ (modulo torsion $\det \mathbb{V}$), the two determinant conventions are related in $\operatorname{Pic}(\overline{B})_\QQ$ by
\[
\LB = \begin{cases}
2A_\aug, & w \text{ even},\\
2A_\aug - \det \overline{F^{(w+1)/2}}, & w \text{ odd},
\end{cases}
\]
coinciding in weight one, and applying the matrix construction of Proposition~\ref{prop:surfacethm} to all $p$-exceptional curves when $\Phi|_B$ is quasi-finite makes $d\LB - E$ ample on $\overline{B}$ itself (whereas leaving $p$-exceptional curves inside $V$ untouched in Proposition~\ref{prop:surfacethm} preserves $M^+$ when pure fibers have positive dimension). Notice, however, that curve-indexed M-matrix weights can assign distinct coefficients to two curves sharing the exact same monodromy logarithm:

\begin{ex}[Two exceptional curves sharing a monodromy ray]\label{ex:equalray}
Start from $B = Y(3)^2 \subset X(3)^2$, blow up an interior point of one boundary curve $D$ (away from corners), and blow up a smooth point of the resulting exceptional curve away from the strict transform of $D$, naming the final exceptional curves $C_1, C_2$ in order of creation. Then
\[
A = \begin{pmatrix} -2 & 1 \\ 1 & -1 \end{pmatrix}, \qquad (-A)^{-1}\begin{pmatrix} 1 \\ 1 \end{pmatrix} = \begin{pmatrix} 2 \\ 3 \end{pmatrix},
\]
so $E = 2C_1 + 3C_2$ makes $d\LB - E$ ample on $\overline{B}$. Yet the strict transform of $D$, $C_1$, and $C_2$ all carry the same primitive logarithm $N$: any divisor assigning a single homogeneous ray order $h(aN) = a\,h(N)$ is locally a multiple of the total pullback $\beta^* D$ from $X(3)^2$, which satisfies $(\beta^* D)\cdot C_2 = 0$ on $\overline{B}$ and on every further logarithmic blowup. Taking $E = \beta^* D_\tot$ ($h(aN_1 + bN_2) = a + b$) instead makes $d\LB - E$ semiample, contracting $C_1 \cup C_2$ (on which all graded and adjacent periods are fixed) back to $X(3)^2$ where the corrected bundle is ample.
\end{ex}

\section{Lefschetz determinants and their limits}\label{sec:lefschetz}

\subsection{Strict log-concavity and supporting forms}\label{subsec:strict}

For a nonzero nilpotent logarithm $N$ acting on a marked rational fiber $\mathbb{V}_\QQ$, set $V_j = \Gr_{w+j}^{W(N)} \mathbb{V}_\QQ$, write $Y_N|_{V_j} = j\,\mathrm{id}_{V_j}$, and let $M_N$ be the unique graded Lefschetz raising operator satisfying $[M_N, N] = Y_N$ (where $N$ also denotes the graded lowering operator). For any $U$ lowering $W(N)$ by at least two (with induced degree $-2$ graded operator $U_{-2}$), define
\begin{align}
\ell_N(U) &= \tr(M_N U_{-2}), \qquad \delta(N) = \tfrac{1}{2}\tr(Y_N^2) = \ell_N(N) = \sum_{j > 0} j^2 \dim V_j, \label{eq:trace-index}\\
P_W(N) &= \prod_{j > 0} \big|\det(N^j : V_j \to V_{-j})\big|^j, \qquad G(N) = P_{W(N)}(N)^{1/\delta(N)}, \label{eq:PW-G}
\end{align}
computing determinants in $\ZZ$-bases of the saturated integral graded lattices so that $G$ is homogeneous of degree one and $\Gamma$-invariant. For a fixed filtration $W$, write $G_W = P_W^{1/\delta}$ (extended by $0$ where $N^j : V_j \to V_{-j}$ fails to be an isomorphism), and set $\delta(0) = 0$.

\begin{lem}\label{lem:strict}
Within any closed monodromy cone, $\delta$ is nondecreasing from faces to cofaces, with equality if and only if the monodromy weight filtration is unchanged. Whenever $N \neq 0$ and $W(N + U) = W(N)$,
\begin{equation}\label{eq:support-ineq}
\frac{G(N)}{\delta(N)}\,\ell_N(U) \;\ge\; G_{W(N)}(U),
\end{equation}
with strict inequality for $U \neq 0$ unless $U \in \RR_{>0}N$; in particular, $\ell_N(U) > 0$ for every nonzero $U$ with $W(N + U) = W(N)$.
\end{lem}

\begin{proof}
Translating omitted face generators by large imaginary multiples as in Lemma~\ref{lem:simultaneous} produces a limiting mixed Hodge structure polarized by the relevant cone face; passing to its functorial $\RR$-split replacement makes all commuting cone elements morphisms of pure type $(-1,-1)$, injecting their real span into degree $-2$ graded endomorphisms, and when $W(N + U) = W(N)$ the flag remains polarized by $N$ as well \cite[(B.19)]{GGR1}.

Because an $\mathfrak{sl}_2$-string of length $l + 1$ contributes $\frac{1}{2}\sum_{k=0}^l (l - 2k)^2 = l(l+1)(l+2)/6 = \sum_{j \ge 1} j(l + 1 - j)_+$ to $\delta$, we have $\delta(N) = \sum_{j \ge 1} j \rk N^j$. Specializing to a face can only decrease $\rk N^j$, so $\delta$ is nondecreasing, and equality of $\delta$ forces equality of all ranks $\rk N^j$—hence the defining opposite-grade isomorphisms and uniqueness of the centered weight filtration.

On the open locus of fixed weight $W$ in the commuting real span, $M_N$ depends smoothly on $N$; for any nonzero real $X$ in that commuting span, we claim
\begin{equation}\label{eq:hessian}
d\log P_W|_N(X) = \ell_N(X), \qquad d^2\log P_W|_N(X, X) = \tfrac{1}{2}\tr\!\big((\ad M_N)^2 X \cdot X\big) < 0.
\end{equation}
Indeed, $A = -\frac{1}{2}[M_N, X]$ has degree $0$ and satisfies $[A, N] = X$, so differentiating conjugation by $\exp(tA)$ in \eqref{eq:PW-G} gives $\sum_{j > 0} j(\tr A_{-j} - \tr A_j) = -\tr(Y_N A) = \tr(M_N X)$, while $(d/dt)|_{t=0}\, M_{N+tX} = [A, M_N] = \frac{1}{2}(\ad M_N)^2 X$ yields the second derivative.

For the sign work in the Lie algebra $\mathfrak g$ of infinitesimal isometries of the polarization on the split graded space. Write $a^\dagger$ for the adjoint relative to the bilinear polarization. The tensor polarization on endomorphisms restricts on $\mathfrak g$ to
\[
 B_0(a,b)=\tr(a^\dagger b)=-\tr(ab).
\]
The Lefschetz triple lies in $\mathfrak g$. Indeed the grading pairs opposite degrees and $N$ is skew-adjoint, so uniqueness of the raising operator gives $M_N^\dagger=-M_N$. The directions $X$ and all brackets used below also lie in $\mathfrak g$. In the real split orbit, any nonzero $\ad N$-primitive $v\in\mathfrak g_\CC$ of type $(a,b)$ and weight $k=a+b\ge0$ satisfies
\begin{equation}\label{eq:adj-pos}
\mathrm{i}^{a-b} B_0\!\big(v, (\ad N)^k \bar{v}\big) > 0,
\end{equation}
because $\exp(\mathrm{i}y\ad N)v$ has pure type $(a,-a)$ for $y\gg0$. For the conjugate filtration, expand $\exp(2\mathrm{i}y\ad N)v$ through order $k$ and use $b-k=-a$. In its Hodge norm, invariance moves the exponential to the second argument of $B_0$ with coefficient $-2\mathrm{i}y$. Opposite weights pair, so only the order-$k$ term survives. Removing $(2y)^k/k!$ leaves the factor $\mathrm{i}^{2a}(-\mathrm{i})^k=\mathrm{i}^{a-b}$. Now $X$ is a real lowest-weight vector of type $(-1,-1)$, so $v=(\ad M_N)^2 X$ is primitive of type $(1,1)$ with $(\ad N)^2 v=4X$. Thus \eqref{eq:adj-pos} gives $-4\tr(vX)>0$, proving \eqref{eq:hessian}.

By Euler homogeneity of degree $\delta$, the positive-definite inner product $-d^2\log P_W|_N$ pairs $N$ with $X$ to $\ell_N(X)$ and assigns $N$ squared norm $\delta(N)$, so by Cauchy--Schwarz $d^2 G_W|_N(X, X) \le 0$, with equality exclusively along $\RR N$. Integrating along the segment from $N$ to $U$ (whose interior points all share weight $W(N)$) yields \eqref{eq:support-ineq} with strictness.
\end{proof}

\subsection{Continuity of the reciprocal across weight jumps}\label{subsec:continuity}

For fixed $U \neq 0$ and variable $N \neq 0$ inside a common closed monodromy cone, set
\begin{equation}\label{eq:kdef}
k(N, U) = \begin{cases}
1/\ell_N(U), & \text{if } W(N + U) = W(N),\\
0, & \text{otherwise},
\end{cases}
\end{equation}
which is homogeneous of degrees $(1, -1)$ in $(N, U)$.

\begin{lem}\label{lem:continuity}
For fixed $U \neq 0$, the function $N \mapsto k(N, U)$ in \eqref{eq:kdef} is continuous on $\sigma \setminus \{0\}$, including across changes of the weight filtration $W(N)$.
\end{lem}

\begin{proof}
Note first that if subsets $A \subset B$ of cone generators satisfy $W(A + U) = W(A)$ (writing $W(A)$ for the weight filtration of $\sum_{x \in A} x$), then $U$ lowers $W(A)$ by two and commutes with $B$, hence lowers $W(B)$ by two \cite[(B.6), Lems.~B.10 and~B.13]{GGR1}, giving $W(B + U) = W(B)$.

Let $N_\nu \to N \neq 0$ in $\sigma$. Expressing $N_\nu$ in fixed nonzero generators (with bounded coefficients by sharpness), pass to a subsequence of constant positive support, order the coefficients by decay rate, and split into blocks wherever successive coefficient ratios tend to zero:
\[
N_\nu = \sum_{j=1}^l t_{j,\nu} X_{j,\nu}, \qquad t_{1,\nu} = 1, \quad \frac{t_{j+1,\nu}}{t_{j,\nu}} \longrightarrow 0, \quad X_{j,\nu} \longrightarrow X_j, \quad X_1 = N,
\]
where each $X_j$ uses every generator in block $j$ positively. Set $W_j = W(X_1, \dots, X_j)$ with index $\delta_j$ ($\delta_0 = 0$). By the multi-variable $\SL_2$-orbit theorem \cite[Thm.~4.20]{CKS} in the commuting grading form of \cite[Thm.~4.10 and (4.11)]{KPR}, $X_1, \dots, X_l$ determine commuting gradings $Y^{(j)} = H_1 + \cdots + H_j$ of $W_j$ and commuting $\mathfrak{sl}_2$-triples $(\widehat{M}_j, H_j, \widehat{X}_j)$ on $\Gr_\bullet^{W_l}$, where $\widehat{X}_1 = X_1$ and $\widehat{X}_j$ has degree $0$ for $Y^{(i)}$ ($i < j$) and degree $-2$ for $Y^{(i)}$ ($i \ge j$). Setting $t_{l+1,\nu} = 1$ and rescaling on $\Gr_\bullet^{W_l}$ by
\begin{equation}\label{eq:Dnu}
D_\nu = \prod_{j=1}^l \left(\frac{t_{j,\nu}}{t_{j+1,\nu}}\right)^{Y^{(j)}/2} \quad \Longrightarrow \quad \Ad D_\nu(N_\nu)_{-2} \longrightarrow \sum_{j=1}^l \widehat{X}_j,
\end{equation}
any component of block $j$ with a strict weight drop at some $i < l$ picks up a positive power of $t_{i+1,\nu}/t_{i,\nu} \to 0$, leaving precisely $\sum_j \widehat{X}_j$. Because $\tr(Y^{(j)} Y^{(l)}) = 2\delta_j$ by orthogonality of the commuting $\mathfrak{sl}_2$'s, conjugating \eqref{eq:PW-G} by $D_\nu$ scales $P_{W_l}$ by $\prod_{j=1}^l (t_{j,\nu}/t_{j+1,\nu})^{-\delta_j}$, yielding
\begin{equation}\label{eq:asymptotic}
P_{W_l}(N_\nu) \;\sim\; C \prod_{j=1}^l t_{j,\nu}^{\delta_j - \delta_{j-1}} \qquad (C > 0).
\end{equation}

If $W(N + U) = W(N)$, then $W(N_\nu + U) = W_l$ for $\nu \gg 0$ and $U$ lowers every $W_j$ by two; under $\Ad D_\nu$, $U_{-2}$ converges to its $(-2,\dots,-2)$-multidegree piece while $\Ad D_\nu(M_{N_\nu}) \to \sum_{j=1}^l \widehat{M}_j$. Only $\widehat{M}_1$ has multidegree $(+2,\dots,+2)$ to pair nontrivially in $\tr$, so $\ell_{N_\nu}(U) \to \tr(\widehat{M}_1 U_{-2}) = \ell_N(U)$ computed on $\Gr_\bullet^{W_1}$.

If instead $W(N + U) \neq W(N)$, pass to any subsequence on which $W(N_\nu + U) = W_l$ (terms with $W(N_\nu + U) \neq W_l$ already vanish in \eqref{eq:kdef}) and apply \eqref{eq:asymptotic} to $N_\nu + U$ by adjoining $U$ to the $t_{1,\nu} = 1$ block (any later block whose support is absorbed into $\operatorname{supp}(U)$ simply has $\delta'_j = \delta'_{j-1}$ and contributes $1$). By Lemma~\ref{lem:strict}, the new cumulative indices satisfy $\delta'_j \ge \delta_j$ for all $j$, with $\delta'_1 > \delta_1$ (since $W(N + U) \neq W(N)$) and $\delta'_l = \delta_l$ (since $W(N_\nu + U) = W_l$). Thus
\[
\frac{P_{W_l}(N_\nu + U)}{P_{W_l}(N_\nu)} \;\sim\; C' \prod_{j=1}^{l-1} \left(\frac{t_{j,\nu}}{t_{j+1,\nu}}\right)^{\delta'_j - \delta_j} \longrightarrow +\infty.
\]
Concavity of $\log P_{W_l}$ gives $\ell_{N_\nu}(U) \ge \log P_{W_l}(N_\nu + U) - \log P_{W_l}(N_\nu) \to +\infty$, so $k(N_\nu, U) = 1/\ell_{N_\nu}(U) \to 0$.
\end{proof}

\section{One boundary divisor}\label{sec:divisor}

In this section $\sigma,\beta,\tau$ are realized cones. In particular a vector $N$ in such a cone is an endomorphism, so $\ell_N$, $W(N)$ and conjugation are defined. The corresponding cells in the abstract fans are written in boldface.

Because the supporting functionals $\ell_N$ of Lemma~\ref{lem:strict} have real coefficients whereas Cartier divisor orders must be rational and comparison-invariant across all faces, we construct our boundary order function $h$ in two steps: first selecting finitely many rational ray heights satisfying strict cross-face margin inequalities, and then recovering strict supporting forms on the upper hull by a topological degree argument.

\begin{lem}[Finite sample heights]\label{lem:samples}
On every nonzero initial cell $\sigma$ of Section~\ref{sec:comparisons}, there exist a finite set of rational rays $\cV_\sigma$ containing all extremal rays of $\sigma$ and positive rational heights $e(v) > 0$ on their primitive integral generators (extended homogeneously of degree one along each ray), compatible with face restrictions and invariant under all chosen comparisons, such that for every $N \in \sigma \setminus \{0\}$,
\begin{equation}\label{eq:bscore}
b_\sigma(N) = \max_{v \in \cV_\sigma} e(v)\,k(N, v) > 0,
\end{equation}
and every maximizing ray $v \in \cV_\sigma$ lies in the minimal face of $\sigma$ containing $N$.
\end{lem}

\begin{proof}
Proceed by induction on the positive interior weight indices $\delta$ occurring among initial cells. At the current index $\delta$, fix a compact hyperplane slice $S_\sigma$ of each cell $\sigma$ of interior index $\delta$ (writing $S_\beta$ for its faces $\beta \preceq \sigma$), let $W$ be the interior weight of $\sigma^\circ$, and set $u(N) = G_W(N)/\delta$ on $S_\sigma$, which is continuous and vanishes precisely on faces of index $< \delta$ by Lemma~\ref{lem:strict}. Suppose $N$ has smaller index. A sample $v$ with positive score satisfies $W(N+v)=W(N)$ by \eqref{eq:kdef}. The smallest face containing $N+v$ contains both $N$ and $v$ and has that smaller index. Apply the induction hypothesis on this face. Its maximizing rays lie in the minimal face through $N$, and any sample outside that minimal face has strictly smaller score. All samples of higher index score zero at $N$.

For each current-index face $\beta \preceq \sigma$, let $b_\beta^0(N)$ be the maximum score on $S_\beta$ of lower-index samples already placed in $\beta$ ($0$ if none exist). The strict inequalities at points of lower index persist in neighborhoods by Lemma~\ref{lem:continuity}. On the compact remainder $u$ has a positive minimum. Since there are only finitely many tests, one constant $d_\delta>0$ suffices for all current-index faces $\beta\preceq\sigma$ and lower-index samples $v\in\cV_\sigma\setminus\beta$ in the inequalities
\begin{equation}\label{eq:margin}
\max\!\big\{b_\beta^0(N),\; d_\delta u(N)\big\} \;>\; e(v)\,k(N, v) \qquad \forall N \in S_\beta.
\end{equation}
The compact subsets $K_\beta = \{N \in S_\beta : b_\beta^0(N) \le 2d_\delta u(N)\}$ contain only points of index $\delta$, on which $R(N, z) = G(z) / (u(N)\ell_N(z)) \le 1$ is continuous with equality exclusively for $z \in \RR_{>0}N$ (Lemma~\ref{lem:strict}).

For each $N \in K_\beta$ with minimal initial face $\gamma \preceq \beta$, transport $\RR_{>0}N$ across all comparisons in $\cA$ from Lemma~\ref{lem:simultaneous} to every occurrence of $\gamma$; because $\gamma^\circ$ is disjoint from every face $\alpha$ not containing that copy of $\gamma$, compactness gives $\max_{P \in K_\alpha} R(P, N) < 1$ on every such $K_\alpha \neq \varnothing$. Choosing $0 < \epsilon < 1$ small enough that $(1+\epsilon)\max_{P \in K_\alpha} R(P, N) < 1$ across all such outside tests while $(1+\epsilon)R(N, N) = 1 + \epsilon > 1$, perturb the ray of $N$ slightly inside $\gamma^\circ$ to a rational ray with primitive generator $v$ and assign all identified copies height $e(v) = d_\delta(1+\epsilon)G(v)$. Then $e(v)k(\cdot, v) > d_\delta u$ near $N$ in $K_\beta$, whereas $e(v)k(\cdot, v) < d_\delta u$ on $K_\alpha$ (and off $K_\alpha$, $b_\alpha^0 > 2d_\delta u$ already dominates $(1+\epsilon)d_\delta u$).

Take finite subcovers and include all current-index extremal rays using the same tests. When several heights are proposed for one ray use the largest, since each proposal has passed all the outside tests at every occurrence. On each compact face section the inside maximum is positive and dominates every outside score by a uniform positive margin. Thus the finite heights can be rounded to nearby positive rationals, rounding identified copies together. This completes the induction.
\end{proof}

On each initial cell $\sigma$, define the homogeneous rational concave upper hull
\begin{equation}\label{eq:upperhull}
h_\sigma(x) = \max\left\{\sum_{v \in \cV_\sigma} a_v e(v) \;:\; a_v \ge 0,\; \sum_{v \in \cV_\sigma} a_v v = x\right\}, \qquad h(0) = 0,
\end{equation}
which restricts compatibly to faces and glues across all comparisons in $\cA$.

\begin{lem}[Realization of strict supporting planes]\label{lem:realization}
Every full-dimensional linearity domain of $h_\sigma$ in $\sigma$ admits a supporting linear functional $b_\sigma(N)\ell_N$ ($N \in \sigma^\circ$) that majorizes $h$ on every containing initial cell of the same weight, strictly outside $\sigma$. Consequently, for any initial cell $\beta \neq 0$, any $y \in \beta^\circ$, and the minimal linearity cone $\tau$ of $h_\beta$ containing $y$, there is a positive linear combination $\lambda$ of functionals $\ell_N$ ($N \in \beta^\circ$) satisfying
\begin{equation}\label{eq:strict-support}
\lambda = h \text{ on } \tau, \qquad \lambda > h \text{ off } \tau,
\end{equation}
on every containing initial cell of the same weight as $\beta$.
\end{lem}

\begin{proof}
On a compact transverse polytope slice $P$ of $\sigma$, consider finer and finer face-compatible triangulations, send each triangulation vertex $x$ to the slice point of a maximizing ray $v \in \cV_\sigma$ of $b_\sigma(x)$ in \eqref{eq:bscore}, and extend affinely on simplices. By Lemma~\ref{lem:samples}, this map sends every face of $P$ into itself, so the straight-line homotopy to $\mathrm{id}_P$ preserves $\partial P$ and induces degree $1$ on $H_{\dim P}(P, \partial P; \ZZ)$, forcing surjectivity onto $P$. Passing to a convergent subsequence of preimage simplices as the mesh tends to zero shows that every point of $P$ lies in the convex hull of the maximizing rays at some limit argument $N \in P$ (with $N \in \sigma^\circ$ whenever the target point lies in $P^\circ$).

Applying this to an interior point $x_0$ of a full-dimensional linearity piece of $h_\sigma$ yields $N \in \sigma^\circ$ whose maximizing rays express $x_0 = \sum a_v v$; since $b_\sigma(N)\ell_N(v) \ge e(v)$ for all $v \in \cV_\sigma$ with equality on the active rays in $x_0$, $b_\sigma(N)\ell_N$ majorizes $h_\sigma$ and agrees with $h_\sigma$ at $x_0$, hence on the entire linearity piece. On any same-weight containing cell $\tilde{\sigma} \supset \sigma$, $b_{\tilde{\sigma}}(N) = b_\sigma(N)$ and $b_\sigma(N)\ell_N(v) > e(v)$ strictly for every $v \in \cV_{\tilde{\sigma}} \setminus \sigma$ by Lemma~\ref{lem:samples}, giving strict inequality outside $\sigma$; averaging over all full-dimensional linearity pieces of $\beta$ containing $\tau$ gives \eqref{eq:strict-support}.
\end{proof}

\subsection{Sufficient test for prescribed walls}\label{subsec:prescribed-walls}

To test projectivity of an unrefined prescribed complex $\cT$, use the realizations $\tau=\iota_I(\ptau)$ of the cells $\ptau\in\Sigma_{\cT}(I)$ in place of the initial cells. Suppose positive rational heights $e(v) > 0$ on primitive extremal rays extend linearly to a comparison-compatible function $h$ on each such $\tau$, and check on the compact slice $S_\tau = \{x \in \tau : h(x) = 1\}$ (with interior weight $W$):
\begin{enumerate}[(i)]
\item $G_W|_{S_\tau}$ attains its maximum at a point $N_\tau \in \tau^\circ \cap S_\tau$; and
\item for every same-weight coface $\alpha \succ \tau$ and every extremal ray $v$ of $\alpha$ outside $\tau$,
\begin{equation}\label{eq:prescribed-test}
\ell_{N_\tau}(v) > \delta(N_\tau)\,e(v).
\end{equation}
\end{enumerate}
By \eqref{eq:hessian}, the interior maximum $N_\tau$ is unique and Lagrange multipliers give $\ell_{N_\tau} / \delta(N_\tau) = h|_\tau$ on $\RR\tau$, while \eqref{eq:prescribed-test} establishes \eqref{eq:strict-support} directly for the realizations of the prescribed cells.

\begin{prop}\label{prop:twod}
If $\cT$ is simplicial and every cell of dimension at least three changes monodromy weight filtration on each of its proper facets, then conditions \textup{(i)}--\textup{(ii)} above can be met with rational ray heights invariant under all integral conjugacies among realized rays of the local fans. In particular, they can always be met when every local monodromy cone has dimension at most two.
\end{prop}

\begin{proof}
Starting from $\Gamma$-invariant real heights $e(v) = d_{\delta(v)} G(v)$, choose $d_\delta > 0$ inductively in increasing index $\delta$ so that on every 2-cell $\langle v, w'\rangle$ satisfying $W(v + w') = W(v)$,
\begin{equation}\label{eq:twod-ineq}
\frac{e(v)}{\delta(v)}\,\ell_v(w') > e(w')
\end{equation}
(automatic when $\delta(w') = \delta(v)$ by strictness of \eqref{eq:support-ineq}, and achieved by enlarging $d_{\delta(v)}$ when $\delta(w') < \delta(v)$ since $\ell_v(w') > 0$), then round $e(v)$ to nearby positive rationals preserving all strict inequalities and conjugacy invariance. On 1-cells, $N_\tau = v/e(v)$ and \eqref{eq:twod-ineq} is \eqref{eq:prescribed-test}. On 2-cells, endpoints of smaller index have $G_W = 0$, while at same-index endpoints the directional derivative of $\log P_W$ inward along $S_\tau$ toward $w'/e(w')$ is $\frac{e(v)}{e(w')}\ell_v(w') - \delta(v) > 0$, forcing an interior maximum. On cells of dimension $\ge 3$, $G_W$ vanishes identically on $\partial S_\tau$ by the facet weight-change hypothesis, forcing an interior maximum with no remaining same-weight coface tests.
\end{proof}

\subsection{Prescribing a supporting plane on one sector}\label{subsec:prescribe-plane}

For our quantitative degree calculation on quintic threefolds in Section~\ref{sec:bridge}, we record that one supporting plane can be prescribed in advance:

\begin{lem}\label{lem:prescribe}
Fix a nonzero initial cell $\beta$ of Section~\ref{sec:comparisons}, a rational vector $N_0 \in \beta^\circ$, and a rational number $t_0 > 0$. The upper-hull construction of Lemma~\ref{lem:samples} may be chosen so that $h = t_0\ell_{N_0}$ on a relative neighborhood of $N_0$ in $\beta$ (and identically across all $\cA$-transported copies of $(\beta, N_0)$).
\end{lem}

\begin{proof}
By injectivity of \eqref{eq:color} on each initial simplex, a simplex contains at most one transported copy $N'$ of $N_0$, and any such simplex contains the corresponding copy of $\beta$ as a face. Work homogeneously off the transverse sections. At stage $\delta=\delta(N_0)$ of Lemma~\ref{lem:samples}, increase $d_\delta$ so that all earlier scores in each incident cell of this index are strictly below $d_\delta u(N')$ at each copy $N'$.

Choose a rational $t$ just above $d_\delta u(N_0)$ and $\dim\beta$ rational rays in $\beta^\circ$ near the ray of $N_0$ whose cone contains $N_0$ in its relative interior. In dimension one take the ray itself. Assign their primitive generators $v$ the heights
\[
                         e(v)=t\,\ell_{N_0}(v)
\]
and transport them to every copy. These heights are rational by uniqueness of the rational Lefschetz raising operator. At the ray of $N_0$, the ratio $t\ell_{N_0}(v)/(d_\delta G(v))$ equals $t/(d_\delta u(N_0))$. By choosing $t$ and the rays sufficiently close we keep this ratio between $1$ and $2$ and preserve all strict outside-face tests of Lemma~\ref{lem:samples}. This uses \eqref{eq:support-ineq} on the finitely many compact tests at faces missing the corresponding copy of $\beta$. These samples score $t$ at $N'$ and hence cover neighborhoods of its ray on all the relevant $K_\alpha$.

On the remaining compact sets choose the other samples as in Lemma~\ref{lem:samples}, imposing one extra test at each incident copy $N'$ of the given index. Their scores at $N'$ must be below $d_\delta u(N')$. No remaining direction can be transported to the ray of such an $N'$, since comparisons are closed under inversion and composition and those rays have already been covered. Hence \eqref{eq:support-ineq} is strict for the provisional height $d_\delta G$, and the extra tests persist under a small increase and rational perturbation. Treat the remaining extremal rays in the same way. In the final rounding keep the prescribed rational values fixed and preserve the finitely many extra inequalities.

Thus $t\ell_{N_0}$ majorizes every sample in $\beta$ and equals the prescribed heights on a simplex surrounding the given direction. Later stages add no ray in $\beta$. Formula \eqref{eq:upperhull} gives equality on that simplex. Multiplying all heights by $t_0/t$ proves the assertion.
\end{proof}

\subsection{Global concavity, toroidal blowup, and matching pairs}\label{subsec:concavity}

Whether $h$ comes from the upper hull \eqref{eq:upperhull} or a prescribed test of Section~\ref{subsec:prescribed-walls}, \eqref{eq:strict-support} equips every relative interior point of an original cone $\sigma_I$ with a local supporting linear form on the common degree $-2$ graded space, forcing nonincreasing slopes along interior segments and hence concavity of $h$ across all of $\sigma_I$ (with strictness in \eqref{eq:strict-support} preventing any linearity domain from crossing an internal wall between initial cells).

On the CMC $\psigma_I$ set $\mathbf h_I=h\circ\iota_I$. The linearity fan of $\mathbf h_I$ is $\Sigma_{\cT}(I)$ for the desired CMCX $\cT$. For every incidence the image of $\xi_{I,I'}$ is a union of cells of the initial fan. Since $\mathbf h_I\circ\xi_{I,I'}=\mathbf h_{I'}$, the induced subdivisions agree there. For a prescribed complex passing the strict support test, the same construction recovers its original fans. The order function on the coordinate orthant is $\mathbf h_I\circ p_I=h\circ\lambda_I$.

Clearing denominators of $h$ by an integer $k_0 > 0$, $k_0 h(\lambda_I(a))$ on each initial orthant $\RR_{\ge 0}^I$ is the minimum of finitely many nonnegative-coefficient integral linear forms, so the monomial ideal
\begin{equation}\label{eq:monomial-ideal}
\mathcal{I}_I = \Big(t^\alpha \;:\; \alpha \in \ZZ_{\ge 0}^I,\; \langle\alpha, a\rangle \ge k_0 h(\lambda_I(a)) \;\;\forall a \in \RR_{\ge 0}^I\Big)
\end{equation}
is finitely generated and unchanged by unit multiples of the boundary equations. Its order is exactly $k_0 h\circ\lambda_I$, since the minimizing forms occur among the exponents. To restrict to a coordinate face, invert the variables missing from that face. Conversely, any exponent satisfying the face inequalities extends to an allowed exponent by making each missing entry at least the largest corresponding coefficient among the finitely many defining forms. Indeed, for a given $a$ use a form minimizing at its projection to the face. This proves equality of the localized ideals and gives a coherent global ideal on $\widehat B$.

In the blowup chart for a monomial generator we adjoin the ratios of all other generators to it. The dual cone is the region where this generator minimizes, and normalization saturates the monoid. Thus the normalized blowup realizes the subdivision of each orthant obtained by pulling back $\Sigma_{\cT}(I)$ under $p_I$. Take a projective regular toroidal refinement \cite[Chs.~I--II]{KKMS}. First make the fan simplicial by barycentric star subdivisions. In a singular maximal cone of largest multiplicity take a nonzero lattice point in the half-open fundamental parallelepiped and star-subdivide at its primitive ray. The positive coefficients on the minimal face containing it are strictly less than one. Determinant expansion in each affected maximal cone multiplies its multiplicity by one of those coefficients. Hence the largest multiplicity and the number of cones attaining it decrease lexicographically in this second step. The star subdivisions are projective and agree along the shared faces. On the resulting smooth $\overline B$ the pullback ideal is invertible of divisor $k_0 E$, where
\begin{equation}\label{eq:Ediv}
E = \sum_i e_i D_i, \qquad e_i = h(N_i),
\end{equation}
has $e_i>0$ precisely when $N_i\ne0$. For a stratum over $Z_I^*$ with nonzero carrier $\ptau\in\Sigma_{\cT}(I)$ and realization $\tau$, a positive sum of the local meridians uses every original vanishing equation with positive total order. Consequently $\tau^\circ$ and the relative interior of its smallest containing initial cell $\beta$ lie in the relative interior of the original cone. By \eqref{eq:untwist} the new limiting flag differs from the original one by exponentials in its commuting span. All directions of $\beta^\circ$ polarize this flag. They extend flatly along the connected open stratum, since it lies over one original stratum with fixed labelled meridians. At unchanged-weight specializations use \cite[(B.19)]{GGR1}. This supplies all the supporting forms in \eqref{eq:strict-support}, including those whose polarizing directions lie outside $\tau$.

\begin{prop}[Matching attained pairs and distinguished rays]\label{prop:match}
Under the upper-hull construction built from \eqref{eq:pairtest}, whenever two attained pairs on $\overline{B}$ have intersecting carrier relative interiors and a common orbit flag in two $\Gamma$-markings, their carriers, orbits, restrictions of $h$, and coordinates $c$ of \eqref{eq:color} all coincide in those markings. Furthermore, for each boundary prime $D_i \subset \overline{B}$, the vector $c(N_i)$ is constant across all charts meeting $D_i$, and any $\Gamma$-transport identifying the attained pairs at two points of $D_i$ carries the first distinguished logarithm $N_i$ to the second.
\end{prop}

\begin{proof}
Every flag in an attained orbit on $\overline{B}$ is an orbit flag for the entire original cone on $\widehat{B}$, so the two original cones trigger \eqref{eq:pairtest} and share their closed intersection as a subcomplex; intersecting carrier interiors then force equal cells, equal orbits, and identical $h$ and $c$. Flat transport along the connected open stratum $D_i^*$ and incidence compatibility fix $c(N_i)$ everywhere along $D_i$ (including for rays inserted during the regular KKMS step). If $\gamma \in \Gamma$ identifies the attained pairs at two points of $D_i$, both distinguished logarithms lie in the common carrier $\tau \subset \beta$ with equal $c$-image, so linear injectivity of $c$ on $\RR\beta$ in \eqref{eq:color} forces $\Ad\gamma$ to match them individually.
\end{proof}

\subsection{Cartier descent of $\LB$ and $E$}\label{subsec:cartier}

\begin{lem}\label{lem:lines}
On $X = X_{\cT}$ (with $\Gamma$ neat), there exist a rational line bundle $L_X$ and an effective rational Cartier divisor $D_X$ satisfying
\[
q^*L_X = \LB, \qquad q^*D_X = E,
\]
restricting canonically to the Griffiths determinant on $M^+$. Whenever $\barY = \barY_{\cT}$ exists and $h$ agrees on identified carriers, $L_X$ and $D_X$ pull back from $L_{\barY}, D_{\barY}$ on $\barY$; the same descent holds on $\barY^+ = \barY_{\cT}^+$ assuming only \eqref{eq:P0} and agreement of $h$ on carriers identified in $\barY^+$.
\end{lem}

\begin{proof}
On a chart as in \eqref{eq:slicepair} take the product of the determinants of the tautological filtration on $\cS_\sigma$. The reslicings, face transitions and constant $\Gamma$-isometries act on these determinants by holomorphic isomorphisms. Their products agree with the canonical period identifications on the dense pure open, where $\Gamma$ acts freely, and hence satisfy the cocycle condition on the reduced source germs. Pullback gives the canonical extension $\LB$, since $F$ in \eqref{eq:chartlift} is untwisted and $\exp(-z(F))$ is holomorphic and invertible.

Take a common positive multiple $mh|_\sigma$ integral on $\fl_\sigma$ in each of the finitely many marked charts up to transport. Use its toric character in \eqref{eq:slicepair} as local equation. Continuation along a CLF preserves the assigned form by incidence compatibility. Other identifications of the marked pair differ by translations in $\Gamma_\sigma$. On a face the character restricts to the assigned character up to a complementary torus character and slice exponentials, all holomorphic units. This gives a Cartier divisor with pullback $mE$ by \eqref{eq:chartlift}.

For $\barY$ use the same construction on the reduced slice images. For $\barY^+$ pull back the equations and frames from the finite local images $P$ of \eqref{eq:localalgebra}. At a change of chart the face transitions of Section~\ref{subsec:slices} work simultaneously on every branch. Indeed both maps pull back on each branch to the germs of Lemma~\ref{lem:germ}, with a common center after alignment and ambiguity only by cone translations. Equality after pullback implies equality downstairs by surjectivity and reducedness. Agreement of $h$ gives the unit comparison just proved. This glues the actual lines, including across nonnormal points.

Proper GAGA \cite[Thm.~A.1]{Hal} algebraizes the resulting rational lines, Cartier divisors and comparison isomorphisms. On the open $Y$ compare a common integral power of the descended determinant with the corresponding power of $L_Y$ from \cite[Thm.~5.2(4)]{BFMT}. The analytic comparison pulls back along $V\twoheadrightarrow Y$ to the algebraic comparison with the canonical extension restricted to $V$. Its graph in the isomorphism torsor is therefore constructible and analytically closed, hence algebraic. The same argument applies on the Stein open.
\end{proof}

In Sections~\ref{sec:contact}--\ref{sec:ampleness}, we write $P = -E$ and $A_X = -D_X$, so that $P = q^*A_X$.

\section{Positivity on a graded fiber}\label{sec:contact}

Lemma~\ref{lem:lines} provides a descended rational class $A_X = -D_X$ on $X$ satisfying $P = -E = q^*A_X$. To establish relative ampleness of $A_X$ over $M_0$, we evaluate $P$ numerically on arbitrary projective subvarieties contracted by $p : \overline{B} \to M_0$, tracking simultaneously the normal bundles of the boundary divisors containing the subvariety and the contact orders of all transverse boundary divisors meeting it.

\begin{prop}[The contact formula]\label{prop:contact}
Let $Z \subset \overline{B}$ be an integral projective subvariety contracted by $p$, with generic stratum $D_I^*$ of nonzero carrier $\tau$. Pass to a smooth projective resolution $\widetilde{Z} \to Z$ (incorporating a finite étale marking cover of the generic open stratum if necessary) that resolves the pullbacks of all additional contact divisors $D_j$ ($j \notin I$), and fix a supporting linear functional $\lambda$ satisfying \eqref{eq:strict-support} for $\tau$. On $\widetilde{Z}$ there is a numerical equivalence of real divisor classes
\begin{equation}\label{eq:contact}
P|_{\widetilde{Z}} \equiv A_Z + \Delta_Z, \qquad \Delta_Z = \sum_{B_1,\, j \notin I} m_{B_1 j}\big(\lambda(N_{j,B_1}) - e_j\big) B_1,
\end{equation}
where $B_1$ ranges over prime contact divisors on $\widetilde{Z}$, $m_{B_1 j} = \ord_{B_1}(t_j|_{\widetilde{Z}})$, and $N_{j,B_1}$ is evaluated in the local incidence marking at $B_1$. Here $A_Z$ is represented by a smooth semipositive $(1,1)$-form whose kernel at every point equals the kernel of the marked adjacent differential, while $\Delta_Z$ is an effective real divisor whose support equals the locus along $\widetilde{Z}$ where the carrier strictly increases. When the generic carrier of $Z$ is zero, $P|_Z$ is trivial. In particular, $P$ is $p$-nef and has strictly positive degree on every $p$-vertical complete curve along which the adjacent period is nonconstant.
\end{prop}

\begin{proof}
By Lemma~\ref{lem:vertical}, the monodromy weight filtration $W$ is constant throughout $Z$ and the graded Hodge flags are locally constant. At a contact the enlarged cone has the same monodromy weight filtration $W$. Every generator of this cone lowers its monodromy weight filtration by two. In particular $N_{j,B_1}W_k\subset W_{k-2}$ for each extra logarithm, and the meridian acts trivially on $\Gr^W$. The graded monodromy preserves the primitive polarizations for a fixed rational interior sum of the $I$-logarithms and the graded Hodge flags. The resulting positive definite Hodge metrics have finite integral stabilizer. Kill this finite action by a finite étale cover of the generic open of $Z$. After resolving the contacts this cover extends unramified there, since the meridians act trivially on the gradeds. We can normalize and resolve to obtain $\widetilde Z$. Intersection numbers scale by the degree of the cover.

\medskip
\noindent\emph{Step 1: Unipotent flag coordinates.}
Fix a real split reference flag $F_0$ with the given graded flags, obtained by the functorial real splitting at a generic point. In its Deligne splitting the commuting cone logs have type $(-1,-1)$. For any other flag under consideration, the identity on the gradeds identifies the two complex Deligne splittings. By functoriality this identification preserves the polarization and commutes with the common logs. It lies in the complex unipotent centralizer acting trivially on $\Gr^W$. The centralizer is bigraded. Removing the flag stabilizer $F^0$ successively by weight drop gives a unique representative $\exp(\xi)F_0$ with $\xi$ in the part of this Lie algebra of negative first degree and negative total degree. The coordinates are holomorphic by triangularity of the Baker--Campbell--Hausdorff formula. Denote the components of weights $-1,-2$ by $x,z$. On $W_k/W_{k-2}$ only $x$ contributes to the extension, so $x$ gives the marked adjacent coordinates. By Section~\ref{subsec:concavity} the polarizing directions used in $\lambda$ are flat along $D_I^*$ and commute with all contact logarithms. Changing any normal equation by a unit acts by an exponential in the commuting span.

\medskip
\noindent\emph{Step 2: Real marking invariance.}
Consider any single functional $\ell = \ell_N$ appearing in $\lambda$. On weight $-2$ endomorphisms, $\ell$ vanishes on every $(p,q)$-type except $(-1,-1)$, and it vanishes identically on weights $\le -3$. Let a real change of marking trivial on $\Gr^W$ have logarithm with weight $-1$ and $-2$ components $b$ and $c_2$, and decompose $b = b_- + b_+$ into negative ($p \le -1$) and nonnegative ($p \ge 0$) first-Hodge-degree parts. Left multiplication by $\exp(b + c_2 + \cdots)$ followed by right removal of the $F^0$-factor yields
\[
x' = x + b_-, \qquad \ell(z') = \ell(z) + \ell(c_2) + \ell([b_+, x]) + \tfrac{1}{2}\ell([b_+, b_-]),
\]
because the two degree $-2$ commutators prior to projection are $\tfrac{1}{2}[b, x]$ and $-\tfrac{1}{2}[x + b_-, b_+]$. Since $b$ and $c_2$ are real ($b_+ = \overline{b_-}$ and $\ell(c_2) \in \RR$), the real-valued function
\begin{equation}\label{eq:phi-inv}
\phi = \operatorname{Im}\ell(z) - \frac{1}{2\mathrm{i}}\,\ell([\bar{x}, x])
\end{equation}
is strictly invariant under all real marking changes fixing $\Gr^W$, while rescaling $t_i \mapsto u_i t_i$ ($i \in I$) shifts $\phi$ by $(2\pi)^{-1}\sum_{i \in I} \ell(N_i)\log|u_i|$.

\medskip
\noindent\emph{Step 3: Cancellation at extra contacts.}
Let $\phi_{\rm full}$ denote the potential of the flag with all contact logarithms removed. It is smooth by \eqref{eq:untwist} and constancy of $W$. To recover the flag untwisted only along $I$, insert the factors $\exp((\log t_j)/(2\pi\mathrm{i})\,N_{j,B_1})$ for the extra contacts. Their logarithms have weight drop at least two. Commutators with $x$ have drop at least three and disappear under $\ell$. Thus $x$ is unchanged, and in a local incidence marking the potential is
\[
 \phi=\phi_{\rm full}-\frac{1}{2\pi}
             \sum_{j\notin I}\ell(N_{j,B_1})\log|t_j|.
\]
Read this formula locally, with each vanishing parameter in the marking at that contact. In the frames $\prod_{i\in I}t_i^{-\ell(N_i)}$ of the generic normal sum the log squared norm $-4\pi\phi$ therefore gains $2\ell(N_{j,B_1})\log|t_j|$ for each $j$. The inverse frame factor $t_j^{-\ell(N_{j,B_1})}$ cancels this term. Taking orders along each $B_1$ gives a smooth metric on the class
\[
\sum_{i \in I} \ell(N_i)\,[D_i]|_{\widetilde{Z}} + \sum_{B_1,\, j \notin I} m_{B_1 j}\,\ell(N_{j,B_1})\,[B_1]
\]
in the sense of real linear combinations of log metrics on Cartier lines. The frame calculation specifies transformation rules and requires no irrational character. At distinct contacts with the same global $D_j$ we use the respective incidence markings.

\medskip
\noindent\emph{Step 4: Curvature and carrier support.}
In a local holomorphic disk coordinate $\zeta$, set $v = dx/d\zeta$. Applying $c_1 = -\frac{\mathrm{i}}{2\pi}\partial\bar{\partial}\log\|\cdot\|^2$ to $\log\|\cdot\|^2 = -4\pi\phi$ gives $2\mathrm{i}\,\partial\bar{\partial}\phi = \ell([v, \bar{v}])\,d\zeta\wedge d\bar{\zeta}$. By Griffiths horizontality in weight $-1$ with fixed graded flags (persisting across contacts by holomorphicity), $v$ has type $(-1,0)$ and satisfies $[N, v] = 0$. Whenever $v \neq 0$, $u_1 = [M_N, v]$ is $N$-primitive of weight $1$ and type $(0,1)$ with $[N, u_1] = v$, so \eqref{eq:adj-pos} yields
\[
0 < -\mathrm{i}B_0\big(u_1, [N, \bar{u}_1]\big) = \mathrm{i}\,\ell([v, \bar{v}]),
\]
showing that the Chern form of the metrized sum above is nonpositive with kernel $\ker(dx)$, and its negative is smooth and semipositive with the stated kernel.

Summing over the positive combination $\lambda$—for which $\lambda(N_i) = h(N_i) = e_i$ ($i \in I$) by \eqref{eq:strict-support}—and rewriting $-\sum_{i \in I} e_i[D_i] - \sum_{B_1, j\notin I} m_{B_1 j} e_j[B_1] = P|_{\widetilde{Z}}$ produces \eqref{eq:contact}. Finally, at any point of $\widetilde{Z}$ where the carrier strictly enlarges $\tau$, $\tau$ is a proper face of the specialized carrier (whose interior contains the local positive meridian sum), so at least one incident contact divisor carries a logarithm $N_{j,B_1} \notin \tau$, forcing $\lambda(N_{j,B_1}) > h(N_{j,B_1}) = e_j$ by \eqref{eq:strict-support}; conversely, contacts whose extra logarithms all lie in $\tau$ leave the carrier equal to $\tau$ and satisfy $\lambda(N_{j,B_1}) = e_j$. When $\tau = 0$, $P|_Z$ is trivial because $e_i = 0$ on zero-logarithm divisors. Evaluating \eqref{eq:contact} on complete $p$-vertical curves yields the final statement.
\end{proof}

\begin{rem}\label{rem:contact-real}
Proposition~\ref{prop:contact} gives a numerical counterpart to \cite[Thm.~5.1, (5.2)]{GGR2} in the positive-divisor frame convention. We can use real supporting forms because the rational line $A_X$ has already descended in Lemma~\ref{lem:lines}. A degree-zero calculation alone cannot prove torsion. In particular it cannot exclude nontorsion restrictions in $\operatorname{Pic}^0$.
\end{rem}

\subsection{Complete-curve rigidity with fixed carrier}\label{subsec:rigidity}

In \cite[Thm.~6.9]{GGR2} the map locally constant on the fibers of the lifted adjacent map takes values in
\[
 \bigl(\Gamma'_{I,\infty}\exp(\CC\sigma_{A'})\bigr)
       \backslash(\cM_I\cap\cS),\qquad
 \Gamma'_{I,\infty}=\Gamma_{I,\infty}\cap\exp(\QQ\sigma_{A'}).
\]
The smaller lifted quotient uses $\Gamma'_{I,\infty}\exp(\CC\sigma_I)$ on the constant-cone neighborhood. Remark~6.10 there explains how line bundles and sections recover the difference. Corollary~6.11 gives local constancy of the original orbit map on fibers of $\Theta_I$ when $Z_I^{\mathrm c}=Z_I^{\mathrm w}$. Here the relevant span is $\CC\tau$ for the chosen carrier. We give the compact-curve argument for this span.

\begin{lem}[Rigidity with fixed carrier]\label{lem:rigidity}
Along any complete integral curve in $\overline{B}$ on which the carrier $\tau$ continues locally unchanged and the marked adjacent periods are locally constant, the nilpotent orbit class \eqref{eq:pair} is constant in flat markings modulo $\exp(\CC\tau)$; in particular, $q$ contracts the curve.
\end{lem}

\begin{proof}
Pass to the smooth normalization $C$ of the curve. Because all unit changes in normal equations and transverse puncture monodromies lie in $\exp(\CC\tau)$, the nilpotent orbit continues analytically on the universal cover of $C$ modulo $\exp(\CC\tau)$. Analytic continuation around any loop in $C$ permutes the primitive extremal rays of $\tau$; by neatness (or linear injectivity of \eqref{eq:color} via Proposition~\ref{prop:match}), this finite permutation is trivial, fixing $\tau$ pointwise. Since the graded monodromy is finite by primitive Hodge positivity, pass to a finite étale cover of $C$ on which $\Gr^W$ is globally constant, and adopt the negative-first-Hodge-degree unipotent coordinates $\xi = \sum_{k \ge 1} \xi_{-k}$ of Proposition~\ref{prop:contact} inside the centralizer of $\tau$ (in which $\CC\tau$ is central of type $(-1,-1)$).

We work in the quotient by the central complex span $\CC\tau$, so that the real deck action is taken modulo $\RR\tau$. At drop one the coordinate $\xi_{-1}$ is constant by hypothesis. Since $F^0\cap\overline{F^0}=0$ in negative weight, a real vector whose projection modulo $F^0$ vanishes is zero. Thus there is no drop-one deck term. Suppose inductively that all lower-drop coordinates are constant and the deck action starts at drop $k$ in the quotient. Its leading term acts by adding the negative-first-degree projection of a real vector of weight $-k$, because commutators have larger drop. The lower differentials vanish, so Griffiths horizontality restricts the possible variation of $\xi_{-k}$ to type $(-1,1-k)$. At $k=2$ this calculation can be made in any local lift, projecting out the central span.

For $k=2$ take the $(-1,-1)$ component modulo $\CC\tau$. Its increments are real modulo $\RR\tau$, so its imaginary part is single-valued and harmonic on the compact curve. It is constant, and holomorphicity gives constancy of the component in the quotient. All remaining components already have zero differential. The real leading deck term therefore lies in $\RR\tau$.

For $k>2$ the conjugate type $(1-k,-1)$ is distinct and also has negative first degree. A real vector whose negative-first-degree projection is supported only in $(-1,1-k)$ must have zero projection. Hence the coordinates are single-valued and constant by compactness, and reality again kills the leading deck term. The induction terminates because the weight range is finite. At branch intersections the common limiting flag gives the same orbit. This proves constancy modulo $\exp(\CC\tau)$, and \eqref{eq:rule} contracts the curve.
\end{proof}

\begin{cor}[Curve characterization of connected fibers]\label{cor:contracted}
For any compatible complex $\cT$ and any complete integral curve $C \subset \overline{B}$ with generic open stratum $D_I^*$, $q_{\cT}$ contracts $C$ if and only if the carrier continues locally unchanged along $C$ and both the graded and adjacent flags are locally constant in flat markings (equivalently, $C \subset U_I$, $\Theta_I|_C$ is constant, and $C$ experiences no carrier increase). A proper connected subvariety of $\overline{B}$ is contracted by $q_{\cT}$ if and only if each of its complete integral curves satisfies these conditions.
\end{cor}

\begin{proof}
If $q_{\cT}(C)$ is a point, \eqref{eq:rule} forces the marked pair $(\tau, \cN)$ to be locally constant along $C$: the face condition rules out carrier jumps, and since $\exp(\CC\tau)$ lowers $W$-weight by two, the graded and adjacent flags lie in a countable $\Gamma$-orbit and are locally constant. Conversely, local constancy of the carrier implies unchanged weight $W$ along $C$, so $C \subset U_I$ and holomorphic extension of $\Theta_I$ across contacts via \eqref{eq:GGRmaps} together with Lemma~\ref{lem:rigidity} (which uses only the flat carrier and its internal polarizing directions, independently of boundary heights) proves constancy of $q_{\cT}|_C$. The extension to proper connected subvarieties follows by joining points via chains of complete integral curves (cf.\ Remark~\ref{rem:whycarriers}).
\end{proof}

Note that Corollary~\ref{cor:contracted} explains how changing $\cT$ alters boundary contractions even when level-one adjacent periods vanish: in the $X(N)^2$ cusp crossing of Section~\ref{sec:obstructions}, the exceptional $\PP^1$ has trivial adjacent variation, yet the diagonal subdivision prevents contraction because the carrier jumps at the two endpoints of the curve.

\begin{prop}[Two local Stein spaces]\label{prop:twosteins}
For any prescribed complex $\cT$ and boundary index set $I$, let $S_I(q)$ and $S_I(\Theta)$ denote the Stein factorizations of $q_{\cT}|_{U_I}$ and $\Theta_I : U_I \to Z_{I,1}$. There is a canonical proper surjective morphism with connected fibers
\begin{equation}\label{eq:twosteins}
S_I(q) \longrightarrow S_I(\Theta),
\end{equation}
which is an isomorphism if and only if no complete integral curve contained in a fiber of $\Theta_I$ undergoes a carrier increase. In particular, $\Theta_I$ always factors holomorphically through $S_I(q)$ without any matching or prime-divisor hypothesis.
\end{prop}

\begin{proof}
By \eqref{eq:rule} and Lemma~\ref{lem:strict}, the weight index $\delta$ is constant along $q_{\cT}$-fibers and strictly increases wherever $W$ jumps on $D_I \setminus U_I$; hence $q_{\cT}(U_I) = q_{\cT}(D_I) \setminus q_{\cT}(D_I \setminus U_I)$ has full preimage $U_I$ inside $D_I$, making $q_{\cT}|_{U_I} : U_I \to q_{\cT}(U_I)$ proper by base change. Along every connected component of a fiber of $q_{\cT}|_{U_I}$, the marked pair $(\tau, \cN)$ continues unchanged and $\exp(\CC\tau)$ acts trivially on adjacent pieces, so $\Theta_I$ is locally constant (also by Corollary~\ref{cor:contracted} on curves) and maps each connected $q_{\cT}|_{U_I}$-fiber into a single connected $\Theta_I$-fiber. Pushing forward $\cO_{U_I}$ yields the proper connected-fiber morphism \eqref{eq:twosteins}. Since compact analytic fibers in the projective manifold $\overline{B}$ are chain-connected by complete integral curves, Corollary~\ref{cor:contracted} shows that connected $\Theta_I$-fibers are contracted by $q_{\cT}|_{U_I}$—giving the inverse holomorphic descent to \eqref{eq:twosteins}—if and only if no complete curve in a $\Theta_I$-fiber increases its carrier. (In Section~\ref{sec:folding}, by contrast, two points separated by $\Theta_I$ lie in distinct connected components of a single $q_{\cT}|_{U_I}$-fiber.)
\end{proof}

\section{Relative ampleness}\label{sec:ampleness}

Because $X$ is initially constructed only as a normal proper algebraic space over $M_0$, we first record an elementary negativity lemma requiring no prior projectivity of the target.

\begin{lem}\label{lem:negativity}
Let $g : Z' \to W$ be a generically finite surjective morphism from a smooth projective variety $Z'$ onto an integral proper algebraic space $W$. If a nonzero effective real divisor $D'$ on $Z'$ satisfies $D' \cdot C = 0$ for every complete curve $C \subset Z'$ contracted by $g$, then at least one prime component of $D'$ maps onto a Weil divisor in $W$.
\end{lem}

\begin{proof}
Suppose to the contrary that every component of $D'$ maps into codimension at least two in $W$. Choose an affine étale chart $U \to W$ meeting $g(\operatorname{Supp} D')$; the base change $Z'_U = Z' \times_W U$ is smooth and projective over $U$ (via its closed graph in $U \times Z'$), and passing to a component dominating an irreducible reduced component of $U$ meeting the pulled-back divisor preserves generic finiteness and degree-zero intersection on vertical complete curves by the projection formula. Let $H'$ be a general effective $U$-very ample divisor on this projective source over $U$. Because $g_U(H')$ and $g_U(\operatorname{Supp} D'_U)$ are proper closed subsets of the affine scheme $U$, a suitable power of a nonzero regular function on $U$ vanishing along both images pulls back to a principal effective divisor $P'$ containing $H'$ and vanishing along every component of $D'_U$ with multiplicity strictly exceeding that in $H'$. Letting $a > 0$ be maximal such that $R' = P' - H' - a D'_U \ge 0$, some component $D'_0$ of $D'_U$ is not contained in $\operatorname{Supp} R'$. Because $\dim g_U(D'_0) \le \dim U - 2 < \dim D'_0$, a general point of $D'_0$ lies on a complete integral curve $C$ contracted by $g_U$ and not contained in $\operatorname{Supp} R'$, yielding $0 = P'\cdot C = H'\cdot C + a(D'_U\cdot C) + R'\cdot C \ge H'\cdot C > 0$, a contradiction.
\end{proof}

\begin{prop}\label{prop:ample}
The rational line bundle class $A_X = -D_X$ on $X$ is relatively ample with respect to $b : X \to M_0$. Consequently, $X$ is a normal projective variety and $-E = q^*A_X$ is $p$-semiample.
\end{prop}

\begin{proof}
We first prove $A_X^k \cdot W > 0$ by induction on $k = \dim W \ge 0$ for every integral closed subspace $W$ of a closed fiber of $b : X \to M_0$. The case $k = 0$ is immediate. For $k > 0$, slice a dominating irreducible component of $q^{-1}(W)$ by general ample hyperplanes on $\overline{B}$ to obtain an integral projective subvariety $Z \subset q^{-1}(W)$ mapping generically finitely onto $W$, and pass to the smooth projective resolution and finite marking cover $g : \widetilde{Z} \to W$ of Proposition~\ref{prop:contact}. Lemma~\ref{lem:toM0} identifies $b^{-1}(M^+)\to M^+$ with an isomorphism. A positive-dimensional $W$ therefore lies over the boundary. Thus the generic carrier $\tau$ of $Z$ is nonzero and \eqref{eq:contact} gives $g^*A_X \equiv A_Z + \Delta_Z$, where both $g^*A_X$ and $A_Z$ are nef.

Along any complete curve $C \subset \widetilde{Z}$ contracted by $g$, the orbit class in $X$ is constant, so the graded and adjacent flags lie in a countable set and the marked adjacent differential vanishes identically on $C$; hence $A_Z \cdot C = 0$, and therefore $\Delta_Z \cdot C = (g^*A_X - A_Z)\cdot C = 0$. If $\Delta_Z \neq 0$, Lemma~\ref{lem:negativity} produces a component of $\Delta_Z$ mapping onto a divisor in $W$, so nefness of $g^*A_X$, the projection formula, and the induction hypothesis give
\begin{equation}\label{eq:ample-ind}
(\deg g)\,A_X^k \cdot W = (g^*A_X)^k \ge (g^*A_X)^{k-1}\cdot \Delta_Z > 0,
\end{equation}
because writing $g^*A_X = A_Z + \Delta_Z$ expands $(g^*A_X)^k = (g^*A_X)^{k-1}\cdot A_Z + (g^*A_X)^{k-1}\cdot \Delta_Z$ with $(g^*A_X)^{k-1}\cdot A_Z \ge 0$ by Kleiman nefness of $g^*A_X$ and smooth semipositivity of $A_Z$.

If instead $\Delta_Z = 0$, the carrier $\tau$ is locally constant across all of $\widetilde{Z}$. Were the smooth semipositive $(1,1)$-form representing $A_Z$ of rank strictly less than $k$ everywhere, choosing a general point $z_0 \in \widetilde{Z}$ where $g$ is quasi-finite and the marked adjacent map has maximal constant rank would yield a positive-dimensional local fiber germ; since global $\Theta_I$-fibers on $\widetilde{Z}$ are closed analytic (hence projective), slicing a positive-dimensional fiber component through $z_0$ produces a complete curve through $z_0$ along which $\tau$ is unchanged and $\Theta_I$ is constant. Lemma~\ref{lem:rigidity} then forces $q$ (and hence $g$) to contract that curve, contradicting quasi-finiteness of $g$ at $z_0$. Thus the smooth semipositive form representing $A_Z$ has full rank $k$ on a dense open subset of $\widetilde{Z}$, giving $(\deg g)\,A_X^k \cdot W = \int_{\widetilde{Z}} A_Z^k > 0$ and completing the induction.

By the Nakai--Moishezon criterion for real line bundles on complete algebraic spaces \cite[Thm.~1.6]{FM} (which tests only integral closed subspaces), $A_X$ restricts to an ample $\QQ$-line bundle on every closed fiber $C = X_y$ ($y \in M_0$); in particular, every closed fiber is a projective scheme. Let $D'$ be an actual Cartier multiple of $A_X$, and let $\mathfrak{m}$ be the maximal ideal of $\cO_{M_0, y}$. Because $\bigoplus_{j \ge 0} \mathfrak{m}^j\cO_X / \mathfrak{m}^{j+1}\cO_X$ is a finitely generated graded module over the polynomial algebra $\cO_C[t_1,\dots,t_r]$ on generators of $\mathfrak{m}$, resolving it for $\dim C + 1$ steps by finite direct sums of degree-shifted copies of fixed coherent sheaves on $C$ and applying Serre vanishing on the projective scheme $C$ together with $\operatorname{cd}(C) = \dim C$ yields simultaneous vanishing
\[
H^1\big(C,\, (\mathfrak{m}^j\cO_X / \mathfrak{m}^{j+1}\cO_X) \otimes \cO_C(lD')\big) = 0 \qquad \text{for all } j \ge 0
\]
for $l \gg 0$ sufficiently large that $lD'|_C$ is also very ample. Sections embedding $C \hookrightarrow \PP^N$ therefore lift compatibly to all infinitesimal neighborhoods of $C$, hence to $\widehat{(b_*\cO_X(lD'))}_y$ by Knutson's theorem on formal functions for proper algebraic spaces \cite[Ch.~V, Thm.~3.1]{Kn}. Only the restrictions to $C$ are needed. The completed stalk and the original finite module agree modulo $\mathfrak m$, so we may choose actual germs with these same restrictions. Represent them by sections over a common Zariski neighborhood $U\ni y$ in $M_0$. Shrinking $U$ around $y$ removes the proper closed image $b(\operatorname{Bs})$ of the base locus, makes the resulting proper $U$-morphism $b^{-1}(U) \to \PP^N_U$ finite (by openness of quasi-finiteness from $C$), and then makes it a closed immersion by Nakayama's lemma on the coherent structure-sheaf cokernel. Covering $M_0$ by such Zariski neighborhoods proves that $b : X \to M_0$ is projective with $b$-ample $A_X$, hence $X$ is a projective variety and $P = q^*A_X$ is $p$-semiample.

Finally, since $M_0 = \Proj \bigoplus_{m \ge 0} H^0(\overline{B}, m s\LB)$ carries an ample Cartier bundle $H_0$ pulling back to $s\LB$, $A_X + (d/s)b^*H_0$ is ample on $X$ for all sufficiently large multiples $d$ of $s$; since $q_*\cO_{\overline{B}} = \cO_X$ and $q^*(A_X + (d/s)b^*H_0) = d\LB - E$, this establishes \eqref{eq:proj} together with the interior identifications of Proposition~\ref{prop:openquot} and Lemma~\ref{lem:toM0}.

Whenever the determinant and divisor descend to rational Cartier classes $L_Z,D_Z$ on a finite target $Z$ under $X$, the pullback of $dL_Z-D_Z$ is $dL_X-D_X$. Indeed $q^*$ is injective on rational Picard groups by the projection formula and the Stein identity. Finite surjectivity gives ampleness on $Z$ by \cite[Thm.~1.6]{FM}. For the prescribed test of Proposition~\ref{prop:twod}, the ray heights are invariant under integral conjugacy and linear on each cell, so they agree on identified carriers. Lemma~\ref{lem:lines} applies to $\barY_{\cT}^+$ under \eqref{eq:P0} and to $\barY_{\cT}$ when the exact charts exist. For the simultaneous construction use Proposition~\ref{prop:match}. This gives the projectivity assertions of Theorems~\ref{thm:C} and~\ref{thm:D} for neat $\Gamma$. Sections~\ref{sec:presentations}--\ref{sec:adjacent-descent} address the presentations, finite level and adjacent maps.
\end{proof}

\begin{cor}[Comparison of projective choices]\label{cor:cofinal-proj}
Over any fixed initial model, the projective completions of Theorem~\ref{thm:C} form a cofinal directed system in which the morphism order among connected targets $X$, among maximal finite targets $\barY^+$, and among exact orbit targets $\barY$ coincides with the cone-refinement order.
\end{cor}

\begin{proof}
Any connected refinement morphism $X_1 \to X_2$ over $\mathrm{id}_{M^+}$ maps the pure-period equivalence relation $R^*$ into its counterpart by specialization and pulls back the subsheaf \eqref{eq:analytic-intersect}, inducing a unique morphism $\barY_1^+ \to \barY_2^+$ over $\mathrm{id}_Y$; conversely, any morphism $\barY_1^+ \to \barY_2^+$ (or $\barY_1 \to \barY_2$) over $\mathrm{id}_Y$ lifts uniquely to the normalizations in $\CC(M^+)$, namely $X_1 \to X_2$. For exact orbit targets under refinement, matching \eqref{eq:pairtest} on the coarser complex ensures that whenever two fine attained pairs agree in some $\Gamma$-marking, their original cones share an orbit flag and have intersecting interiors, forcing their coarse carriers around an interior point of the fine carrier (and coarse orbits) to coincide; on aligned slice charts with fine carrier $\sigma \subset \nu$ ($\fl_\sigma \subset \fl_\nu$), the toric map $\cA_\sigma \to \cA_\nu$ paired with reslicing via \eqref{eq:sliceformula} gives a marking-independent holomorphic map on reduced slice charts by \eqref{eq:knupair} and density of the pure locus. Common projective refinements of finitely many Theorem~\ref{thm:C} choices are obtained by feeding all of their cells into Lemma~\ref{lem:simultaneous}, and density of $Y$ guarantees uniqueness of all comparison morphisms.
\end{proof}

\part{Presentations, markings and adjacent periods}\label{part:III}

\section{A common target for different presentations}\label{sec:presentations}

Fixing the ambient period quotient $\Gamma\backslash\perdom$ and the reduced closed pure image $Y \subset \Gamma\backslash\perdom$, we now show that simultaneous refinement makes both image compactifications $\barY$ and $\barY^+$ independent of the source parametrization.

\begin{thm}[Independence of presentation]\label{thm:commonimage}
Consider finitely many presentations $V_i \to M_i^+ \to Y \subset \Gamma\backslash\perdom$ as in \eqref{eq:stein} (possibly differing in base dimension, generic fiber dimension, and Stein function field $\CC(M_i^+)$) equipped with finite lists of prescribed complexes on their initial SNC models $\widehat{B}_i$. There exist simultaneous refinements as in Theorem~\ref{thm:C} yielding a single common projective exact-orbit target $\barY$, a single common projective maximal descent $\barY^+$ over $Y^\BB$, and for each presentation $i$ a commutative diagram
\begin{equation}\label{eq:commondiag}
\begin{tikzcd}
\overline{B}_i \arrow[r, "q_i"] & X_i \arrow[r, "\pi_{i,+}"] \arrow[d] & \barY^+ \arrow[r, "\nu_+"] \arrow[d] & \barY \\
& M_{0,i} \arrow[r] & Y^\BB &
\end{tikzcd}
\end{equation}
in which $\pi_{i,+}$ and $\nu_+$ are finite surjections. Writing $n_{\barY} : \barY^\nu \to \barY$ for the normalization and $j : Y \hookrightarrow \barY$, we have
\begin{align}
X_i &= \text{normalization of } \barY \text{ in } \CC(M_i^+), \label{eq:Xi-norm}\\
\barY^+ &= \Spec_{\barY}\!\big(j_*\cO_Y \cap (n_{\barY})_*\cO_{\barY^\nu}\big) \quad \text{inside the rational functions of } \barY. \label{eq:Tplus-common}
\end{align}
In particular, $\barY^+ = \barY^\nu$ whenever $Y$ is normal, each $X_i$ dominates every prescribed connected model on $\widehat{B}_i$, and $\barY^+$ dominates every Hausdorff compactification of $Y$ receiving a morphism over $Y$ from any of those prescribed connected models.
\end{thm}

\begin{proof}
Apply Section~\ref{sec:comparisons} to the disjoint union of all labelled original cones across all $\widehat{B}_i$, including all cross-source comparisons \eqref{eq:pairtest} as well as the realizations of all prescribed cells, and construct a single comparison-invariant upper hull $h$ via Section~\ref{sec:divisor}. Pulling the resulting linearity fans back to the CMCs on $\widehat B_i$ gives a CMCX $\cT_i$ on that presentation. Only the finite targets are identified across presentations.

For two final smooth models let $K\subset\overline B_1\times\overline B_2$ be the reduced closure of $V_1\times_Y V_2$. Its projections are proper surjections. Approach any point of $K$ by a disk with punctured disk in this fiber product. In a common $\Gamma$-marking the pure periods agree. The disk logarithm is a sum with strictly positive multiplicities for every nonzero meridian at either center. Indeed a coordinate identically zero on the disk can belong only to a zero-log divisor. Thus the common logarithm lies in the relative interiors of both assigned carriers. Untwisting the disk gives a common limiting flag up to the respective carrier exponentials. Cross-source matching \eqref{eq:M} identifies the carriers and orbits.

The image of $K$ in $\barY_1\times \barY_2$ is therefore the compact graph of a homeomorphism. At any corresponding pair choose the same marking, lattice and slice on both sides. Apply the compact comparison of Lemma~\ref{lem:bound} on the disjoint union of sources, as in Proposition~\ref{prop:rawcharts}. The aligned slice values agree for corresponding nearby points, since the remaining transports stabilize the central pair. Every nearby class is attained on both sides, so the reduced image germs coincide with all their branches. This proves $\barY_1\simeq \barY_2=\barY$ as projective varieties, with matching $L_{\barY},D_{\barY}$ by Lemma~\ref{lem:lines}.

Each $X_i$ is normal and finite over $\barY$, giving \eqref{eq:Xi-norm}. On any affine open of $\barY$, an element of $\CC(Y) \subset \CC(M_i^+)$ is integral over $\cO_{\barY}$ in $\CC(M_i^+)$ if and only if it is regular on $\barY^\nu$, so intersecting $(\pi_i)_*\cO_{X_i}$ with $j_*\cO_Y$ yields \eqref{eq:Tplus-common} independently of $i$. Finally, Proposition~\ref{prop:univplus} below applied to $X_i \to M_{0,i} \to Y^\BB$ supplies $\barY^+ \to Y^\BB$ in \eqref{eq:commondiag} and proves universal domination by $\barY^+$.
\end{proof}

\begin{prop}[Universal property of $\barY_{\cT}^+$]\label{prop:univplus}
Whenever a finite descent of $X_{\cT}$ exists, let $\barY_{\cT}^+$ be its maximal version (Proposition~\ref{prop:maximal} or Remark~\ref{rem:maximal-general}). Any holomorphic map from $X_{\cT}$ to a Hausdorff complex space whose restriction to $M^+$ factors as a holomorphic map on $Y$ composed with $f : M^+ \to Y$ factors uniquely and holomorphically through $\barY_{\cT}^+$ (with no finiteness assumption on the map).
\end{prop}

\begin{proof}
Continuity and Hausdorffness force the map to be constant on $R$ and hence on $R^*$, giving a continuous factorization through the quotient topology of $\barY_{\cT}^+$; pulling back local ambient embedding coordinates of the target produces functions in \eqref{eq:analytic-intersect} satisfying the target defining equations by reduction.
\end{proof}

Observe that the cofinal system of compactifications $\barY^+$ depends explicitly on the pair $(Y, \Gamma)$: replacing $\Gamma$ on a resolution of a singular period image $Y$ by the smaller monodromy image of $\pi_1$ of that resolution can alter both the open quotient $Y$ and which boundary flags become equivalent.

\section{Finite level and the adjacent period maps}\label{sec:level}

Assume throughout this section that the simultaneous subdivision of Section~\ref{sec:comparisons} and upper hull $h$ of Section~\ref{sec:divisor} have been fixed on $\widehat{B}$, assuming only unipotent local boundary monodromy (dropping neatness of $\Gamma$). Notice that \eqref{eq:pairtest}, \eqref{eq:color}, and the entire construction of $\overline{B}$ and $E$ in Sections~\ref{sec:comparisons} and~\ref{sec:divisor} depend only on rational cones and integral double cosets, requiring no neatness.

\subsection{Removing neatness via normal neat covers}\label{subsec:remove-neat}

Choose a normal neat subgroup $\Delta\triangleleft\Gamma$ of finite index, for instance by intersecting with a principal congruence subgroup of level $n\ge3$. Put $A=\Gamma/\Delta$. Use the finite étale cover $V'\to V$ of choices of a $\Delta$-marking in the $\Gamma$-marking. For the actual monodromy group it is connected. In simultaneous presentations with a fixed ambient group we take all cosets, including every component if necessary. Normalize $\overline B$ in this cover and take a regular projective toroidal resolution $a:\overline B'\to\overline B$. Locally the cover corresponds to a finite-index meridian sublattice, so boundary coordinates pull back to monomials times units.

Assign to each point $s' \in \overline{B}'$ the carrier $\tau_{a(s')}$ of its downstairs image. Because any positive combination of upstairs local logarithms uses every vanished downstairs coordinate with positive total order, $\tau_{a(s')}$ remains the minimal face containing the local upstairs logarithms, and lifting arcs across sectors of $V' \to V$ (taking finite parameter roots as needed) realizes every $\Delta$-coset lift of an attained $\Gamma$-pair above the exact same point of $\overline{B}$. Applying the sequential valuative comparison of Lemma~\ref{lem:bound} on $\overline{B}'$-charts with neat group $\Delta$ together with Proposition~\ref{prop:match} shows both that $\Delta$-orbit equivalence is closed on $\overline{B}'$ and that any sequence of $\Delta$-equivalent pairs approaching aligned centers eventually shares identical one-cone slice values.

\begin{lem}[Reduced image charts at neat level]\label{lem:imagecharts}
On $\overline{B}'$ equipped with the assigned downstairs carriers and neat monodromy $\Delta$, the quotient $\barYp$ of $\overline{B}'$ by equality of attained $\Delta$-pairs is a compact Hausdorff reduced complex space receiving a proper holomorphic surjection $\overline{B}' \to \barYp$ and locally isomorphic to the reduced slice image in \eqref{eq:slicepair} (with all branches included).
\end{lem}

\begin{proof}
Closedness of $\Delta$-equivalence on $\overline{B}'$ follows directly from Lemma~\ref{lem:bound} and Proposition~\ref{prop:match}, making the topological quotient $\barYp$ compact Hausdorff. Fixing a compact fiber $F \subset \overline{B}'$, align source charts along $F$ to a single full-cone representative $(\sigma, \cN)$; comparing with a constant sequence via aligned local equality shows that points of $F$ near each chart center take the central slice value, and covering $F$ by slightly smaller open closures separates $\Delta$-equivalence by slice equality on an open neighborhood of $F$. Shrinking to a $\Delta$-equivalence-saturated open neighborhood $U_1 \supset F$, choosing a smaller saturated open $U_2$ with $F \subset U_2 \Subset U_1$, and restricting the slice target to an open $W$ disjoint from the compact frontier image $a_\sigma(\partial U_2)$ yields a proper holomorphic map $U_2 \cap a_\sigma^{-1}(W) \to W$ whose reduced analytic image carries the quotient topology. Overlaps glue biholomorphically across faces via the ambient face transitions of Section~\ref{subsec:slices}.
\end{proof}

Comparing $\overline{B}'$ with any deck translate on a common regular toroidal refinement shows that $A = \Gamma / \Delta$ acts holomorphically on $\barYp$ by changing markings. Because $\overline{B}' \to \barYp \to \barYp/A$ is constant on fibers of $a : \overline{B}' \to \overline{B}$, the Stein sheaf identity on the toroidal resolution followed by $A$-invariants on the normalization descends a proper holomorphic surjection onto the compact reduced complex space $\barY = \barYp/A$:
\begin{equation}\label{eq:nonneat-u}
u : \overline{B} \longrightarrow \barY = \barYp/A.
\end{equation}
Over $\sigma = 0$, $\barYp$ restricts to the reduced preimage $Y' \subset \Delta\backslash\perdom$ of $Y$; because taking $A$-invariants is exact in characteristic zero, $Y'/A$ recovers $Y \subset \Gamma\backslash\perdom$ with its exact reduced analytic structure, and $u^{-1}(Y) = V$. We define the connected target $X$ in the non-neat case as the normal Stein factor of $u = \pi \circ q : \overline{B} \xrightarrow{q} X \xrightarrow{\pi} \barY$ (which coincides with the connected completion $\overline{\wp}$ of \cite{DT} when $\Gamma$ is neat, satisfies \eqref{eq:rule}, and maps to $M_0$ as in Lemma~\ref{lem:toM0}).

On $\barYp$, the slice formulas of Lemma~\ref{lem:lines} construct rational $L_{\barYp}$ and $D_{\barYp}$ pulling back to $a^*\LB$ and $a^*E$. For a positive integer $k$ clearing denominators into honest line bundles $\cL'_{\barYp}$ on $\barYp$, form the $A$-linearized tensor norm $\cM' = \bigotimes_{g \in A} g^*\cL'_{\barYp}$ equipped with the permutation linearization (on which point stabilizers in $A$ act trivially as $+1$, so invariant local frames exist by averaging) and divide by $k|A|$ to obtain rational $L_{\barY}$ and $D_{\barY}$ on $\barY$. Note that over $Y'$, the fiberwise isomorphism
\[
\Psi_{y'} : \bigotimes_{g \in A} (\cL'_{\barYp})_{g y'} \xrightarrow{\ \sim\ } (\cL'_{\barYp})_{y'}^{\otimes |A|}, \qquad \bigotimes_{g \in A} v_g \longmapsto \bigotimes_{g \in A} (g^{-1})_*(v_g),
\]
intertwines the permutation $A$-linearization identically with the $|A|$-th power of the canonical Hodge-isometry $A$-linearization of \cite[\S5.1]{BFMT} without any torsion character twist; on $\overline{B}$, the resulting nonvanishing canonical comparison section over $V$ and its inverse pull back via the proper surjection $a$ to holomorphic sections across $\overline{B}'$, hence are locally bounded and extend across $\overline{B} \setminus V$ by smoothness of $\overline{B}$ (while $q^*\pi^*D_{\barY} = E$ checks prime by prime after pulling back by $a$).

Algebraizing $X$ and $\barY$ as proper algebraic spaces via the neatness-free Moishezon argument of Section~\ref{subsec:closing} and proper GAGA \cite[Thm.~A.1]{Hal}, Proposition~\ref{prop:ample} applies verbatim to $X$ (using injectivity of \eqref{eq:color} to fix carrier rays pointwise in Lemma~\ref{lem:rigidity}), proving that $X$ and $\barY$ are projective varieties satisfying \eqref{eq:proj}. Defining $\barY^+$ over $\barY$ by the coherent sheaf intersection \eqref{eq:intersect} finally yields a projective scheme $\barY^+$ finite over $\barY$ restricting to $Y$ (and coinciding with $\barY^\nu$ when $Y$ is normal), completing the existence and polarization statements of Theorem~\ref{thm:C}(i) without neatness.

\section{Descent of adjacent period maps to reduced images}\label{sec:adjacent-descent}

\begin{prop}\label{prop:literal}
Under the construction of Theorem~\ref{thm:C}, for each of $v = u = \pi q$, $q$, or $\pi_+ q$ and every boundary stratum $I$ of $\overline{B}$, the image $Y_I(v) = v(U_I)$ is locally closed,
\begin{equation}\label{eq:YI-open}
Y_I(v) = v(D_I) \setminus v(D_I \setminus U_I), \qquad U_I = D_I \cap v^{-1}\big(Y_I(v)\big),
\end{equation}
and $\Theta_I$ factors through a proper holomorphic map
\begin{equation}\label{eq:hI-holo}
h_I : Y_I(v)_\red \longrightarrow \Gamma_I \backslash \cM_I^1, \qquad \Theta_I = h_I \circ v|_{U_I},
\end{equation}
each of whose local target-embedding coordinate germs extends holomorphically to an ambient open neighborhood in the completion.
\end{prop}

\begin{proof}
Constancy of $\delta$ on $u$-fibers and strict increase of $\delta$ on $D_I \setminus U_I$ (Lemma~\ref{lem:strict}) yield \eqref{eq:YI-open} and make $v|_{U_I} : U_I \to Y_I(v)$ proper by base change from $D_I$. It suffices to establish \eqref{eq:hI-holo} and ambient coordinate extensions for $v = u$, as the assertions for $X$ and $\barY^+$ then follow by composition.

At any $y \in Y_I(u)$, pick a point of $U_I$ over $y$ with marked representative $(\tau, \cN_{\tau,F})$. Then
\begin{equation}\label{eq:tau-c2}
N_i \in \tau \;\; (i \in I), \qquad W(\tau) = W_I, \qquad \exp(\CC\tau) \subset C_{I,\CC}^{-2}.
\end{equation}
At any other point of $U_I$ over $y$ (even in a different connected component of $U_I \cap u^{-1}(y)$), Proposition~\ref{prop:match} forces any pair-identifying $\gamma \in \Gamma$ to carry each individual distinguished logarithm $N_i$ ($i \in I$) to its counterpart, so comparing with the fixed $I$-markings of \eqref{eq:GGRmaps} introduces only an element of the pointwise centralizer $\Gamma_I$, which together with \eqref{eq:tau-c2} proves set-theoretic factorization of $\Theta_I$.

For holomorphicity, fix a lift $y' \in \barYp$ of $y$ and center the slice \eqref{eq:sliceformula} at $F_* \in \cN_{\tau,F} \subset \cM_I$ in the transported $I$-marking, with holomorphic flag projection $S = F^\natural$ on the reduced chart of $\barYp$. Shrinking around $y'$ inside $\barYp \setminus u'(a^{-1}(D_I \setminus U_I))$ and excluding components of $a^{-1}(D_I)$ missing the fiber over $y'$, Proposition~\ref{prop:match} ensures that every chart of $\overline{B}'$ meeting $a^{-1}(D_I)$ over $y'$ matches the original pre-ramification logs $N_i$ ($i \in I$) up to $\Gamma_I$. Even at nearby points where the carrier specializes to a proper face $\tau' \prec \tau$, the nonvanishing parameter exponentials and $a$-unit logarithms all lie in $\CC\tau$, so by \eqref{eq:tau-c2} the slice translation $\exp(-z(F))$ acts through $C_{I,\CC}^{-2}$ on $\cM_I$, proving
\begin{equation}\label{eq:slice-theta}
S \in \cM_I \quad \text{and} \quad \pi_I(S) = \Theta_I \text{ upon pullback to } \overline{B}', \qquad \pi_I : \cM_I \longrightarrow \Gamma_I \backslash \cM_I^1.
\end{equation}
Embedding a neighborhood of $h_I(y) \in \Gamma_I\backslash\cM_I^1$ into a polydisk and extending each coordinate $f_0 \circ \pi_I$ from the complex submanifold $\cM_I$ near $F_*$ to a holomorphic function $\widetilde{f}_0$ on the ambient Schubert cell yields holomorphic germs $\widetilde{f}_0(S)$ on $\barYp$ at all preimages of $y$; assembling them into $f'$ on an $A$-invariant disjoint union of neighborhoods and averaging
\begin{equation}\label{eq:average}
|A|^{-1} \sum_{g \in A} g^* f'
\end{equation}
produces an ambient holomorphic germ on $\barY = \barYp/A$ whose restriction to $Y_I(u)_\red$ computes the coordinate of $h_I$ (and satisfies all target defining equations by reduction). Properness of $h_I$ follows from $h_I^{-1}(K) = v(\Theta_I^{-1}(K))$ and properness of $\Theta_I$. Whenever $I \subset J$ with $W_I = W_J$, $h_I|_{v(U_J)} = \iota_{JI} \circ h_J$ for the GGR comparison $\iota_{JI}$ \cite[Lem.~3.1]{GGR2} by agreement on $U_J$ and reducedness.
\end{proof}

\subsection{Prime-label criteria for unrefined complexes}\label{subsec:primetest}

For an unrefined prescribed complex $\cT$ with neat $\Gamma$, inspecting the proof of Proposition~\ref{prop:literal} via Lemma~\ref{lem:germ} shows that $\Theta_I$ descends holomorphically to $q_{\cT}(U_I)_\red$ (respectively to $\barY_{\cT}^+$ or $\barY_{\cT}$ when finite or exact slice charts exist) provided any $\Gamma$-transport identifying the marked pairs at two points of the same final prime $D_i$ inside a single CLF (respectively a single target fiber) maps the first distinguished logarithm $N_i$ to the second.

\begin{cor}[Unrefined complexes on surfaces]\label{cor:fixedsurface}
On any smooth surface with neat $\Gamma$, every prescribed connected completion $X_{\cT}$ is projective of the form \eqref{eq:proj} and recovers $\Theta_I$ holomorphically on every reduced boundary image $q_{\cT}(U_I)_\red$. More generally, in arbitrary base dimension $\Theta_I$ descends to $q_{\cT}(U_I)_\red$ whenever any change in the active set of nonzero meridian labels across incident strata of $\widehat{B}$ forces disjoint relative interiors of the two original cones as soon as the smaller cone has dimension at least two (in particular, whenever nonzero local meridians at each point of $\widehat{B}$ are linearly independent).
\end{cor}

\begin{proof}
Projectivity on a surface holds by Theorem~\ref{thm:D}. For the prime-label condition, when $\dim\tau \le 1$ the distinguished logarithm on $D_i$ is either $0$ or a positive rational multiple of the unique primitive integral generator of $\tau$, determined uniquely by the integral content of a cleared multiple and hence preserved by every $\Gamma$-conjugacy. When $\dim\tau \ge 2$, $\tau^\circ$ lies inside the relative interiors of the original cones along the entire CLF, so the assumed incidence hypothesis keeps the active original prime labels constant and flat along the CLF; since $N_i = \sum_j \ord_{D_i}(g^*Z_j)\widehat{N}_j$ (where $g:\overline B\to\widehat B$ and $\widehat N_j$ is the logarithm at $Z_j$) has constant multiplicities along $D_i$ and any other pair-identifying transport differs by $\operatorname{Stab}_\Gamma(\tau, \cN) = \Gamma_\tau$ fixing $\tau$ pointwise, $N_i$ matches at both ends. On a surface, cones of dimension two occur only at isolated crossings of $\widehat{B}$, making the incidence condition vacuous.
\end{proof}

\begin{cor}[Cone dimension at most one]\label{cor:fixedray}
If every original monodromy cone on $\widehat{B}$ has dimension at most one (in arbitrary base dimension), then every unmodified complex satisfies \eqref{eq:M} and gives projective targets $X_{\cT}, \barY_{\cT}^+, \barY_{\cT}$, all three of which recover $\Theta_I$ on their reduced boundary images.
\end{cor}

\begin{proof}
Two rays with intersecting relative interiors coincide, giving \eqref{eq:M} automatically, while Theorem~\ref{thm:D} (via Proposition~\ref{prop:twod}) gives projectivity and the $\dim\tau \le 1$ content argument of Corollary~\ref{cor:fixedsurface} verifies the prime-label test on all three spaces.
\end{proof}

\emph{Prime-label synchronization at deep principal level.} Fixing a smooth compatible model and carrier assignment for neat $\Gamma$ prior to taking a level cover, consider transports identifying two carrier cones. Two such transports differ on the source by a stabilizer of the cone. It permutes the primitive extremal rays, hence acts trivially on their span by neatness. Thus each ordered pair of cones contributes at most one restriction to the span, giving finitely many nonzero differences between transported and labelled logarithms after clearing denominators. Passing to a principal congruence level $\Delta \triangleleft \Gamma$ modulo which none of those nonzero cleared discrepancies vanishes—and assigning the fixed downstairs carriers to any toroidal resolution of the normalized $\Delta$-cover—ensures that comparing two occurrences of any upstairs prime $E_1$ ($N_{E_1} = \sum m_j N_j$) along a lifted path of nearby pure points differs from the pair-identifying transport by an element of the normal subgroup $\Delta$, forcing exact term-by-term agreement of each $N_j$ and hence of $N_{E_1}$.

\subsection{Prescribed connected completions at non-neat level}\label{subsec:nonneat-prescribed}

For a prescribed complex $\cT$ and unipotent boundary monodromy let $\Delta\triangleleft\Gamma$ and $A=\Gamma/\Delta$ be as in Section~\ref{subsec:remove-neat}. Normalize a smooth compatible source $S$ in the level cover to obtain $\widehat S$, then resolve toroidally. Keep the downstairs carriers on that resolution, with the full translation lattices for $\Delta$. We allow complexes without \eqref{eq:M}.

For finite targets at non-neat level we use the following convention. Exact charts mean the quotient by $A$ of the exact reduced image charts at this neat level. For the assertion about $\barY^+$ alone, assume the assigned neat-level connected space admits a finite descent with period charts to a compactification of the full inverse image $Y'$ of $Y$. We impose no cone test directly on an arbitrary coarse quotient with stabilizers.

\begin{prop}\label{prop:allgroups}
Let $X'_{\cT}$ be the assigned-carrier connected quotient at neat level given by Proposition~\ref{prop:assigned}. With $X_{\cT}=X'_{\cT}/A$, Theorems~\ref{thm:A} and~\ref{thm:D} and Corollary~\ref{cor:fixedsurface} hold under the preceding convention. The equivalence of (i)--(iii) in Theorem~\ref{thm:galois}, the algebraic normalization and conductor criteria of Theorem~\ref{thm:conductor}, and Theorem~\ref{thm:commonimage} hold without neatness.
\end{prop}

\begin{proof}
\emph{The connected quotient.}
Each resolution fiber over $\widehat S$ is connected and lies over one downstairs $\Gamma$-class. Only finitely many $\Delta$-classes occur above it. Each has compact analytic preimage with finitely many connected components by Proposition~\ref{prop:assigned}. Thus the resolution fiber contracts to a point in $X'_{\cT}$, giving a map $\widehat S\to X'_{\cT}$ with connected fibers and the Stein sheaf identity. Comparing the resolution with a deck translate on a common toroidal refinement induces the $A$-action on $X'_{\cT}$. The group law follows on the dense open. Each downstairs fiber is the image of one fiber upstairs, by transitivity on the lifts of its target point. Taking invariants gives $(q_{\cT})_*\cO_S=\cO_{X_{\cT}}$. Each $\Gamma$-class is a finite union of disjoint compact fibers, so these are precisely its connected components. This agrees with the Stein construction when $\barY$ exists. The proof of Theorem~\ref{thm:A} uses this description, the disk directions on the downstairs compatible source and the Stein identity, and applies unchanged.

\emph{Polarizations and finite targets.}
Under the height test of Section~\ref{subsec:prescribed-walls}, the toric equations of Lemma~\ref{lem:lines} give $D_{X'}$ on the assigned quotient with pullback $a^*E$. Tensor norms as in Section~\ref{subsec:remove-neat} give the downstairs classes, with the divisor identity tested after pullback. Algebraize the proper spaces as in Section~\ref{subsec:closing}. In Lemma~\ref{lem:rigidity} first kill the finite permutation action on the primitive carrier rays by a finite cover of the curve. Proposition~\ref{prop:ample} now gives the connected projectivity assertion.

If the neat-level exact image exists, $A$ acts on it by the chart comparisons, and the norm construction of Section~\ref{subsec:remove-neat} gives the ample classes on its quotient. For the case of period charts alone, take the maximal descent $\barYp^+$ at neat level. Its existence under the stated hypothesis follows from Section~\ref{subsec:closing}, whose sufficiency proof uses only the finite germs and the bound on orbit classes. The action on $X'_{\cT}$ descends to $\barYp^+$ by the universal property in Proposition~\ref{prop:univplus}, applied to each change of marking. The finite map $X_{\cT}\to \barYp^+/A$ restricts to the prescribed map over $Y=Y'/A$. Any finite descent downstairs, composed with $X'_{\cT}\to X_{\cT}$, factors uniquely through $\barYp^+$ by the same universal property, because on the open it factors through $Y'\to Y$. The factor is invariant and therefore descends to $\barYp^+/A$. This identifies that quotient with $\barY_{\cT}^+$. The height choices of Proposition~\ref{prop:twod} agree on all identified carriers. The formulas of Lemma~\ref{lem:lines} on the finite germs at neat level and their $A$-tensor norms thus give the desired classes on $\barY_{\cT}^+$. Their pullback to $X_{\cT}$ is the specified polarization, so they are ample by finite surjectivity. In cone dimension at most one the ray argument of Corollary~\ref{cor:fixedray} gives matching at neat level automatically.

\emph{Adjacent maps.}
For a point $x'$ over $x\in q_{\cT}(U_I)$ every point of the downstairs fiber lifts to the fiber over $x'$ by the deck action. Make the comparison of prime logarithms along this connected lifted fiber. In dimension one use the integral content of the ray. In higher carrier dimension the projected paths preserve the active original labels by the incidence hypothesis of Corollary~\ref{cor:fixedsurface}. Read the original logarithms before ramification. The residual ambiguity in the neat chart is a translation fixing the carrier pointwise. The scalar extension argument of Proposition~\ref{prop:literal} on these finite germs, followed by averaging as in \eqref{eq:average}, proves descent. For the ray case the content argument also applies to all lifts of a common orbit point, giving the assertion for the finite targets.

Finally, the arguments with finite normalizations, regular Galois actions and the conductor square in Sections~\ref{sec:galois}--\ref{sec:conductor} use no neatness for the indicated algebraic tests. For Theorem~\ref{thm:commonimage} use a common normal neat $\Delta$ and all coset covers. The aligned reduced images at that level coincide $A$-equivariantly, so the finite quotients coincide. The normalization and intersection formulas \eqref{eq:Xi-norm}--\eqref{eq:Tplus-common} then apply downstairs.
\end{proof}

\subsection{Quasi-projectivity and algebraicity of attained adjacent images}\label{subsec:actualim}

To upgrade \eqref{eq:hI-holo} from holomorphic maps into analytic quotients $\Gamma_I\backslash\cM_I^1$ to algebraic morphisms onto quasi-projective varieties—keeping the actual group $\Gamma_I$ even when it has infinite index in the arithmetic centralizer—we first prove an algebraization lemma for infinite-degree coverings requiring no étaleness between lifted images.

\begin{lem}[Algebraic lifting across infinite-degree coverings]\label{lem:ordinarylift}
Let $f_1 : U \to Z$ be a proper morphism surjective onto a reduced quasi-projective complex algebraic variety $Z$, and let $\widetilde{Z} \to Z^\an$ be a topological covering space (possibly of infinite degree). If $f_1^\an$ lifts to $\widetilde{Z}$, then the reduced analytic image $Z' \subset \widetilde{Z}$ of the lift is uniquely a reduced quasi-projective algebraic variety finite over $Z$, and the lifted morphism $U \to Z'$ is algebraic.
\end{lem}

\begin{proof}
Let $U \to S = \Spec_Z(f_{1*}\cO_U) \xrightarrow{s} Z$ be the algebraic Stein factorization. Because $\widetilde{Z} \to Z^\an$ has discrete fibers, the analytic lift factors holomorphically and properly through $S^\an \to \widetilde{Z}$ onto a reduced analytic image $Z'$ finite over $Z^\an$. Inside $S \times_Z S$, the equivalence relation of landing on the same sheet of $\widetilde{Z}$ is analytically clopen (being the preimage of the clopen diagonal of $\widetilde{Z} \times_{Z^\an} \widetilde{Z}$), hence Zariski clopen.

Working étale-locally around $z \in Z$ with $\cA = s_*\cO_S$, lift the idempotents of the finite fiber algebra over the strict henselization at $z$ to split $S$ over an étale neighborhood into clopen pieces indexed by the points of $s^{-1}(z)$, and group together pieces sharing the same lifted point in $Z'$ over $z$ into sub-summands with finite $\cO_Z$-algebras $\cA_j$ ($\cA = \prod_j \cA_j$). Shrinking the étale neighborhood so the clopen sheet relation consists purely of the diagonal products within each $\cA_j$-group, form the coherent $\cO_Z$-subalgebra
\begin{equation}\label{eq:branches}
\cC = \prod_j \im(\cO_Z \longrightarrow \cA_j) \;\subset\; \prod_j \cA_j = \cA.
\end{equation}
Over any small analytic ball trivializing $\widetilde{Z} \to Z^\an$, each $\cA_j$-group maps into a single sheet where its reduced image (including branch tangencies) is cut out by the radical ideal $\ker(\cO_Z \to \cA_j)$, so $\cC^\an$ coincides with the direct image of $\cO_{Z'}$ inside $\cA^\an$. By faithful flatness on analytic stalks, the étale-local subalgebras \eqref{eq:branches} descend to a coherent $\cO_Z$-subalgebra of $s_*\cO_S$ whose relative spectrum $\Spec_Z \cC$ algebraizes $Z'$ and $U \to S \to Z'$.
\end{proof}

\begin{prop}\label{prop:actualim}
With their reduced induced structures inside $\Gamma_I\backslash\cM_I^1$ and $\Gamma_I\backslash\cD_I$, the attained adjacent and graded images
\[
Z_{I,1} = \Theta_I(U_I), \qquad Z_{I,0} = \Phi_I(U_I)
\]
are quasi-projective algebraic varieties with $Z_{I,1} \to Z_{I,0}$ projective, and $\Theta_I, \Phi_I$, the descended maps $h_I : Y_I(v)_\red \to Z_{I,1}$ of \eqref{eq:hI-holo}, and all unchanged-weight incidence comparisons are algebraic morphisms.
\end{prop}

\begin{proof}
Form the direct sum of two-step subquotients over the finite weight range,
\begin{equation}\label{eq:EI-vmhs}
\EE_I = \bigoplus_k W_{I,k} / W_{I,k-2},
\end{equation}
equipped with saturated integral lattices. The distinguished meridians and all unchanged-weight contact logarithms lower $W_I$ by two, so their exponentials act trivially on these intervals. The untwisted flags therefore give a Griffiths-transverse integral mixed variation over $U_I$. Use the primitive decomposition for a fixed rational $N\in\sigma_I^\circ$, preserved by $\Gamma_I$, to polarize the graded pieces after integral scaling. For the zero cone use the original pure polarization.

For admissibility use the disk criterion of \cite[\S2.1]{BBTm}. A disk in $D_I$ with punctured disk in $U_I$ is generically in some $D_J^*$ with $W_J=W_I$. At a limit in $D_K^*$ the logarithm on the intervals is induced by $N_c=\sum_{i\in K\setminus J}m_iN_i$ with the positive contact orders $m_i$. Components containing the entire disk act trivially on the intervals. Now $N_c$ lowers $W_K$ by two. On $\Gr_j^{W_J}$ the induced filtration is centered at $j$ and satisfies the monodromy isomorphisms by \cite[Thm.~4.20]{CKS} applied to the two successive blocks. These properties pass to every successive two-step interval of $W_J$ and to their direct sum, giving the relative monodromy filtration. For a zero first block use the ordinary monodromy filtration. The flag calculation in Lemma~\ref{lem:vertical} for $J$ gives locally free graded Hodge quotients across the puncture. This also treats disks contained in deeper unchanged-weight strata.

Let $\cD_{\EE_I}$ be the full mixed period domain of $\EE_I$, $A_0$ its integral group preserving weights and graded polarizations, and $H_1$ the image of $\Gamma_I$ in $A_0$. The map $\cM_I^1\to\cD_{\EE_I}$ is an injective holomorphic immersion. Indeed, if two flags give the same two-step filtrations, identify their Deligne splittings by the identity on the gradeds as in Proposition~\ref{prop:contact}. Functoriality makes this identification commute with the distinguished logs and act trivially on every two-step interval. It therefore lies in $C_{I,\CC}^{-2}$.

For the differential use the opposite cell at the given flag. Its negative-first-degree tangent representatives commute with the $N_i$ by the calculation of Lemma~\ref{lem:vertical}, using $N_iF^p\subset F^{p-1}$ on $\cM_I$. A representative in the kernel induces a negative-first-degree operator stabilizing the flag on each two-step piece, hence the zero operator there. Only drops of at least two remain, which vanish in the tangent space of $\cM_I^1$. The immersion is equivariant. The kernel of the action on the intervals acts trivially on $\cM_I^1$ and injectivity identifies the effective finite stabilizers. Exactness of their invariants gives the corresponding local embedding on quotient germs. For the attained reduced images, properness allows shrinking around the entire fiber, so this identifies the analytic image structures including all branches.

The arithmetic period map of $\EE_I$ is proper. Its graded projection is already proper by \cite[Lem.~B.10]{GGR1} and the argument of \eqref{eq:pureopen}, since $U_I$ is the common trivial-monodromy locus of the graded variations on $D_I$. Choose a normal neat finite-index subgroup $A'\triangleleft A_0$ and put $H'=H_1\cap A'$. Then $[H_1:H']\le [A_0:A']$ even when $[A_0:H_1]$ is infinite. Take the finite étale cover $\widetilde U_I\to U_I$ of $H'$-markings within the $H_1$-marking, including all cosets and components. It is algebraic by Riemann existence. The proper map to $A'\backslash\cD_{\EE_I}$ has quasi-projective algebraic image and is algebraic there by \cite[Thm.~4.4]{BBKT} and \cite[Thm.~1.1]{BBTm}.

This map lifts to $H'\backslash\cD_{\EE_I}$, a covering of $A'\backslash\cD_{\EE_I}$ since $A'$ acts freely and properly discontinuously. Restrict the covering to the arithmetic image and apply Lemma~\ref{lem:ordinarylift}. The attained image at level $H'$ is quasi-projective with algebraic period map. The analytic action of $H_1/H'$ is algebraic. Its graphs are constructible images of the period map on $\widetilde U_I$ paired with its deck translates, hence algebraic by the graph argument of Section~\ref{subsec:closing}. The finite quotient recovers exactly $Z_{I,1}$ by exactness of invariants. The same proof applies to $Z_{I,0}$ and, with \cite[Thm.~1.1]{BBT} at arithmetic level, to the pure image $\Phi(V)$ in the actual monodromy quotient.

The graphs of $h_I$ and the unchanged-weight comparisons are likewise constructible from the algebraic maps on $U_I$ and $U_J$. Their analytifications are graphs of holomorphic maps by Proposition~\ref{prop:literal}, so the same graph argument applies. Properness of $\Phi_I$ and surjectivity of $\Theta_I$ onto its image give properness of $Z_{I,1}\to Z_{I,0}$. It is projective because its source is quasi-projective. This completes Theorem~\ref{thm:C}(ii).
\end{proof}

\subsection{Comparing the two Stein factorizations on a proper domain}\label{subsec:twosteins-proper}

Write $U\xrightarrow{a}\widehat Y_U\xrightarrow{\mu}Y_U$ for the Stein factorization of a proper restriction of $v$ onto its reduced image. Let $\theta$ be the Stein map of a proper period map $\Theta$ on $U$. If $\Theta=h\mu a$, then $\theta$ factors through $a$ by the Stein sheaf identity. For the resulting map on $\widehat Y_U$ to descend to $Y_U$, it must be constant on the finite fibers of $\mu$, and all its pulled-back target germs must lie in $\cO_{Y_U}\subset\mu_*\cO_{\widehat Y_U}$. These tests suffice by quotient topology and local embeddings of the target. The normalization of the cusp $\CC\{t^2,t^3\}$ shows why the local-ring test is necessary. The numerical criterion below concerns factorization through $a$.

\begin{cor}[Proper-fiber nefness criterion]\label{cor:criterion}
Let $F$ be a reduced projective variety equipped with a proper morphism $v : F \to Z$ to a projective variety with ample bundle $H_Z$ and a morphism $\theta : F \to P'$ to a projective variety with ample bundle $T'$. The following are equivalent:
\begin{enumerate}[\upshape(i)]
\item $\theta$ factors through the Stein factorization of $v$;
\item every integral curve $C \subset F$ satisfying $v^*H_Z \cdot C = 0$ satisfies $\theta^*T' \cdot C = 0$;
\item $a_0 v^*H_Z - \theta^*T'$ is nef on $F$ for some integer $a_0 > 0$.
\end{enumerate}
In particular, on any connected component $F$ of a fiber of $\Phi_I$ in Theorem~\ref{thm:C} with Stein adjacent map $\theta_F : F \to P'_F$ and ample bundle $T_F$ on $P'_F$, there exists $r_F > 0$ (uniform across all fibers when $T_F$ is pulled back from a fixed ample bundle on $Z_{I,1}$) such that
\begin{equation}\label{eq:fiber-nef}
-r_F E|_F - \theta_F^* T_F \quad \text{is nef on } F.
\end{equation}
\end{cor}

\begin{proof}
Condition (iii) implies (ii) by nonnegativity. Under (ii) each irreducible component of a $v$-fiber has point image under $\theta$, by joining general points by curves. Thus $\theta$ is constant on every connected component. The Stein sheaf identity and proper quotient topology give holomorphic descent, algebraic by GAGA. Under (i) the pullback of $H_Z$ to the Stein image is ample by finiteness, so a sufficiently large multiple minus the pullback of $T'$ is ample there. Pull back to $F$ to obtain (iii).

Take $F$ with its reduced structure. Its adjacent Stein target is projective since it is finite over a complete subvariety of $Z_{I,1}$. Proposition~\ref{prop:literal} gives factorization of the actual adjacent map, hence factorization of $\theta_F$ through the Stein map of $q|_F$. By Lemma~\ref{lem:vertical} and \eqref{eq:levelzero}, $\LB|_F$ is rationally trivial. Thus $q^*H|_F\equiv-rE|_F$ gives \eqref{eq:fiber-nef}. For fixed ample $T_I$ on each $Z_{I,1}$ take their finite pullbacks for $T_F$. Choose $a_I$ so that $a_IH|_{q(U_I)}-h_I^*T_I$ is generated by global sections, and pull back to the complete fibers. Taking the maximum of $r a_I$ over finitely many strata gives the asserted uniform bound. This argument does not give uniformity for independently rescaled polarizations.
\end{proof}

\section{A fixed threefold can lose the marked adjacent map}\label{sec:folding}

We now show that in Corollary~\ref{cor:fixedsurface}, base dimension two cannot be weakened to cone dimension two, isolating the necessity of individual prime-ray matching in Proposition~\ref{prop:match}.

\begin{thm}\label{thm:folding}
There exists a smooth quasi-projective threefold $B$ carrying a polarized $\ZZ$-VHS of weight one with neat monodromy $\Gamma$, a smooth projective SNC compactification $\overline{B}$, and a prescribed matching CMCX $\cT$ such that:
\begin{enumerate}[\upshape(i)]
\item every local monodromy cone has dimension at most two, $M^+ = Y$ is smooth, and $X_{\cT}$, $\barY_{\cT}^+$, and $\barY_{\cT}$ all exist and are projective;
\item for a smooth boundary prime $E_0 \subset \overline{B}$, two points of $U_{\{E_0\}}$ lying inside a single connected limiting fiber of $q_{\cT}$ take distinct values under $\Theta_{\{E_0\}}$, so $\Theta_{\{E_0\}}$ fails even set-theoretically to descend to $q_{\cT}(U_{\{E_0\}})$;
\item this failure persists on strict transforms under every further smooth logarithmic modification keeping the same carrier assignment, whereas a single simultaneous barycentric refinement of $\cT$ repairs literal descent of all adjacent maps on $X$, $\barY^+$, and $\barY$.
\end{enumerate}
\end{thm}

\subsection{A free order-seven level action in genus three}\label{subsec:level7}

In genus three, isolate a rank-two symplectic block ordered by a primitive isotropic plane $L$ followed by $L^\vee$ (extending by the identity on the third symplectic pair), and set
\[
A = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}, \qquad S_0 = \begin{pmatrix} 0 & 0 \\ 0 & 1 \end{pmatrix}, \qquad g = \begin{pmatrix} A & A S_0 \\ 0 & A^{-t} \end{pmatrix}.
\]
Writing $N_U$ for the nilpotent logarithm with upper-right $2 \times 2$ symmetric block $U$ and zeroes elsewhere, $\Ad g(N_U) = N_{A U A^t}$. Define the two positive-definite rank-two rays
\begin{equation}\label{eq:QRcone}
Q = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}, \qquad R = A Q A^t = \begin{pmatrix} 2 & 1 \\ 1 & 1 \end{pmatrix}, \qquad \tau = \langle N_Q, N_R\rangle,
\end{equation}
which share the weight filtration $W_0 = L$, $W_1 = L^\perp$.

Let $\Gamma_7 = \ker(\Sp_6(\ZZ) \to \Sp_6(\ZZ/7))$ and let $\Gamma_* \le \Sp_6(\ZZ)$ be the preimage of $\langle g \bmod 7\rangle$, with cyclic quotient $G_* = \Gamma_* / \Gamma_7$ of order $7$: in the $4 \times 4$ block, $D = g - I_4$ satisfies $D^4 = 0$ and $(D^3)_{13} = -1$, so $g$ has order $7$ modulo $7$, and for $1 \le m \le 6$ we have $(g^m - I_4)^2 \not\equiv 0 \pmod 7$ (excluding all Siegel cusp translations, whose difference from $I_6$ squares to zero). Moreover, $\Gamma_*$ is neat: for every $\gamma \in \Gamma_*$, $(\gamma - I_6)^4 \equiv 0 \pmod 7$ forces every eigenvalue $\lambda \in \overline{\QQ}_7$ to satisfy $v_7(\lambda - 1) \ge 1/4$ (with $v_7(7) = 1$), whereas any nontrivial $7$-power root of unity satisfies $v_7(\zeta - 1) \le 1/6$. Consequently, $G_*$ acts freely on any smooth $\Gamma_*$-compatible toroidal compactification of $\cA_3(7)$ (any fixed point would force a nontrivial coset element to stabilize a marked cone and orbit, hence lie in a cone-translation subgroup by Lemma~\ref{lem:germ}, impossible since $(g^m - I_4)^2 \not\equiv 0 \pmod 7$).

\subsection{Placing the two rays adjacent on a smooth projective quotient}\label{subsec:adjacent-rays}

Start from the projective genus-three perfect-cone (first Voronoi) fan \cite[p.~4]{AB}, whose maximal cones are $\GL_3(\ZZ)$-translates of the basic six-ray cone generated by $x_i^2$ and $(x_i - x_j)^2$ ($1 \le i < j \le 3$), and whose rank-two three-cones have bases $a_1 = e_1^2, a_2 = e_2^2, a_3 = (e_1 + e_2)^2$ ($e^2 = e e^t$) \cite[pp.~17--18]{HT}. First star-subdivide all interior-rank-three cones in decreasing dimension at sums of primitive generators, and subdivide each rank-two three-cone $\langle a_1, a_2, a_3\rangle$ into the six unimodular subcones
\[
\langle a_i,\, a_i + a_j,\, a_i + a_k\rangle, \qquad \langle w,\, a_i + a_j,\, a_i + a_k\rangle \qquad (w = a_1 + a_2 + a_3,\; \{i,j,k\} = \{1,2,3\}),
\]
which is projective via heights $(0, 4, 7)$ on $(a_i, a_i + a_j, w)$ (supported at $i = 1$ by linear forms $(0,4,4)$ and $(1,3,3)$, strictly majorizing unused rays) and contains $\tau = \langle N_Q, N_R\rangle$ of \eqref{eq:QRcone} as the edge $\langle a_1 + a_2, a_1 + a_3\rangle$ when $a_1 = e_1^2$. Finally, retain every ray together with the entire $\Gamma_*$-orbit of $\tau$, and star-subdivide all remaining cones of dimension $\ge 2$ in decreasing dimension at sums of primitive generators. Because level-seven translation generators divided by $7$ remain linearly independent modulo $7$ in each basic cone, this constructs a smooth projective SNC variety $Z'$ at level seven with a free $G_*$-action and smooth projective étale quotient $Z' \to Z = Z'/G_*$. On $Z'$, the seven boundary divisors $D'_i$ ($i \in \ZZ/7$) corresponding to $\Ad g^i(N_Q)$ carry distinct mod-$7$ symmetric blocks $\begin{psmallmatrix}1+i^2 & i \\ i & 1\end{psmallmatrix}$, meet only for cyclic neighbors $(i, i+1)$ along translates of $\tau$, and descend to a single irreducible self-intersecting normal-crossings divisor on $Z$.

\subsection{Cutting a surface with generic adjacent extension at a node}\label{subsec:node-surface}

Let $S \subset Z$ be a smooth projective surface cut out as a very general complete intersection of four very ample divisors on $Z$ (transverse to all boundary strata and avoiding strata of codimension $\ge 3$), with connected étale $G_*$-preimage $S' \subset Z'$. By Bertini's theorem, the seven curves $D'_i|_{S'}$ are smooth and irreducible, descending on $S$ to an irreducible curve $D$ with at least one ordinary node. Near a node over the rank-two cusp $\tau$, writing the Siegel period matrix as $\begin{psmallmatrix}\omega & z \\ z^t & \tau_e\end{psmallmatrix}$ ($\tau_e \in \HH_1$, $z \in \CC^2$), the extension of the elliptic graded piece $\tau_e$ by $L$ records $z \pmod{\ZZ^2 + \tau_e\ZZ^2}$; choosing $S$ very general (avoiding countably many proper analytic loci across charts) ensures at a node $P \in D$ that $\tau_e$ is generic and the two entries of $z$ are $\ZZ$-linearly independent modulo $\ZZ + \tau_e\ZZ$, so any graded Hodge isometry ($\pm 1$ on the elliptic factor) acting on $L$ by $B_0 \in \GL_2(\ZZ)$ must satisfy $B_0 z \equiv \pm z \pmod{\ZZ^2 + \tau_e\ZZ^2}$, forcing
\begin{equation}\label{eq:B0sign}
\parbox{0.82\textwidth}{\centering every integral symplectic automorphism preserving $W$ and the adjacent flags at $P$ acts on $L$ by $\pm I_2$.}
\end{equation}

\subsection{Twisting by an $I_7$ elliptic surface and resolving conifolds}\label{subsec:I7twist}

Over a neighborhood of $s = 0$ in $\AAf^1_s$, consider the relatively minimal regular Weierstrass elliptic surface
\[
y^2 + (1 - c)xy - by = x^3 - bx^2, \qquad c = s(s - 1), \quad b = sc,
\]
which has $c_4(0) = 1$ and $\Delta = s^7(s - 1)^7(s^3 - 8s^2 + 5s + 1)$, hence a Kodaira $I_7$ polygon $\bigcup_{k \in \ZZ/7} L_k$ over $s = 0$. The section $P_1 = (0,0)$ satisfies $2P_1 = (b, bc)$ and $3P_1 = (c, b - c)$, and the line through $P_1, 3P_1$ has slope $s - 1$ with third root $c$ (as $b(b - c) = c^3$), proving $4P_1 = -3P_1$ (exact order $7$). Because $P_1$ specializes to the Weierstrass node at $s = 0$, it meets a nonidentity component of the resolved $I_7$ polygon, so translation by a suitable multiple of $P_1$ defines a fixed-point-free automorphism $r$ rotating the cyclic polygon components by $r(L_k) = L_{k+2}$ ($k \in \ZZ/7$) \cite[\S\S4.3, 7.6, 7.8.1]{SS}.

To choose a rational function $s$ with reduced zero divisor $D$ near every node of $D$, multiply the canonical section of $\cO_S(D)$ by a general section of a sufficiently ample line and divide by a general section of the tensor product. Both general sections avoid the finite set of nodes. Shrink to a Zariski open $U$ containing them on which $s$ is regular with zero divisor $D|_U$. Exclude the other singular values of the elliptic surface and the other toroidal boundary curves, which miss the nodes by the choice of $S$. Pull the elliptic surface back to $U'=S'\times_S U$ via $s$ and divide by the free diagonal $\ZZ/7$-action generated by $(g,r)$. Over $s=0$ the irreducible boundary components are indexed by
\begin{equation}\label{eq:Elabels}
(D'_i, L_k) \longmapsto E_{k - 2i} \qquad (k, i \in \ZZ/7).
\end{equation}
Over a node $s = uv$ of $D$ and a polygon vertex $xy = s$ of $\bigcup L_k$, the total space has the conifold equation
\begin{equation}\label{eq:conifold}
xy = uv
\end{equation}
incident to four distinct global primes $E_a, E_{a+1}, E_{a-2}, E_{a-1}$ ($a = k - 2i$). Blowing up the global prime ideals $E_0, \dots, E_6$ successively (strict transforms) performs a small projective resolution at every conifold \eqref{eq:conifold} (inserting a $\PP^1$ with no new divisor and rendering the boundary SNC with disjoint-variable monomial pullbacks of $u, v$). Compactifying relatively over $S$ and resolving away from $U$ gives a smooth projective SNC model $p_S:\overline B\to S$. Set
\[
 S^0=S\cap(\Gamma_*\backslash\HH_3),\qquad B=p_S^{-1}(U\setminus D).
\]
On $B$ take the pullback of the weight-one Siegel variation on $S^0$.

\subsection{Verification of Theorem~\ref{thm:folding} and the surface hyperplane cut}\label{subsec:folding-proof}

The smooth proper family over $U\setminus D$ has connected fibers. The inclusion $U\setminus D\hookrightarrow S^0$ induces a surjection on fundamental groups, so $\pi_1(B)\twoheadrightarrow\pi_1(S^0)$. Thus the actual monodromy $\Gamma\le\Gamma_*$ is the image of the latter group. The lift of $S^0$ to $\Gamma\backslash\HH_3$ is a closed embedding since its composite with the covering to $\Gamma_*\backslash\HH_3$ is one. Stein factorization gives connected fibers of $p_S$ because its generic fiber is geometrically connected and $S$ is normal. Boundary equations pull back to monomials times units, and no positive sum of nonzero cusp logs can vanish. It follows that $V=p_S^{-1}(S^0)$ and $Y=M^+=S^0$.

Collecting all source meridian rays landing in each ambient Siegel two-cone (and their $\Gamma_*$-transports) adds no interior ray to $\tau$ (whose surface occurrences are all nodes of $D$ treated over $U$), yielding, by pullback to the CMCs, a matching CMCX $\cT$ of cone dimension $\le 2$ whose compatible modification leaves the fiber over $P$ untouched; Theorem~\ref{thm:D} and Proposition~\ref{prop:rawcharts} give projective $X_{\cT}, \barY_{\cT}^+, \barY_{\cT}$, proving (i).

Over the lift of $P$ with branches $D'_0$ ($u = 0$) and $D'_1$ ($v = 0$), the entire connected curve fiber has constant carrier $\tau$ and one $\exp(\CC\tau)$-orbit, so $q_{\cT}$ contracts it to a single point $x_0 \in X_{\cT}$ by \eqref{eq:rule}. Yet by \eqref{eq:Elabels}, the labels along the smooth locus of the seven polygon components are:
\[
\begin{array}{c|ccccccc}
\toprule
 & L_0 & L_1 & L_2 & L_3 & L_4 & L_5 & L_6 \\
\midrule
u = 0 \;(i=0) & \mathbf{E_0} & E_1 & E_2 & E_3 & E_4 & E_5 & E_6 \\
v = 0 \;(i=1) & E_5 & E_6 & \mathbf{E_0} & E_1 & E_2 & E_3 & E_4 \\
\bottomrule
\end{array}
\]
Thus $E_0$ meets this single contracted fiber at two smooth polygon points—one on $L_0$ ($u = 0$) with distinguished logarithm $7N_Q$, and one on $L_2$ ($v = 0$) with distinguished logarithm $7N_R$—both belonging to $U_{\{E_0\}}$ (as $W(N_Q) = W(N_R) = W(\tau)$) and sharing identical central adjacent flags. Were their values under $\Theta_{\{E_0\}}$ equal in $\Gamma_{\{E_0\}}\backslash\cM_{\{E_0\}}^1$, transporting between the global $E_0$-marking and the local $P$-marking would produce an integral symplectic automorphism preserving $W$ and the adjacent flags at $P$ while conjugating $N_Q$ to $N_R$, contradicting \eqref{eq:B0sign} (since $(\pm I_2)Q(\pm I_2)^t = Q \neq R$). This proves (ii).

On any further smooth toroidal refinement with the same assignment take lifts of the two points to the strict transform of $E_0$, which maps properly and surjectively to $E_0$. The extra logs are nonnegative combinations of the two positive definite directions, and the strict transform retains its own log. The lifts remain in its unchanged-weight domain with the same distinct adjacent values. The connected quotient is unchanged. To repair the failure, barycentrically subdivide the local fans $\Sigma_{\cT}(I)$ simultaneously, taking primitive centers as in \eqref{eq:color}. The ray through $N_Q+N_R$ separates the two endpoints of $\tau$. The coordinates agree under identifications and are injective on each new cell, so the prime comparison of Proposition~\ref{prop:match} and the scalar extension of Proposition~\ref{prop:literal} apply to all strata. Proposition~\ref{prop:twod} supplies the heights. This proves (iii).

\begin{cor}\label{cor:cut}
Cutting $\overline{B}$ by a very general ample hyperplane $H$ produces a smooth projective SNC surface carrying a matching complex with smooth pure image $Y = S^0$ and projective targets $X, \barY^+, \barY$ such that $\Theta_I$ descends on the connected surface $X$, yet fails to descend on every Hausdorff compactification of $Y$ (including $\barY^+$ and $\barY$) receiving $H$ continuously over $Y$.
\end{cor}

\begin{proof}
By Bertini's theorem, a very general hyperplane section $H \subset \overline{B}$ in a high projective embedding is smooth, cuts all SNC strata transversely avoiding triple points, makes $H \cap E_0$ smooth and irreducible, and meets $L_0$ ($u=0$) and $L_2$ ($v=0$) transversely at two points where $H \to S$ is a local biholomorphism. In particular $H\to S$ is dominant and generically finite. Restricting to a dense open where $H\cap B$ is finite étale over its image shows that the image of $\pi_1(H\cap B)$ in $\pi_1(S^0)$ has finite index.

There are countably many connected finite étale covers of $S^0$ since its fundamental group is finitely generated. Each remains connected over $B$ by the surjectivity just proved. Normalize $\overline B$ in the resulting function field. Its pulled-back hyperplane system is base point free with three-dimensional image. Bertini irreducibility gives a connected pullback over $H\cap B$ for very general $H$, simultaneously for all the covers. A proper finite-index image would give a connected cover of degree greater than one admitting a section after pullback, contradicting connectedness. Hence $\pi_1(H\cap B)\twoheadrightarrow\pi_1(S^0)$. The actual group is unchanged, and proper surjectivity of $H\to S$ gives the same filled image $Y=S^0$.

On $H$, Corollary~\ref{cor:fixedsurface} guarantees that $\Theta_I$ descends to the connected completion $X$ (where the two points over $P$ lie on separate sheets). However, lifting a punctured disk in $S^0$ approaching $P$ to both local branches of $H \to S$ produces identical pure periods in $Y = S^0$, forcing every continuous extension from $H$ to a Hausdorff compactification of $Y$ to identify the two points—at which $H \cap E_0$ still carries logs $7N_Q$ and $7N_R$, violating \eqref{eq:B0sign}.
\end{proof}

\part{Comparison with Baily--Borel and extension tests}\label{part:IV}

\section{Boundary orders and the Baily--Borel rings}\label{sec:rings}

For Theorem~\ref{thm:C} write $\barY=\barY_{\cT}$, $\barY^+=\barY_{\cT}^+$, $X^\circ=M^+$ and $j_Y:Y\hookrightarrow \barY$. Write $L_{\barY^+},D_{\barY^+}$ for the pullbacks of $L_{\barY},D_{\barY}$ to $\barY^+$. We first describe the ring of $\barY^+$ over $Y^\BB$. Proposition~\ref{prop:ringprop} also applies to a prescribed complex with projective $X$ and a successful height test when the heights agree on the carriers identified in the maximal descent with period charts. In that case use the lines on $\barY^+$ directly, as in Lemma~\ref{lem:lines} and Section~\ref{subsec:nonneat-prescribed}. At neat level \eqref{eq:P0} suffices for those charts. This first comparison does not require an exact orbit image.

In the notation of \cite[Def.~5.1]{BFMT}, $L_Y^{(n)}$ is the descended $n$th Griffiths power for $k_\Gamma\mid n$. We write $L_Y$ for the rational class, so $nL_Y$ denotes $L_Y^{(n)}$ for these $n$. The moderate-growth ring is
\[
 B_Y=\bigoplus_{k_\Gamma\mid n,\ n\ge0}
        H^0_{\mathrm{mg}}(Y,L_Y^{(n)}),\qquad Y^\BB=\Proj B_Y.
\]
We compare rings after passage to common Veronese subrings.

\begin{prop}\label{prop:ringprop}
For $d$ as in Theorem~\ref{thm:C}, choose $r>0$ sufficiently divisible, with $k_\Gamma\mid rd$. Set $B_+ = r(dL_{\barY^+} - D_{\barY^+})$ on $\barY^+$. Defining in each degree $m \ge 0$
\begin{equation}\label{eq:RhY}
R_h(Y)_m = \Big\{s \in H^0(Y, L_Y^{(mrd)}) \;:\; \Phi^*s \text{ extends to a section of } mr(d\LB - E) \text{ on } \overline{B}\Big\}
\end{equation}
where $\Phi:V\to Y$ is the pure period map, we have
\[
R_h(Y) = \bigoplus_{m \ge 0} H^0(\barY^+, mB_+), \qquad \barY^+ = \Proj R_h(Y).
\]
In particular, $R_h(Y)$ is a finitely generated graded subring of the full section ring on $\overline{B}$ over which the full ring is a finite module, and $\barY^+$ admits a canonical morphism $\barY^+ \to Y^\BB$ extending $\mathrm{id}_Y$.
\end{prop}

\begin{proof}
Let $j_+:Y\hookrightarrow \barY^+$ denote the open immersion. Use the defining intersection on $\barY^+$ itself, inside $(j_+)_* f_*\cO_{M^+}$,
\[
           \cO_{\barY^+}=(j_+)_*\cO_Y\cap(\pi_+)_*\cO_X .
\]
This is \eqref{eq:analytic-intersect}, or equivalently the algebraic intersection of Proposition~\ref{prop:maximal} for the maximal descent. Tensor it by the line bundle $mB_+$ and use the projection formula. Here $r$ is also divisible by the norm exponent in Section~\ref{subsec:remove-neat} when necessary, so the open identification uses the prescribed Hodge line. It follows that sections of $mB_+$ are exactly the sections of
\[
 H^0(X,mr(dL_X-D_X))=
 H^0(\overline B,mr(d\LB-E))
\]
whose restrictions to $M^+$ pull back from $Y$. We used $q_*\cO_{\overline B}=\cO_X$. The open equality can be tested on $V$ by surjectivity onto the reduced space $M^+$. This gives \eqref{eq:RhY}. Ampleness of $B_+$ and coherence of the finite direct image $(\pi_+)_*\cO_X$ give finite generation, the asserted $\Proj$ and finiteness of the full ring as a module.

Choose a sufficiently divisible $r_0$ with $k_\Gamma\mid r_0$. Repeating the intersection with $m r_0 L_{\barY^+}$ alone (zero boundary orders) produces all sections of powers of $L_Y$ on $Y$ whose pullbacks extend across $\overline{B}$ in the canonical Schmid extension—precisely the moderate-growth sections of $B_Y$ in degrees $mr_0$ defining $Y^\BB$ \cite[Def.~5.1 and Thm.~5.2]{BFMT}. Since that linear system pulls back on $\overline{B}$ to the base-point-free system from $Y^\BB$ and $\overline{B} \twoheadrightarrow \barY^+$ is surjective, a sufficiently divisible multiple is base-point-free on $\barY^+$, defining $\barY^+ \to Y^\BB$ extending $\mathrm{id}_Y$ and completing Theorem~\ref{thm:C}(iii).
\end{proof}

For the intermediate constructions below assume the exact orbit target $\barY$ exists with the descending polarization, as in Theorem~\ref{thm:C}. Statements involving the adjacent maps use the hypotheses of Proposition~\ref{prop:literal}.

\begin{prop}[Intermediate pure quotients]\label{prop:intermediate}
Given any intermediate factorization $M^+ \to N \xrightarrow{k} Y$ into finite surjections with $N$ reduced, the coherent $\cO_{\barY}$-algebra $\cR_N = (j_Y)_*k_*\cO_N \cap \pi_*\cO_X$ defines a projective compactification $\barY(N) = \Spec_{\barY} \cR_N$ of $N$ sitting in finite surjections $X \to \barY(N) \to \barY$, realized as $\Proj R_h(N)$ (testing extension along $V \to N$ in \eqref{eq:RhY}), maximal among finite intermediate algebras over $\barY$ inside $\pi_*\cO_X$ restricting to $N$ over $Y$, retaining all adjacent factorizations \eqref{eq:hI-holo}, and admitting a canonical morphism $\barY(N) \to N^\BB$ extending $\mathrm{id}_N$. In particular, $\barY(Y) = \barY^+$ and $\barY(M^+) = X$.
\end{prop}

\begin{proof}
Coherence and maximality follow as in Proposition~\ref{prop:maximal}. The pullback of $dL_{\barY}-D_{\barY}$ is ample, and the tensor argument of Proposition~\ref{prop:ringprop} identifies $\barY(N)=\Proj R_h(N)$. The period map on $N$ is quasi-finite and Griffiths transverse. For the extension test the composite $V\to N\to\Gamma\backslash\perdom$ is locally liftable. Applying \cite[Thm.~5.2(4)]{BFMT} to this test and using the uncorrected moderate-growth sections gives $\barY(N)\to N^\BB$. The adjacent maps on $\barY(N)$ follow by composition with $\barY(N)\to \barY$, since \eqref{eq:YI-open} and the equality of the restrictions on $U_I$ persist under the intermediate factorization.
\end{proof}

\subsection{Zero boundary orders and Calabi--Yau Hodge contractions}\label{subsec:zero-orders}

\begin{cor}\label{cor:steintobb}
For the period maps induced by $f:M^+\to Y$, we have $M_0 \simeq (M^+)^\BB$, and under the hypotheses of Proposition~\ref{prop:openquot} also $M_0 \simeq M^\BB$.
\end{cor}

\begin{proof}
For $M^+$ the zero-order calculation identifies moderate-growth sections with the full ring of divisible Griffiths powers on $\overline B$, whose $\Proj$ is $M_0$ by \eqref{eq:levelzero}. For $M$ use $\eta:M\hookrightarrow M^+$ and the test $B\to M$ of \cite[Def.~5.1]{BFMT}. A moderate section pulls back to $B$ and extends to $\overline B$ as a section of a power of $p^*H_0$. The projection formula and $p_*\cO_{\overline B}=\cO_{M_0}$ descend it uniquely to $M_0$. Restriction recovers the given section by surjectivity of $B\to M$. Conversely every section on $M_0$ passes this extension test. This identifies the rings after common Veronese regrading, even if $M$ is a proper open subset of $M^+$.
\end{proof}

Notice that the reduced closure $G_N$ of $\Delta(N) \subset \barY \times N^\BB$ (the proper image of $\barY(N)$) sits in finite surjections $X \to \barY(N) \to G_N \to \barY$ and is the minimal intermediate compactification of $N$ over $\barY$ admitting a morphism to $N^\BB$ extending $\mathrm{id}_N$; in particular, $\barY$ itself maps to $Y^\BB$ over $Y$ if and only if $G_Y \xrightarrow{\sim} \barY$ (which fails even bijectively in Example~\ref{ex:node}). Furthermore, whenever $N$ is normal and carries a quasi-finite period map of Calabi--Yau type whose top Hodge line $M_N$ is strictly nef, integrable, and of torsion combinatorial monodromy as in \cite[Thm.~5.3 and Rem.~5.4]{BFMT}, semipositivity of the difference between the Griffiths and top Hodge classes yields the further contraction
\[
\barY(N)\longrightarrow N^\BB=\Proj B_N\longrightarrow N^\BBH=\Proj C_N.
\]
Here $C_N$ denotes the moderate-growth ring for the divisible Hodge powers $M_N^{(n)}$ of \cite[Thm.~5.3]{BFMT}.

\subsection{The four section rings}\label{subsec:fourrings}

Passing to common divisible powers throughout, the four projective targets form a $2 \times 2$ grid classified by the open locus on which sections are defined (rows) and the boundary vanishing orders required upon pullback to $\overline{B}$ (columns), even when $Y$ is nonnormal:

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Sections defined on & Zero boundary orders & Boundary orders prescribed by $E$ \\
\midrule
The Stein open $M^+$ & $M_0 = (M^+)^\BB$ & $X_{\cT}$ \\
The period image $Y$ & $Y^\BB$ & $\barY_{\cT}^+$ \\
\bottomrule
\end{tabular}
\end{center}

Quotienting $\barY_{\cT}^+$ further by the attained-orbit equivalence $E_\orb$ produces $\barY_{\cT}$. While Example~\ref{ex:node} isolated the second finite arrow $\barY_{\cT}^+ \to \barY_{\cT}$, the following curve example isolates $\pi_+ : X_{\cT} \to \barY_{\cT}^+$.

\begin{ex}[Necessity of descending sections to $Y$]\label{ex:double}
Pulling the level-three elliptic variation on $Y(3) \subset X(3) \simeq \PP^1$ back along a double cover $C \to X(3)$ branched at two interior points ($B = C \times_{X(3)} Y(3)$) preserves full monodromy $\Gamma(3)$ as in Section~\ref{subsec:twosheet}, giving $Y = Y(3)$ and $M^+ = B$. Taking $E = 0$ suffices here, yet the full section ring on $\overline{B} = C$ produces the degree-one connected contraction $X_{\cT} = C$, whereas restricting to sections descending to $Y$ in \eqref{eq:RhY} recovers $\barY_{\cT}^+ = \barY_{\cT} = X(3)$.
\end{ex}

\section{Extension to a fixed target}\label{sec:extension}

Keep a projective target $\barY = \barY_{\cT}$ (together with $\barY^+ = \barY_{\cT}^+$ and $\barY(N)$) from Theorem~\ref{thm:C} and the group $\Gamma$ fixed. By a \emph{test} we mean a period map into $Y$ from the complement of an SNC divisor, arising from a polarized variation in $\perdom$ with markings modulo $\Gamma$ and unipotent meridians in $\Gamma$ (not required to dominate $Y$ or generate $\Gamma$). Locally on a polydisk $\DD^{a+b}$ with boundary $w_1 \cdots w_a = 0$, let $B_i=\log T_i$ for the corresponding meridians $T_i$. Write the period lift on a sector as
\begin{equation}\label{eq:testlift}
\exp\!\left(\sum_{i=1}^a \frac{\log w_i}{2\pi\mathrm{i}}\,B_i\right) F(w), \qquad \sigma = \sum_{i=1}^a \RR_{\ge 0} B_i, \qquad B_* = \sum_{i=1}^a B_i,
\end{equation}
where the untwisted flag $F$ is holomorphic at $w=0$.

\subsection{The local cone-and-orbit criterion}\label{subsec:conetest}

For a finite map $\barY(N)\to \barY$, a \emph{given} lift to $N$ on the open extends uniquely as soon as the map to $\barY$ extends. Indeed the values of local generators of the finite algebra satisfy monic equations with holomorphic coefficients. They are locally bounded and extend by normality of the polydisk. The relations hold by density. This applies in particular to $X$ for a given lift to $M^+$. Existence of such a lift is a genuine hypothesis. For instance the identity of $Y(3)$ in Example~\ref{ex:double} has no section to the connected double cover, as is seen on function fields.

To pass to the normal neat level of Section~\ref{sec:level}, replace $w_i$ by $\widetilde w_i^m$ for one sufficiently divisible $m$. The punctured map then lifts to $Y'\subset \barYp$. An extension to $\barY$ lifts on this cover by the preceding finite-map argument. Conversely the composite of an extension to $\barYp$ with $\barYp\to \barY$ is invariant under the power-map deck group by density and descends. All logs are multiplied by $m$, leaving their rays and $F(0)$ unchanged.

\begin{lem}[One-parameter disk extension]\label{lem:testarc}
For a one-variable punctured disk test ($a = 1, b = 0$) with meridian logarithm $B_*$, there exists a $\Gamma$-transported attained pair $(\tau, \cN)$ of $\barY$ satisfying $B_* \in \tau^\circ$ and $F(0) \in \cN$, and the disk test extends holomorphically to the corresponding point of $\barY$.
\end{lem}

\begin{proof}
Working at neat level $\Delta$ (the case $B_* = 0$ being immediate from closedness of $Y'$), $\rho = \RR_{\ge 0} B_*$ has a full translation lattice since it contains $B_*$. This element need not be primitive. The test disk defines a continuous KNU lift $\DD \to H_\rho$ via \eqref{eq:chartlift}. Choosing a sequence $t_n \to 0$ whose images converge in the compact space $\barYp$ to a point with chart cone $\nu$, convergent source lifts in $\overline{B}'$ imply convergence in $H_\nu$ along a subnet; Lemma~\ref{lem:bound} then supplies a $\Delta$-transport under which $\rho^\circ$ meets $\nu^\circ$ (forcing $B_* \in \nu^\circ$) and $\exp(\CC\rho)F(0)$ meets the central $\nu$-orbit (forcing $\exp(\CC\rho)F(0) \subset \cN$). By Proposition~\ref{prop:match}, any two cluster points in $\barYp$ sharing $B_*$ in their relative interiors and $F(0)$ in their orbits coincide modulo $\Delta$, giving continuous—hence by Riemann removable-singularity holomorphic—extension across $0$.
\end{proof}

\begin{prop}[Local polydisk extension]\label{prop:testloc}
The polydisk test \eqref{eq:testlift} extends holomorphically across $w = 0$ to $\barY$ (and, for any open lift to $N$, to $\barY(N)$) if and only if a single $\Gamma$-transported attained pair $(\tau, \cN)$ of $\barY$ satisfies
\begin{equation}\label{eq:extcrit}
\sigma \subset \tau, \qquad B_* \in \tau^\circ, \qquad F(0) \in \cN.
\end{equation}
When \eqref{eq:extcrit} holds, the pullback of $D_{\barY}$ vanishes along $\{w_i = 0\}$ to order $h|_\tau(B_i)$.
\end{prop}

\begin{proof}
Pass to neat level $\Delta$. If the test extends to $y' \in \barYp$ with slice $\cA_\tau \times \cS_\tau$, pulling back toric characters $\chi \in P_\tau$ gives monomials times units with additive orders defining $B'_i \in \fl_\tau(\Delta) \cap \tau$ whose sum lies in $\tau^\circ$ (since nonconstant characters vanish at $o_\tau$) and whose unit logarithms $v(w) \in \CC\tau$ reconstruct the punctured lift $\exp(\sum \frac{\log w_i}{2\pi\mathrm{i}} B'_i + v(w))S(w)$; freeness of $\Delta$ on $\perdom$ matches $B'_i = B_i$ in one $\Delta$-marking and untwisting at $w = 0$ gives $F(0) \in \cN$, proving \eqref{eq:extcrit}.

Conversely, assume \eqref{eq:extcrit}. Centering the opposite-cell slice \eqref{eq:slicepair} for $\tau$ at $F(0)$ defines a holomorphic ambient map $\psi_\tau : \DD^{a+b} \to \cA_\tau \times \cS_\tau$ near $0$; we must verify that $\psi_\tau$ lands inside the reduced target subvariety $\barYp \subset \cA_\tau \times \cS_\tau$. Restricting to the diagonal disk $\{w_1 = \cdots = w_a = t,\; w_{>a} = 0\}$, both the proposed lift and the target lift from Lemma~\ref{lem:testarc} converge continuously in $H_\tau$ to the exact same central pair $(\tau, \cN)$ (since noncentral points of the diagonal disk are pure). Were the two lifts unequal along a sequence $t_n \to 0$ on the punctured diagonal, Lemma~\ref{lem:bound} and Proposition~\ref{prop:match} would yield a $\Delta$-transport stabilizing $(\tau, \cN)$, hence lying in $\Delta_\tau$ by Lemma~\ref{lem:germ}, a contradiction. Thus the two $H_\tau$-lifts coincide at some point $t_0 \neq 0$ on the punctured diagonal, and hence on an entire open ball around $(t_0, \dots, t_0, 0)$ in $(\DD^*)^a \times \DD^b$ because $\Delta_\tau\backslash\perdom \to \Delta\backslash\perdom$ is a covering. By the identity principle, all local defining equations of $\barYp$ vanish on $\psi_\tau(\DD^{a+b})$, giving the holomorphic extension to $\barYp$ (and hence downstairs to $\barY$ and $\barY(N)$, with divisor orders $h|_\tau(B_i)$ from Lemma~\ref{lem:lines}).
\end{proof}

\subsection{Projective source modification and common dominations}\label{subsec:test-mod}

Given a test on a smooth quasi-projective open $S^0 \subset \overline{S}$ with SNC complement, collect for every realized test cone $\sigma=\iota_I(\psigma_I)$ on $\overline{S}$ and every target carrier $\nu$ of $\barY$ all intersections
\begin{equation}\label{eq:test-int}
\sigma \cap \Ad\gamma\,\nu \qquad (\gamma \in \Gamma)
\end{equation}
whose relative interiors meet and admit a common orbit flag—finitely many subcones by \cite[Thm.~2.2 and Rem.~2.5]{DR}. Including partial identity maps on \eqref{eq:test-int} in Lemma~\ref{lem:simultaneous} and applying Section~\ref{sec:divisor} to $\overline{S}$ (leaving $\barY$ untouched) constructs a test CMCX $\cU$ and a compatible smooth projective toroidal modification $\overline{S}_1 \to \overline{S}$ on which every intersection \eqref{eq:test-int} is a subcomplex. At any point of $\overline{S}_1$ over an original cone $\sigma$ with new logarithms $B'_i$, positive sum $B'_* \in \sigma^\circ$, realization $\eta$ of the minimal cell of $\Sigma_{\cU}(I)$ with $B'_*\in\eta$, and untwisted flag $F'_*$ (an orbit flag for $\sigma$), Lemma~\ref{lem:testarc} on the new diagonal disk supplies a target carrier $\tau$ with $B'_* \in \tau^\circ$ and $F'_* \in \cN$; hence $\sigma \cap \tau$ appears in \eqref{eq:test-int}, meets $\eta^\circ$, and therefore contains $\eta \ni B'_i$, verifying \eqref{eq:extcrit} everywhere on $\overline S_1$. The extensions agree on the dense open, so they glue. The finite-map argument in Section~\ref{subsec:conetest} gives the extension to $\barY^+$ and extends any specified open lift to $M^+$ into $X$. GAGA now proves Theorem~\ref{thm:E}(ii).

\begin{ex}[Necessity of modifying the test source]\label{ex:test-blowup}
Unlike $Y^\BB$ \cite[Thm.~5.5]{BFMT}, $\barY$ genuinely requires blowing up the test source in general: on $Y(3)^2 \subset X(3)^2$ with the ray through $N_1+N_2$ in the realization of the local fan $\Sigma_{\cT}(I)$ at a cusp pair, the arc $(t, t)$ has a 1-dimensional target carrier whereas $(t, t^k)$ (for $k \in \ZZ_{>0}$ such that $N_1+kN_2$ avoids the rays of this fan in the same marking) has a 2-dimensional target carrier, separating their limits in $\barY$ and $\barY^+$ and preventing $X(3)^2$ from extending at the corner without blowup.
\end{ex}

Finally, given finitely many Theorem~\ref{thm:C} targets $\barY_i, \barY_i^+$ over fixed $(Y, \Gamma)$ (possibly built from different presentations), picking one presentation and imposing \eqref{eq:test-int} against every $\barY_i$ alongside its own comparisons \eqref{eq:pairtest} produces a Theorem~\ref{thm:C} completion $\barY_*, \barY_*^+$ whose attained pairs $(\eta, \cN_*)$ each satisfy $\eta \subset \tau$, $\eta^\circ \subset \tau^\circ$, $\cN_* \subset \cN$ for a unique pair $(\tau, \cN)$ of $\barY_i$; restricting toric characters $\cA_\eta \to \cA_\tau$ and reslicing to $\cS_\tau$ at a common neat level yields projective birational morphisms
\begin{equation}\label{eq:dominate-Ti}
\barY_* \longrightarrow \barY_i, \qquad \barY_*^+ \longrightarrow \barY_i^+
\end{equation}
extending $\mathrm{id}_Y$ (as integral sections in $\cR_N$ pull back to integral sections), completing Theorem~\ref{thm:E}.

\subsection{Locally liftable maps and intrinsic disk characterization of $R_h(Y)$}\label{subsec:locally-liftable}

\begin{cor}\label{cor:localtest}
Let $\psi : S^0 \to Y$ be a holomorphic map from the complement of an SNC divisor in a smooth projective variety $\overline{S}$ whose composite to $\Gamma\backslash\perdom$ lifts locally to $\perdom$ (with no global monodromy representation prescribed). Then $\psi$ extends to $\barY$ (and to $\barY(N)$ for any open lift to $N$) after a projective logarithmic modification of $\overline{S}$, and on any polydisk Proposition~\ref{prop:testloc} applies after raising the boundary coordinates to a common positive power.
\end{cor}

\begin{proof}
Pulling back along the proper surjection $V \to Y$ and taking local submersive sections on a dominating smooth stratum shows that local $\perdom$-lifts of $\psi$ are horizontal everywhere by analytic continuation. Assuming $S^0$ connected and continuing a lift $F^\dagger$ to the universal cover $\widetilde{S}^0$, the subgroup of pairs $(a, \gamma) \in \pi_1(S^0) \times \Gamma$ satisfying $F^\dagger(az) = \gamma F^\dagger(z)$ surjects onto $\pi_1(S^0)$ with finite point-stabilizer kernel; intersecting with $\pi_1(S^0) \times \Delta$ for neat normal finite-index $\Delta \triangleleft \Gamma$ injects into $\pi_1(S^0)$, defining a representation $\rho : K \to \Delta$ on a normal finite-index subgroup $K \triangleleft \pi_1(S^0)$. Choosing $b > 0$ killing $\pi_1(S^0)/K$, Borel's lemma \cite[Lem.~4.5]{Sch} and neatness make $\rho(a_i^b)$ unipotent for every meridian $a_i$, with rational logarithms $b^{-1}\log\rho(a_i^b)$ transported by $\Gamma$-conjugation. Applying Section~\ref{subsec:test-mod} to these rational cones downstairs and testing in local power charts $w_i = \tilde{w}_i^b$ gives $\Delta$-extensions descending by deck invariance on $S^0$.
\end{proof}

Once the attained pairs of $\barY$ and their order function $h$ are fixed, $R_h(Y)$ admits an intrinsic characterization directly on $Y$: for any locally liftable punctured disk $\psi : \DD^* \to Y$, pass to a neat power cover with one-turn meridian logarithm $B_\psi$, transport $B_\psi \in \tau^\circ$ via Lemma~\ref{lem:testarc}, and set $a(\psi) = h|_\tau(B_\psi)$ ($0$ if $B_\psi = 0$).

\begin{cor}[Intrinsic disk test for $R_h(Y)$]\label{cor:diskring}
A section $s \in H^0(Y, L_Y^{(mrd)})$ belongs to $R_h(Y)_m$ if and only if for every locally liftable punctured disk $\psi : \DD^* \to Y$, the pullback of $s$ to the chosen neat power cover extends in the canonical Schmid extension to vanishing order at least $mr\,a(\psi)$ (and analogously for $\barY(N)$).
\end{cor}

\begin{proof}
Necessity follows by pulling sections of $mB_+$ back along the disk extensions of Lemma~\ref{lem:testarc} and Corollary~\ref{cor:localtest}, using the untwisted determinant and divisor orders of Lemma~\ref{lem:lines} and Proposition~\ref{prop:testloc}. Sufficiency follows by testing disks transverse to the general points of all boundary primes $D_i \subset \overline{B}$ (where power covers scale both vanishing orders by the same factor), checking \eqref{eq:RhY} in codimension one on smooth $\overline{B}$.
\end{proof}

\section{How much information can one discard?}\label{sec:discard}

While $X \to \barY$ discards finite sheet multiplicities of $M^+ \to Y$, one might ask whether a projective completion can go further and identify every unchanged-weight boundary image $v(U_I)$ directly with its adjacent period image $Z_{I,1}$ (up to finite covers). Even on $\cA_2(n)$, properness forbids discarding all higher parameters simultaneously:

\begin{thm}\label{thm:nogo}
Let $B = \cA_2(n)$ ($n \ge 3$) carry the universal weight-one Siegel variation at full principal level $n$.
\begin{enumerate}[\upshape(i)]
\item On the smooth Igusa compactification $\overline{B}_\Ig$, its reduced boundary divisor $D$ satisfies \eqref{eq:proj} with $E = D$: the rational line bundle $d\LB - D$ is ample on $\overline{B}_\Ig$ for $d \gg 0$.
\item For \emph{any} smooth projective SNC compactification $\overline{B}$ of $B$ and any morphism $v : \overline{B} \to Z$ to a projective variety such that $\Theta_I$ is constant along the fibers of $v|_{D_I^*}$ for every stratum $I$, at least one boundary stratum on which $\Theta_K$ is constant has positive-dimensional image under $v$. In particular, $v|_{U_I}$ cannot factor as a finite cover of $Z_{I,1} = \Theta_I(U_I)$ simultaneously on every unchanged-weight domain $U_I$.
\end{enumerate}
\end{thm}

\begin{proof}
Recall \cite[Ch.~III, \S\S5--7]{AMRT}, \cite[\S\S2.1--2.2, Prop.~2.8]{HW} that the boundary components of $\overline{B}_\Ig$ are smooth elliptic modular surfaces over $X(n)$, fibering in smooth elliptic curves $F_\tau$ over $Y(n)$ (rank-one strata, where in period coordinates $\begin{psmallmatrix}\tau & z \\ z & \omega\end{psmallmatrix}$ the graded period $\tau$ is fixed while the adjacent extension $z = n u_0 \in \CC / (n\ZZ + n\tau\ZZ)$ varies injectively) and degenerating over cusps of $X(n)$ to reduced $n$-gons of double lines $P_0$ meeting at triple points (rank-two strata, where limiting weights are $0$ and $2$ of pure types $(0,0)$ and $(1,1)$, so $\Theta_K$ is identically constant). As in Section~\ref{subsec:A2check}, each polygon line $P_0$ has self-intersection $-2$ in both containing boundary surfaces and meets the third at two triple points, yielding
\begin{equation}\label{eq:igusa-deg}
(-D)\cdot P_0 = -(-2 - 2 + 1 + 1) = 2, \qquad (-D)\cdot F_\tau = 2n,
\end{equation}
exhausting all $p$-vertical curves by Lemma~\ref{lem:vertical} and proving (i) with $q = \mathrm{id}$.

For (ii), resolve the graph of $\mathrm{id}_B$ to a smooth SNC variety $\overline{B}_\Ig \xleftarrow{a'_1} R' \xrightarrow{a'_2} \overline{B}$; comparing positive arc contact logarithms in \eqref{eq:untwist} identifies ranks, weight filtrations, and marked adjacent flags between $\overline{B}_\Ig$ and $\overline{B}$ at every point of $R'$. Let $J' \subset R'$ be the strict transform of an Igusa boundary surface over $C' = X(n)$. Because $\Theta_I$ moves on the general elliptic fiber of $J' \to C'$ while $J'$ maps generically into a single stratum of $\overline{B}$, the hypothesis on $v$ forces $v \circ a'_2$ to have positive-dimensional image on general fibers of $J' \to C'$. Thus the proper image $G' = \im(J' \to C' \times Z)$ is a surface dominating $C'$, forcing \emph{every} fiber of $G' \to C'$—including over a cusp of $C'$—to have dimension at least one. Since every point of the cusp fiber of $J'$ maps under $a'_2$ into one of finitely many rank-two strata of $\overline{B}$ (each having constant adjacent period), at least one constant-$\Theta_K$ stratum has positive-dimensional $v$-image.
\end{proof}

\subsection{Characterization of finiteness of $h_I$}\label{subsec:when-finite}

\begin{prop}\label{prop:finiteactual}
For $v : \overline{B} \to X_{\cT}, \barY_{\cT}^+$, or $\barY_{\cT}$ in Theorem~\ref{thm:C} (using the carrier construction), the following are equivalent for a fixed stratum $I$:
\begin{enumerate}[\upshape(i)]
\item the proper morphism $h_I : v(U_I)_\red \to Z_{I,1}$ is finite;
\item the carrier dimension is constant along every connected component of every fiber of $\Theta_I$;
\item no complete integral curve inside a fiber of $\Theta_I$ specializes to a point of strictly larger carrier.
\end{enumerate}
Under these equivalent conditions, $h_I$ is an isomorphism if and only if $h_I$ is injective on points and $\cO_{Z_{I,1}} \to h_{I*}\cO_{v(U_I)_\red}$ is surjective (pointwise injectivity alone sufficing whenever $Z_{I,1}$ is normal).
\end{prop}

\begin{proof}
Under (i), connected components of $\Theta_I$-fibers map to points in $\barY$, fixing their carrier dimension and forbidding strict face inclusions, so (i)~$\Rightarrow$~(ii)~$\Rightarrow$~(iii); conversely, under (iii), Lemma~\ref{lem:rigidity} contracts every curve in every projective fiber of $\Theta_I$ under $u$ (and hence under $v$), proving (i). The isomorphism supplement is standard for finite morphisms of reduced varieties.
\end{proof}

\subsection{Non-descent of the local boundary Stein factorization}\label{subsec:non-stein-descent}

\begin{prop}\label{prop:twoell}
There exists a smooth quasi-projective threefold $B$ with a proper period map and Stein factorization $f : B \to M$ such that on \emph{every} smooth projective SNC compactification $\overline{B}$ of $B$, some boundary domain $U_R$ has the property that for every projective morphism $v : \overline{B} \to Z$ extending $j \circ f$ ($j : M \hookrightarrow Z$ an open immersion), the Stein map of $\Theta_R$ on $U_R$ fails to factor through $v$ (even though the two sheets collapsed by $v$ share identical actual adjacent periods in $Z_{R,1}$).
\end{prop}

\begin{proof}
Take two copies $Y_1, Y_2$ of $X(7)$ (genus $3$ \cite[\S2.1]{HW}), fix a cusp $c \in Y_2$, a rational function $t$ on $Y_2$ with a simple zero at $c$, a rational function $a$ on $Y_1$ with a simple zero at some point, and set $Y_0 = Y_1 \times Y_2$, $H_c = Y_1 \times \{c\}$. On a fixed elliptic curve $A$, choose a line bundle $P$ of degree $\ge 3$ and sections $u_1 \in H^0(A, P)$, $u_2 \in H^0(A, P^{\otimes 2})$ with disjoint reduced zero divisors, and consider the generically defined family in the total space of the pullback of $P$ to $Y_0\times A$
\[
z^2 = a(u_1^2 + t u_2).
\]
Shrink the product of open modular curves so that $a$ is a unit, $t$ is regular and $u_1^2+t u_2$ has reduced zero divisor. The pencil is base point free and has the reduced member $u_2$, so the bad parameter values form a finite set. Over this product the double cover is smooth and proper over the base. Its fibers are connected because they are branched.

Keep the two ordered modular variations. For each factor use an auxiliary map $Y_i\to X(3)$ with poles at every extra point removed from its modular interior, taking infinity cuspidal and requiring $c$ on $Y_2$ to map to an ordinary point. Such functions exist by Riemann--Roch, and unnecessary factors can be omitted. In particular the deletions for the discriminant of the pencil are included. Let $M$ be the product on which all the indicated modular coordinates are interior and $B$ the entire family above $M$. The graph of the base periods is closed in the product of open modular curves by restriction of the graph on the compact curves. The first two coordinates recover $M$. Properness persists in the actual monodromy quotient by projection to that product. Hence $f:B\to M$ is the smooth proper connected Stein map. The meridians are unipotent by pullback.

On every smooth projective SNC completion $\overline B$ the three projections to $Y_1,Y_2,A$ extend. Indeed resolve the rational maps by smooth blowups. The projective spaces in the last exceptional fibers have constant image in a curve of positive genus. Descend and repeat. The resulting proper map to $Y_0\times A$ has Stein space the normalization in the quadratic function field. At the generic point of $H_c\times A$, the radicand has nonsquare unit residue $a u_1^2$ in $\CC(Y_1)(A)$, since $a$ has a simple zero. The normalization has one prime there. A proper birational morphism to a normal target is an isomorphism over the generic point of a divisor, so every such $\overline B$ has a boundary prime $R$ with field $\CC(Y_1)(\sqrt a)(A)$.

The algebraic closure of $\CC(Y_1)$ in $\CC(R)$ is $\CC(Y_1)(\sqrt a)$. Thus over a general $h\in H_c$ the fiber of $R$ has two connected components. All its points belong to $U_R$, since the only nonzero local logs there are multiples of the second cusp log. The second elliptic block has only weights zero and two. The remaining periods depend only on $h$, and changes of marking in the first factor lie in the pointwise centralizer because $M$ is a product and $\pi_1(B)\twoheadrightarrow\pi_1(M)$. Conversely the first modular period recovers $h$. Thus the two components are distinct in $\Stein(\Theta_R)$ and share one actual adjacent period.

Finally $j:M\hookrightarrow Z$ induces a rational map $Y_0\dashrightarrow Z$ regular at the generic point of $H_c$ by properness. Over a neighborhood there $v$ equals its composite with the projection to $Y_0$, by agreement on the dense open. Hence $v$ collapses the entire fiber over general $h$. The argument covers every smooth SNC model and all further refinements.
\end{proof}

\subsection{A boundary derivative obstruction between $Z_{I,1}$ and $Y^\BB$}\label{subsec:missing-deriv}

\begin{prop}\label{prop:derivative}
For a smooth surface $B$ with a proper closed-immersion period map ($B = M^+ = Y$), $h_I : v(U_I)_\red \to Z_{I,1}$ can be finite and bijective yet fail to be an isomorphism on all three completions $X = \barY^+ = \barY$ of Theorem~\ref{thm:C}. In this example, imposing a single linear condition on a very ample linear system on $X$ produces a projective compactification realizing $Z_{I,1}$ isomorphically while preserving \eqref{eq:hI-holo} everywhere, whereas \emph{no} compactification realizing $Z_{I,1}$ isomorphically can admit a morphism to $Y^\BB$ extending $\mathrm{id}_Y$.
\end{prop}

\begin{proof}
On four copies of $X(3) \simeq \PP^1$ with $\infty$ cuspidal—taking $0$ ordinary on the first two (with $1$ cuspidal on the first) and $0$ cuspidal on the last two—embed the open surface $B \subset Y(3)^4$ via
\begin{equation}\label{eq:fourcurves}
(z_1, z_2, z_3, z_4) = \big(t^2,\; t^3,\; w,\; w(t - 1)\big),
\end{equation}
which is a proper closed embedding ($t = 1 + z_4/z_3$, $w = z_3$) lifting to a closed embedding $B = M^+ = Y$ in the actual monodromy quotient, with $X = \barY^+$ and $M_0 = Y^\BB$ (Corollary~\ref{cor:steintobb}). Resolving the graph on $\PP^1_t \times \PP^1_w$ without modifying a neighborhood of $C \times \{0\}$ ($C = \{t : t^2, t^3 \text{ ordinary}\}$, where $\{w = 0\}$ is a smooth ray divisor $D$ untouched by Theorem~\ref{thm:C}), we find $U_D = C$ with logarithm $N_3 + N_4$ (weights $0, 2$ and no adjacent variation on the last two factors), while the first two factors inject $C \to Z_{D,1}$ onto the cusp germ $\CC\{t^2, t^3\}$ at $P = (0,0)$.

On $\barY$ (and hence $X = \barY^+$), however, the slice coordinate $\log(\xi_4 / \xi_3)$ ($\xi_i = c_i z_i + O(z_i^2)$) restricts along $C$ up to an additive constant to $\log(t - 1)$, whose derivative at $t = 0$ is $-1 \neq 0$; thus $C$ embeds smoothly into $X, \barY^+, \barY$, making $h_D$ the finite bijective normalization of the cusp $\CC\{t^2, t^3\}$. Because the graded period $(t^2, t^3)$ moves along $D$, $p : \overline{B} \to M_0 = Y^\BB$ contracts no curve through $P$ and is a local isomorphism at $P$, so $p|_C$ has nonzero derivative at $t = 0$ and cannot factor through the cusp $\CC\{t^2, t^3\}$—ruling out any morphism to $Y^\BB$ from a compactification realizing $Z_{D,1}$ isomorphically.

Omitting $Y^\BB$, embed $X \hookrightarrow \PP^l$ by a high very ample multiple of $dL_X - D_X$ with $q(P) = [1:0:\cdots:0]$ and $q(C)$ tangent to the $x_1 = X_1/X_0$ axis, and map $\PP^l$ by all cubic monomials \emph{except} $X_0^2 X_1$; on $X_0 \neq 0$, the subalgebra $\CC[x_2,\dots,x_l, x_1^2, x_1^3, x_1 x_2,\dots,x_1 x_l]$ imposes precisely $(\partial_{x_1}f)(0) = 0$ (an isomorphism off $q(P)$), pinching $q(C)$ to $\CC\{t^2, t^3\} \simeq Z_{D,1}$ while preserving $Y$ and all boundary factorizations \eqref{eq:hI-holo}.
\end{proof}

\part{Two degenerations of quintic threefolds}\label{part:V}

\section{Quintics meeting along a quartic K3 surface}\label{sec:tyurin}

We apply Theorem~\ref{thm:C} to a fixed level presentation of the family of smooth quintic threefolds in $\PP^4$. We compare the Baily--Borel compactification ($\BB$) polarized by the Griffiths bundle and the Hodge compactification ($\BBH$) polarized by the top Hodge line, both considered in \cite[\S7.3.2]{BFMT}. The tests use explicit algebraic families of equations and require no global Torelli assumption. The level presentation stays fixed. For each prescribed $k$ in Theorem~\ref{thm:embedded} we choose the orders once and use the resulting completion for both tests.

On any boundary test family, image dimensions in $\BB$ and $\BBH$ are measured by the pullback of their respective ample line bundles (invariants unchanged by finite covers). For quintic threefolds, those ample bundles pull back to powers of $\LB$ and $\MB=\overline{F^3}$ by \cite[Thms.~5.2, 5.3, Rem.~5.4, Cor.~7.9]{BFMT}. Along a boundary stratum, $\MB$ coincides with the canonically extended top Hodge line of the graded factor carrying $F^3$ \cite[\S2.5.3]{BFMT}. In particular, whenever that factor is a polarized weight-two K3 variation, polarization self-duality identifies its Griffiths line with $(\MB)^{\otimes 2}$ up to a flat torsion character, so the two semiample systems share the same connected fibers on any smooth projective compactification and the $\BBH$-image dimension equals the K3 period-image dimension (vanishing whenever the top graded factor is constant).

\subsection{A common completion for all boundary tests}\label{subsec:one-completion}

Let $P \subset \PP^{125}$ be the affine Zariski open locus of smooth quintic forms in five variables, and fix a connected component $B$ of the finite étale cover parametrizing full symplectic level-$n$ markings ($n \ge 3$) on $H^3_{\prim}(Q_5, \ZZ)$. The monodromy on this cover is neat. Each eigenvalue of a matrix congruent to the identity modulo $n$ is congruent to $1$ modulo $n$ in the ring of algebraic integers, by applying integrality to the matrix obtained by subtracting the identity and dividing by $n$. The same congruence holds for products and inverses of the eigenvalues. If such a product is a root of unity $\xi$, then $(\xi-1)/n$ is an algebraic integer all of whose conjugates have modulus less than one. Its norm forces $\xi=1$. Quasi-unipotence therefore gives unipotent boundary monodromy.

Set $G=\PGL_5$, $\cQ=P/\!/G$ and $\cQ_n=B/\!/G$. Isomorphisms of polarized quintic hypersurfaces act on their complete hyperplane systems. Thus $\cQ$ is the coarse moduli space of smooth quintics with the hyperplane polarization. Transport by the universal family lifts the $G$-action to the marking cover and preserves $B$ by connectedness. The lift is algebraic, since its graph is a section of a finite étale cover of $G\times B$, hence a union of components.

\begin{prop}\label{prop:globalquintic}
The geometric quotient $B\to\cQ_n$ is the prescribed interior Stein quotient $M$ of Proposition~\ref{prop:openquot}. It gives canonical open immersions
\[
                  \cQ_n=M\ \hookrightarrow\ M^+
                            \ \hookrightarrow\ M_0 .
\]
For this input Theorem~\ref{thm:C} gives a projective completion $X=X_{\cT}$ with a tower of projective morphisms
\begin{equation}\label{eq:quintictower}
X \longrightarrow M_0 \simeq \cQ_n^\BB \xrightarrow{\ \text{finite}\ } \cQ^\BB \longrightarrow \cQ^\BBH,
\end{equation}
where $\cQ^\BB$ and $\cQ^\BBH$ are the compactifications of $\cQ$ in \cite[\S7.3.2]{BFMT}, while the open dense stratum of $\barY$ and $\barY^+$ in \eqref{eq:tower} is the filled pure period image $Y = \Phi(V)$. None of the arrows in \eqref{eq:quintictower} invokes global Torelli for $\cQ_n$ or $\cQ$.
\end{prop}

\begin{proof}
Because the discriminant is an irreducible hypersurface in $\PP^{125}$, $P$ and its finite étale cover $B$ are smooth affine varieties. For any smooth quintic threefold $Q_5$, contraction with a nowhere-vanishing holomorphic $3$-form identifies $T_{Q_5} \simeq \Omega^2_{Q_5}$ and hence $H^0(Q_5, T_{Q_5}) = H^{2,0}(Q_5) = 0$, and any element of $\PGL_5$ fixing $Q_5$ pointwise is scalar; thus all $G$-stabilizers on $P$ and $B$ are finite and every $G$-orbit is closed of dimension $24$. By Brion's affine geometric quotient criterion \cite[Thm.~1.24, Prop.~1.26]{Bri}, $P \to \cQ$ and $B \to \cQ_n$ are geometric quotients with connected fibers onto normal affine varieties, and $\cQ_n \to \cQ$ is finite because $G$-invariant functions on $B$ satisfy monic characteristic polynomials over $\cO(P)^G$.

The level-$n$ period map on $B$ descends to $\cQ_n$. To check quasi-finiteness, recall that for a smooth degree-$d_0$ hypersurface of dimension $k$ with Jacobian ring $R$, the primitive classes of type $(k-j,j)$ correspond to $R_{(j+1)d_0-k-2}$ and an infinitesimal deformation acts up to a nonzero scalar by multiplication by its class \cite{Gri,CG}. For $(d_0,k)=(5,3)$, multiplication $R_0\otimes R_5\to R_5$ already detects all $101$ moduli directions. Hence the period fibers are locally the $G$-orbits. The descended algebraic period map has discrete fibers and is quasi-finite. The same holds on the coarse moduli space after allowing finite target stabilizers. This verifies the hypotheses of Proposition~\ref{prop:openquot} for $M=\cQ_n$.

By \cite[Thm.~5.2(4)]{BFMT}, the extensions of $B\to\cQ_n$ and $B\to\cQ$ to the respective $\BB$ models pull back ample lines to positive powers of $\LB$ on $\overline B$. Their connected Stein contractions are therefore both $p$, by the full section ring and finite pullback of ample lines. In particular $M_0$ is finite over $\cQ^\BB$. Corollary~\ref{cor:steintobb} applied to the prescribed $M=\cQ_n$ gives $M_0\simeq\cQ_n^\BB$. The last arrow is supplied by \cite[Rem.~5.4, Cor.~7.9 and \S7.3.2]{BFMT}. We will see after Corollary~\ref{cor:slopedegree} why the open immersion $\cQ_n\hookrightarrow M^+$ is strict.
\end{proof}

To evaluate \eqref{eq:quintictower} on any explicit family of degenerating quintics, we pull back the level-$n$ cover over its smooth locus, compactify, and resolve the rational graph to the fixed smooth projective source $\overline{B}$ of Theorem~\ref{thm:C}. Near any boundary point of the resolved test space, local boundary equations of $\overline{B}$ pull back to monomials times units, so meridian logarithms add with nonnegative contact multiplicities: any strictly positive combination of source meridians lies in the relative interior of the image cone on $\overline{B}$, sharing its monodromy weight filtration, its untwisted limiting flag up to target-cone exponentials, and its marked adjacent period data. We compute degrees on test curves by pulling back $\LB$ and $E$, using the contact formula \eqref{eq:contact} on graded fibers. Throughout the two tests, cones spanned by explicit logarithms are realized cones. The local fan is taken on the corresponding CMC, and the height of a logarithm is evaluated in the marking used to write it.

\subsection{The Tyurin smoothing direction}\label{subsec:smoothing}

Fix a hyperplane $L_0 = \{l = 0\} \subset \PP^4$ and a smooth quartic threefold $T_4 = \{q_4 = 0\} \subset \PP^4$ meeting transversely along a smooth quartic K3 surface $S = L_0 \cap T_4$ with hyperplane class $H$. Consider the one-parameter degeneration
\begin{equation}\label{eq:tyurin-family}
l q_4 = t f_5,
\end{equation}
whose first-order smoothing direction along $S$ cuts out a smooth curve $C = \{f_5|_S = 0\} \in |5H|$ of genus $1 + \tfrac{1}{2}(5H)^2 = 51$ in a linear system of dimension $\dim|5H| = 51$.

\begin{prop}\label{prop:tyurin}
For the degeneration \eqref{eq:tyurin-family}, the monodromy logarithm $N$ on $H^3$ satisfies $N^2 = 0$ and $\rk N = 21$. Setting $K = H^2(S, \QQ)_{\prim}$, the nonzero graded pieces of $W(N)$ in degree three are
\begin{equation}\label{eq:tyurin-gradeds}
\Gr^W_2 = K, \qquad \Gr^W_3 = H^3(T_4, \QQ) \oplus H^1(C, \QQ)(-1), \qquad \Gr^W_4 = K(-1).
\end{equation}
Across the full parameter family of triples $(T_4, L_0, C)$, the generic boundary image dimensions in $(\cQ^\BBH, \cQ^\BB, X)$ are $(19, 100, 100)$; on a general $49$-dimensional slice of pairs $(T_4, L_0)$ equipped with an algebraically chosen smoothing curve $C$ per pair, the generic image dimensions are $(19, 49, 49)$.
\end{prop}

\begin{proof}
The total space of \eqref{eq:tyurin-family} has ordinary threefold double-point singularities along $\{t = l = f_5 = 0\} = C$ (locally $xy = tz$). Blowing up the ideal $(t, l)$ and taking the strict transform as in \cite[Ex.~6.2(1)]{DoT} resolves the total space to a semistable degeneration whose central fiber $X_0 = \mathrm{Bl}_C L_0 \cup_S T_4$ joins $\mathrm{Bl}_C L_0$ and $T_4$ transversely along $S$. Because the exceptional divisor of $\mathrm{Bl}_C L_0$ restricts on $S$ to $[C] = 5H$ and $H^3(S, \QQ) = 0$, the Mayer--Vietoris sequence of $X_0$ yields
\begin{equation}\label{eq:tyurin-mv}
0 \longrightarrow K \longrightarrow H^3(X_0, \QQ) \longrightarrow H^3(T_4, \QQ) \oplus H^1(C, \QQ)(-1) \longrightarrow 0.
\end{equation}
Since $H_5(\mathrm{Bl}_C L_0) = H_5(T_4) = 0$ and $[S]$ injects into $H_4$ of the components, $H_5(X_0, \QQ) = 0$, so the Clemens--Schmid exact sequence \cite[Thm.~5.3, (5.11)]{KL} identifies $H^3(X_0, \QQ) \simeq \ker N$ in the limiting mixed Hodge structure. As $\ker N$ has weights $2$ and $3$ only, $N^2 = 0$, $\im N = W_2 = K$ has rank $21$, and $N : \Gr^W_4 \xrightarrow{\sim} \Gr^W_2(-1)$ gives \eqref{eq:tyurin-gradeds} (of dimensions $21 + (60 + 102) + 21 = 204$), compatibly with smooth parameter variation and cup-product specialization (inducing the curve polarization with Tate sign on $H^1(C)(-1)$).

Because $F^3$ is supported on $\Gr^W_4 = K(-1)$, varying the quartic K3 surface $S$ sweeps out all $19$ polarized quartic K3 period directions ($\dim R_4(S) = 35 - 16 = 19$), giving $\BBH$-dimension $19$. For the smooth quartic threefold $T_4$, the Jacobian-ring infinitesimal period map $R_4 \to \Hom(R_3, R_7)$ ($\dim R_4 = 70 - 25 = 45$, $\dim R_3 = 35 - 5 = 30$) is injective by perfectness of the degree-$10$ Macaulay socle pairing and $R_3 \cdot R_3 = R_6$. Moreover, for fixed general $T_4$, varying the hyperplane $L_0$ contributes $4$ further independent K3 period directions: testing at the Fermat surface $S = \{\sum_{i=0}^3 x_i^4 = 0\}$ in $L_0 = \{x_4 = 0\}$ inside
\[
q_4 = \sum_{i=0}^3 x_i^4 + x_4 \sum_{i=0}^3 \prod_{\substack{0 \le j \le 3 \\ j \neq i}} x_j + x_4^2 q_2 \qquad (q_2 \text{ general}),
\]
which is smooth along and off $S$ by Bertini, first-order variation of $L_0$ multiplies linear forms by $\sum_{i=0}^3 \prod_{j \neq i} x_j$ in $\CC[x_0,\dots,x_3]/(x_0^3,\dots,x_3^3)$, where the coefficient of each $x_i$ is isolated by $x_i^2 x_j x_k$ ($i, j, k$ distinct). By openness, pairs $(T_4, L_0)$ modulo $\PGL_5$ ($\dim = 69 + 4 - 24 = 49$) contribute $45 + 4 = 49$ independent graded period directions.

Now fix $(T_4, L_0)$ (and hence $S \subset \PP^3$). Because $\omega_S \simeq \cO_S$, we have $T_S \simeq \Omega^1_S$ and the normal sequence of $C \in |\cO_S(5)|$ shows that $H^0(N_{C/S}) \to H^1(T_C)$ is injective provided $H^0(T_S|_C) = 0$; from $0 \to T_S(-5) \to T_S \to T_S|_C \to 0$, $H^0(T_S) = 0$, and Serre duality $H^1(T_S(-5)) \simeq H^1(\Omega^1_S(5))^\vee$, it suffices that $H^1(\Omega^1_S(5)) = 0$. Twisting the Euler sequence on $\PP^3|_S$ and the conormal sequence of $S \subset \PP^3$ by $\cO_S(5)$ gives
\[
0 \longrightarrow \Omega^1_{\PP^3}|_S(5) \longrightarrow \cO_S(4)^{\oplus 4} \longrightarrow \cO_S(5) \longrightarrow 0, \qquad
0 \longrightarrow \cO_S(1) \longrightarrow \Omega^1_{\PP^3}|_S(5) \longrightarrow \Omega^1_S(5) \longrightarrow 0.
\]
On the quartic K3 surface $S$, $H^1(\cO_S(4)) = 0$ and multiplication $H^0(\cO_S(4))^{\oplus 4} \to H^0(\cO_S(5))$ is surjective, forcing $H^1(\Omega^1_{\PP^3}|_S(5)) = 0$; since $H^2(\cO_S(1)) \simeq H^0(\cO_S(-1))^\vee = 0$ as well, the second sequence yields $H^1(\Omega^1_S(5)) = 0$. Furthermore, $K_C \simeq \cO_C(5)$ and canonical multiplication $\Sym^2 H^0(K_C) \to H^0(2K_C)$ is surjective because $C$ is a projective normal complete intersection of type $(4, 5)$ in $\PP^3$, so its dual—the infinitesimal period map of $C$—is injective along all $51$ directions of $|5H|$. Since the three summands of \eqref{eq:tyurin-gradeds} split flatly locally, blowing up the locus of reducible quintics $l q_4$ (whose projectivized normal bundle has fiber $\PP H^0(S, \cO_S(5))$ since $\CC[x]_5 / (l\,\CC[x]_4 + q_4\,\CC[x]_1) \simeq H^0(S, \cO_S(5))$) realizes all $49 + 51 = 100$ independent graded period directions. By Lemma~\ref{lem:vertical} and $X \to M_0 \to \cQ^\BB$, these graded ranks equal the image dimensions in both $\cQ^\BB$ and $X$, matching \cite[\S7.3.2]{BFMT} on the $49$-dimensional slice of pairs while accounting for the $51$-dimensional blowup curve summand across the full smoothing divisor.
\end{proof}

\section{An elliptic extension over one graded value}\label{sec:bridge}

Fixing the hyperplane $L_0$ and quartic threefold $T_4$ in \eqref{eq:tyurin-family}, we now degenerate the genus-$51$ smoothing curve $C \subset S$ to an integral tacnodal curve and resolve it by attaching a fixed elliptic bridge $A$ at two points whose difference varies along $A$. This produces a complete curve on the boundary of the quintic parameter space along which all graded Hodge structures are constant while a weight-three adjacent extension moves nontrivially.

\begin{thm}\label{thm:bridgethm}
On the fixed projective completion \eqref{eq:quintictower}, there exists a complete integral boundary curve $F_0 \subset \overline{B}$ satisfying
\[
\dim \BBH(F_0) = \dim \BB(F_0) = 0, \qquad \dim \Theta_I(F_0) = \dim q(F_0) = \dim u(F_0) = 1.
\]
The generic two-parameter limiting mixed Hodge structure along $F_0$ has weights $2, 3, 4$ of dimensions $22, 160, 22$. On a smooth projective curve $g_0 : C_A \to F_0$ mapping finitely onto $F_0$ and onto a fixed suitably general elliptic curve $A$, the marked adjacent data carry a moving attachment difference on $A$; in the pre-level coordinates $(N, P_s)$ below, the linear extension of the boundary height function $h$ from its two-dimensional carrier cell has the form $h(aN + bP_s) = c(a + 5b) + \kappa b$ with $c, \kappa \in \QQ_{> 0}$, and
\begin{equation}\label{eq:bridgedeg}
\deg_{C_A} g_0^*(-E) = \kappa \deg(C_A \to A) > 0
\end{equation}
(so rescaling the global boundary divisor $E$ by $1/\kappa$ normalizes the degree to $\deg(C_A \to A)$).
\end{thm}

\subsection{The tacnodal smoothing and elliptic bridge}\label{subsec:elliptic-bridge}

Choose a very general pair $(T_4, L_0)$ from Section~\ref{sec:tyurin} so that the primitive K3 variation $K = H^2(S, \QQ)_{\prim}$ satisfies
\begin{equation}\label{eq:K3-generic}
\End_\HS(K) = \QQ, \qquad \Hom_\HS(K, \QQ(-1)) = 0.
\end{equation}
Indeed, because quartic K3 surfaces sweep out an open subset of the $19$-dimensional period quadric (which spans $\CC^{21}$ linearly), each of the countably many nonscalar rational endomorphisms or rational $(1,1)$-functionals cuts out a proper closed analytic eigenlocus or hyperplane section.

Fix a point on $S$ with local affine linear coordinates $(x, y)$, and pick $f_0 \in H^0(S, \cO_S(5))$ with Taylor expansion $y^2 - x^4 + O((x,y)^5)$ that is smooth elsewhere on $S$ (the $4$-jet is realized by an affine polynomial and fifth powers of linear forms vanishing at the point have no other base point, so Bertini's theorem applies). Completing the square gives an ordinary tacnode at $(0,0)$. The tacnodal curve $C_0 = \{f_0 = 0\} \subset S$ is reduced (by generic smoothness) and irreducible: in any decomposition $C_0 = C' + C''$ with $1 \le d = H \cdot C' \le 10$, the Hodge index theorem on $S$ gives $(C')^2 \le d^2/4$ and hence $C' \cdot C'' = (5H - C')\cdot C' \ge 5d - d^2/4 > 2$, contradicting the total local intersection multiplicity $2$ of the two tacnode branches. Its normalization $C^*$ therefore has genus $51 - 2 = 49$, with tacnode preimages $p_+, p_- \in C^*$.

Next fix a smooth elliptic curve $A : b^2 = a^3 + A_0 a + B_0$ with point at infinity $o$, let $p = (a, b)$ vary in a dense open subset of $A$, and on a second copy of $A$ with affine Weierstrass coordinates $(\xi, \eta)$ set
\[
X_1 = \frac{\eta + b}{\xi - a}, \qquad Y_1 = 2\xi + a - X_1^2.
\]
Substituting $\eta = X_1(\xi - a) - b$ into $\eta^2 = \xi^3 + A_0\xi + B_0$ and using $b^2 = a^3 + A_0 a + B_0$ cancels $\xi - a$ to give the quartic model
\begin{equation}\label{eq:quartic-bridge}
Y_1^2 = X_1^4 - 6a X_1^2 - 8b X_1 - 3a^2 - 4A_0,
\end{equation}
whose quartic right-hand side has constant nonzero discriminant $-4096(4A_0^3 + 27B_0^2)$. Because $X_1$ has simple poles precisely at $\xi = \infty$ ($o$) and $\xi = a$ ($p$) where $Y_1 / X_1^2 \to \pm 1$, \eqref{eq:quartic-bridge} presents the fixed abstract curve $A$ as a varying double cover of $\PP^1$ whose two points at infinity correspond to $o$ and $p$.

Homogenizing in our affine chart on $S$ and lifting to quintic polynomials on $\PP^4$, define the family of sections
\begin{equation}\label{eq:fsp}
f_{s,p}|_S = f_0 + 6a s^2 x^2 + 8b s^3 x + (3a^2 + 4A_0) s^4.
\end{equation}
For general $p \in A$, the $(1, 2, 1)$-weighted blowup of $(x, y, s)$ yields a semistable model of $\{f_{s,p}|_S = 0\}$ as $s \to 0$: in the $s$-chart ($x = s X_1$, $y = s^2 Y_1$), setting $s = 0$ recovers \eqref{eq:quartic-bridge}; in the $x$-chart ($y = x^2 Y_2$, $s = x S_1$), the strict transform $Y_2^2 - 1 + 6a S_1^2 + 8b S_1^3 + (3a^2 + 4A_0)S_1^4 + xG = 0$ meets $x = S_1 = 0$ at two smooth transverse nodes $Y_2 = \pm 1$ with ordinary smoothing parameter $s = x S_1$ (while $[0:1:0]$ misses the strict transform). Thus the central curve at $s = 0$ is the two-node union
\begin{equation}\label{eq:central-bridge}
C^* \cup_{p_+ = o,\, p_- = p} A
\end{equation}
of arithmetic genus $49 + 1 + 1 = 51$, whose two ordinary nodes have homologous primitive vanishing cycles (up to sign) and contribute twice the primitive transvection logarithm under Picard--Lefschetz.

\subsection{A smooth punctured bidisk and boundary crossing}\label{subsec:crossing}

Substitute $f_5 = f_{s,p}$ into \eqref{eq:tyurin-family} alongside the base-change coordinate
\begin{equation}\label{eq:ts5r}
t = s^5 r.
\end{equation}
Both smoothness over a punctured $(r, s)$-bidisk and the monodromy of an $s$-loop at fixed small $t \neq 0$ follow from a local Milnor-number bound.

\begin{lem}\label{lem:length12}
Already under $t = s^4 r$, all threefold fibers over a sufficiently small punctured $(r, s)$-bidisk around $(0,0)$ (at general $p \in A$) are smooth. Moreover, for fixed sufficiently small $t \neq 0$, analytic continuation in $s$ around a small circle enclosing all nearby singular fibers induces monodromy $T_\loc$ on $H^3$ satisfying $\rk(T_\loc - 1) \le 12$.
\end{lem}

\begin{proof}
As $t \to 0$, any sequence of singular points of $\{l q_4 = t f_{s,p}\}$ approaches $S = \{l = q_4 = 0\}$; in local normal coordinates $(u_1, u_2) = (l, q_4)$, vanishing of the normal derivatives of $u_1 u_2 - t f_{s,p}$ gives $u_i = O(t)$, and dividing the tangential derivatives by $t$ forces any limit point to lie at a singularity of $\{f_{s,p}|_S = 0\}$, hence at the tacnode $(x, y, s) = (0, 0, 0)$ (uniformly over a small closed $s$-disk because $\{f_{s,p}|_S = 0\}$ is smooth for $0 < |s| \le \epsilon$). Eliminating $(u_1, u_2)$ via their nondegenerate critical equations leaves critical value $-t g(x, y, s, t)$ with $g(x, y, s, 0) = f_{s,p}|_S$, and eliminating $y$ via $g_y = 0$ leaves a single critical function
\begin{align*}
G_0(x, s, t) &= Q_4(x, s) + O\big((x,s)^5\big) + t H_1(x, s, t),\\
Q_4(x, s) &= -x^4 + 6a s^2 x^2 + 8b s^3 x + (3a^2 + 4A_0)s^4.
\end{align*}
By the parametric Morse lemma, near any singular point at $t \neq 0$ (cut out by $G_0 = (G_0)_x = 0$), the threefold equation is analytically a sum of three nondegenerate squares plus a unit times $G_0(\cdot, s, t)$. Because \eqref{eq:quartic-bridge} is smooth with nonzero $X_1^4$ coefficient, $Q_4$ and $(Q_4)_x$ have no common projective root; hence $\max(|Q_4|/\epsilon^4, |(Q_4)_x|/\epsilon^3)$ is bounded uniformly away from zero on $|x| + |s| = \epsilon$, and under $t = s^4 r$ the higher-order perturbations are $O(\epsilon) + O(|r|)$, establishing smoothness on a punctured $(r, s)$-bidisk.

At $t = 0$, the homogeneous initial forms $Q_4$ and $(Q_4)_x$ of degrees $4$ and $3$ share no tangent line, so $\dim_\CC \CC\{x, s\} / (G_0(x, s, 0), (G_0)_x(x, s, 0)) = 4 \cdot 3 = 12$. By Weierstrass finiteness and upper semicontinuity over a small $t$-disk, the sum of local Artin lengths of $\{G_0 = (G_0)_x = 0\}$ over the $s$-disk is at most $12$; quotienting further by $s - s_0$ at each critical value $s_0$ can only decrease length, and a root of $G_0(\cdot, s_0, t)$ of multiplicity $h_0$ contributes length $h_0 - 1$, which equals the local threefold Milnor number by the Morse-plus-$G_0$ normal form \cite{Mil}. Thus the total Milnor number summed over all singular fibers inside the $s$-disk is at most $12$. Deforming to nearby regular values inside the local versal discriminant complement while preserving a transverse Milnor sphere shows via the vanishing-cycle specialization sequence \cite[(5.1)]{KL} that each small critical loop $T_\alpha$ acts trivially on the image of specialization and satisfies $\rk(T_\alpha - 1) \le \mu_\alpha$; expressing $T_\loc$ as a product of conjugates of the $T_\alpha$ and applying $\rk(T_1 T_2 - 1) \le \rk(T_1 - 1) + \rk(T_2 - 1)$ yields $\rk(T_\loc - 1) \le 12$.
\end{proof}

Achieved by iterated blowups, \eqref{eq:ts5r} places the new $s$-ray into the interior of the $(t, s)$-quadrant. Denote by $N$ and $P_s$ the $r$- and $s$-monodromy logarithms at $\{r = s = 0\}$. On $\Gr^{W_r}$ ($W_r = W(N)$), $P_s$ acts trivially on the two K3 pieces and on $H^3(T_4)$, and acts on $H^1(C_{s,p})(-1)$ by the two-node transvection logarithm (since twisting $t = s^5 r$ multiplies the transversal parameter by $s^5 \neq 0$, shifting the $s$-monodromy only by a multiple of $N$, which acts trivially on $\Gr^{W_r}$). In particular, the $s$-monodromy is already unipotent before passing to level $n$, and $N, P_s$ are linearly independent.

Pulling back the level-$n$ cover over the smooth locus of $\{r s \neq 0\} \subset \AAf^2_{r,s} \times A$, compactifying over $A$, normalizing, and resolving toroidally and against the fixed target $\overline{B}$ preserves a two-dimensional corner above $\{r = s = 0\}$ over the generic point of $A$ (each point blowup on the generic regular surface over $\CC(A)$ either misses a chosen regular corner or replaces it by two regular corners with independent valuation vectors, spreading out over a dense open of $A$ after a finite cover if needed). Normalizing the closure of a selected corner produces a smooth projective curve $C_A$ mapping finitely onto $A$ and via $g_0 : C_A \to \overline{B}$ onto a reduced curve (or point) $F_0 \subset \overline{B}$ whose generic stratum $D_I^*$ has the exact total weight filtration $W = W(N + P_s)$ (since the positive sum of the two independent corner meridians has positive multiplicity along every target component $D_i$, $i \in I$).

\subsection{Two weight filtrations and the moving extension}\label{subsec:two-filtrations}

At the crossing $\{r = s = 0\}$, set $W = W(N + P_s)$. By the multi-variable relative weight property \cite[Thm.~4.20]{CKS} (and the commuting $\mathfrak{sl}_2$-grading of \cite[Thm.~4.10]{KPR}), $W$ induces on each $\Gr^{W_r}_j$ the monodromy weight filtration of $P_s|_{\Gr^{W_r}_j}$ centered at $j$, while setting $r = 0$ in \eqref{eq:untwist} and passing to $\Gr^{W_r}$ eliminates $N$ and leaves the $s$-untwisted limiting Hodge filtration of the graded variation (justified across the crossing by Lemma~\ref{lem:vertical}); moreover, $W_{r,2} = \im N$ and $W_{r,3} = \ker N$ are sub-mixed Hodge structures for $W$ because $N$ has type $(-1,-1)$. From \eqref{eq:tyurin-gradeds} and the two-node curve degeneration \eqref{eq:central-bridge}, the total graded pieces are
\begin{equation}\label{eq:total-gradeds}
\Gr^W_2 \simeq K \oplus \QQ(-1), \qquad
\Gr^W_3 \simeq H^3(T_4) \oplus H^1(C^*)(-1) \oplus H^1(A)(-1), \qquad
\Gr^W_4 \simeq \Gr^W_2(-1),
\end{equation}
of dimensions $22, 160, 22$ (splitting $K \subset \Gr^W_2$ orthogonally via the primitive polarization transported by $N + P_s$), so $(N + P_s)^2 = 0$, $\rk(N + P_s) = 22$, and every marked graded Hodge structure in \eqref{eq:total-gradeds} is locally constant in $p \in A$.

By contrast, inside the two-step quotient $W_3$ ($W_1 = 0$), intersecting with $W_{r,3} = \ker N$, dividing by $W_{r,2} = \im N$ via strictness, and projecting off the constant summand $H^3(T_4)$ of \eqref{eq:tyurin-gradeds} isolates $W_3$ of the middle curve variation—identified by Clemens--Schmid ($H_3(C^* \cup A) = 0$) with the normalization mixed Hodge structure
\begin{equation}\label{eq:bridge-ext}
0 \longrightarrow \QQ(-1) \longrightarrow H^1(C^* \cup A)(-1) \longrightarrow \big(H^1(C^*) \oplus H^1(A)\big)(-1) \longrightarrow 0
\end{equation}
in flat markings (unchanged by carrier exponentials, which act trivially on $W_3$). Lifting the dual-graph cycle to a path from $p_+$ to $p_-$ on $C^*$ concatenated with a return path from $p$ to $o$ on $A$ and comparing the integral lattice splitting against $F^1$ (holomorphic differentials on $C^* \sqcup A$) identifies the $A$-component of the extension class \eqref{eq:bridge-ext} with the Abel--Jacobi integral $\pm \int_o^p = \pm(p - o) \in J(A) \otimes \QQ$. Because its local holomorphic derivative in $p$ is nonzero, no countable group of marking changes can render \eqref{eq:bridge-ext} constant; thus $g_0 : C_A \to F_0 \subset \overline{B}$ is finite onto a complete curve $F_0$, which lies entirely inside the proper unchanged-weight domain $U_I$ and is contracted to a point by $p$ ($\BB$) and $\BBH$ (Lemma~\ref{lem:vertical}) while mapping finitely onto a curve under $\Theta_I$, $q$, and $u$ by \eqref{eq:hI-holo}.

\subsection{Curvature and intersection degree}\label{subsec:bridge-degree}

We now evaluate \eqref{eq:contact} along $C_A$ in the pre-level logarithms $N, P_s$. Since total weights span $[2, 4]$, commuting logarithms act solely from $\Gr^W_4$ to $\Gr^W_2$ and kill $W_3$. On the K3 block $K(-1) \to K$, $N$ has rank $21$ while on the curve Tate block $N = 0$; by \eqref{eq:K3-generic} and polarization duality, no $(-1,-1)$-morphism mixes the K3 and Tate blocks and $P_s$ acts on the K3 block by a rational scalar $\alpha N$, giving
\begin{equation}\label{eq:Ps-decomp}
P_s = \alpha N + R, \qquad \rk R = 1,
\end{equation}
where $R$ is the two-node transvection logarithm on the curve block. Along the small $s$-circle at fixed $t \neq 0$ in Lemma~\ref{lem:length12} (with $|t|$ small enough that $|r| = |t/s^5|$ remains inside the crossing chart), $r = t s^{-5}$ winds $-5$ times as $s$ winds once, yielding monodromy $T_\loc = \exp(P_s - 5N)$ whose nilpotent logarithm $(\alpha - 5)N + R$ would have rank at least $21$ on the K3 block alone if $\alpha \neq 5$. Lemma~\ref{lem:length12} ($\rk(T_\loc - 1) \le 12$) therefore forces
\begin{equation}\label{eq:alpha5}
\alpha = 5.
\end{equation}

For any positive combination with $a + 5b > 0$ and $b > 0$, \eqref{eq:trace-index}--\eqref{eq:PW-G} split across the rank-$21$ K3 block and rank-$1$ curve block to give
\begin{equation}\label{eq:G-ell-quintic}
G(aN + bP_s) = C_1\big((a + 5b)^{21} b\big)^{1/22} \quad (C_1 > 0), \qquad
\ell_{aN + bP_s}(vN + wP_s) = 21\,\frac{v + 5w}{a + 5b} + \frac{w}{b}.
\end{equation}
At any point carrying the graded decomposition \eqref{eq:total-gradeds}, every rational vector in the target monodromy cone kills $W_3$ and is determined by a $(-1,-1)$-map $\Gr^W_4 \to \Gr^W_2$, a space of dimension $2$ by \eqref{eq:K3-generic}. Because the two independent corner meridians at $C_A$ map into the realization $\tau$ of the generic target carrier $\ptau$, $\dim\tau = 2$, making $\tau$ a full-dimensional linearity cell whose relative interior satisfies $a + 5b > 0$ and $b > 0$ by Hard Lefschetz on both blocks. Extending $h|_\tau$ linearly to $\RR N \oplus \RR P_s$, Lemma~\ref{lem:realization} and \eqref{eq:G-ell-quintic} give
\[
h(vN + wP_s) = c(v + 5w) + \kappa w \qquad (c, \kappa \in \QQ_{> 0}),
\]
so $\lambda(R) = h(R) = \kappa$. Moreover, at every special point of $F_0 \subset U_I$ the graded flags \eqref{eq:total-gradeds} continue unchanged, so the same dimension-$2$ bound restricts the specialized carrier—which contains $\tau$ as a face—to equal $\tau$ everywhere along $F_0$, proving
\begin{equation}\label{eq:DeltaF0}
\Delta_{F_0} = 0.
\end{equation}

To isolate the adjacent differential, set $H_\fix = H^3(T_4) \oplus H^1(C^*)(-1)$ and $H_3 = H_\fix \oplus H^1(A)(-1)$, and choose the elliptic curve $A$ (after fixing $S, T_4, C^*$) outside the at most countably many isogeny classes appearing inside $\Hom(H_\fix, K)$. Because $K$ is simple of dimension $21$ by \eqref{eq:K3-generic} while $\dim_\QQ\big(H_1(A,\QQ) \otimes H^1(A)(-1)\big) = 4 < 21$, we obtain
\begin{equation}\label{eq:HomHS-vanish}
\Hom_\HS\big(H_1(A, \QQ),\, \Hom(H_3, K)\big) = 0.
\end{equation}
Over the dense pre-level parameter open $A_0 \subset A$ of \eqref{eq:ts5r}, $W_3$ forms a genuine local system (killed by both $N$ and $P_s$) whose graded pieces \eqref{eq:total-gradeds} are globally constant marked rational Hodge structures, so projecting the extension of $H_3$ by $\Gr^W_2$ onto $K$ defines a holomorphic $1$-form $\omega_K$ on $A_0$ valued in $P_K^{-1,0}$ ($P_K = \Hom(H_3, K)$, constant of weight $-1$). Pulling $\omega_K$ back to the complete curve $C_A$ extends holomorphically across $C_A \setminus \text{preimage}(A_0)$ by smoothness of the adjacent unipotent coordinate $x$ in Proposition~\ref{prop:contact}, forcing $\omega_K$ itself to extend holomorphically across $A \setminus A_0$ by boundedness on finite branched covers of punctured disks. Since $(P_K)_\RR \xrightarrow{\sim} (P_K)_\CC / F^0$ is an $\RR$-isomorphism and real marking shifts on $A_0$ are rational, $\omega_K + \overline{\omega_K}$ has rational periods on $H_1(A, \QQ)$ and integrates to a morphism of Hodge structures $H_1(A, \QQ) \to P_K$, which vanishes by \eqref{eq:HomHS-vanish}; hence $\omega_K = 0$.

With $\omega_K = 0$ and the attachment points $p_+, p_- \in C^*$ fixed, the sole moving block of the adjacent differential $v_0 = dx/d\zeta$ is the elliptic bridge extension \eqref{eq:bridge-ext}. Write $A = \CC / (\ZZ + \tau_0\ZZ)$ ($T_0 = \operatorname{Im}\tau_0 > 0$) with universal-cover coordinate $z$ lifting $p - o$, and choose symplectic bases $(e_v, f_v)$ for the vanishing pair and $(a_0, b_0)$ for $H^1(A)$ satisfying $Q(e_v, f_v) = Q(a_0, b_0) = 1$ (suppressing the common Tate twist, compatible with threefold cup-product specialization in \eqref{eq:tyurin-mv}) so that the primitive transvection $R_0$ satisfies $R_0(e_v) = f_v$ and $R = 2R_0$. On the holomorphic generator $w_0 = a_0 + \tau_0 b_0$ (for which $Q(\bar{w}_0, w_0) = 2\mathrm{i}T_0$), the negative-first-degree coordinate gives $\pm z f_v$; setting $z' = dz/d\zeta$, infinitesimal skew-adjointness determines $v_0$ uniquely (up to sign) as
\[
v_0(w_0) = z' f_v, \qquad v_0(\bar{w}_0) = 0, \qquad v_0(e_v) = -\frac{z'}{2\mathrm{i}T_0}\bar{w}_0, \qquad v_0(f_v) = 0,
\]
whose commutator is $[v_0, \bar{v}_0] = \frac{|z'|^2}{\mathrm{i}T_0} R_0$. Because $\lambda(R_0) = \tfrac{1}{2}\lambda(R) = \kappa/2$, the curvature form of $A_{C_A}$ in Proposition~\ref{prop:contact} evaluates to
\[
-\lambda\big([v_0, \bar{v}_0]\big)\,d\zeta \wedge d\bar{\zeta} = \kappa\,\frac{\mathrm{i}}{2T_0}\,dz \wedge d\bar{z}.
\]
Since $\int_A \frac{\mathrm{i}}{2T_0}\,dz \wedge d\bar{z} = 1$, pulling back along $C_A \to A$ and combining with \eqref{eq:DeltaF0} gives $\deg_{C_A} g_0^*(-E) = \kappa \deg(C_A \to A)$, completing the proof of Theorem~\ref{thm:bridgethm}.

\begin{rem}\label{rem:ext-vs-mod}
Along $F_0$, the positive intersection degree comes entirely from a moving weight-three adjacent extension over a fixed elliptic curve $A$; in Section~\ref{sec:laza}, the roles reverse and the elliptic $j$-invariant itself moves inside a pure limiting Hodge structure.
\end{rem}

\subsection{Prescribed boundary order on the full quintic family}\label{subsec:prescribed-quintic}

Using Lemma~\ref{lem:prescribe}, we can prescribe both the divisor multiplicity along a one-parameter transverse specialization of \eqref{eq:ts5r} and the intersection degree along its completed elliptic boundary curve simultaneously on the global quintic completion.

\begin{cor}\label{cor:explicitquintic}
Fix the initial compactification of the full level-$n$ quintic family and the elliptic bridge data of Theorem~\ref{thm:bridgethm}. For every sufficiently large integer $k$, there exists a global boundary divisor choice $E$ in \eqref{eq:quintictower} such that on the two-parameter surface of smooth quintics inside
\begin{equation}\label{eq:s21k}
l q_4 = s^{21k} f_{s,p}, \qquad p \in A_0,
\end{equation}
after pulling back the level cover, compactifying over $A$, and resolving the rational map $g$ to $\overline{B}$, there is a boundary prime divisor over $s = 0$ with normalization $G_k$, $s$-ramification index $e$, and projection degree $d_A = \deg(G_k \to A)$ satisfying
\begin{equation}\label{eq:ord-deg-k}
\ord_{G_k}(g^*E) = 22 k e, \qquad \deg_{G_k} g^*(d\LB - E) = k d_A,
\end{equation}
while both $\cQ^\BB$ and $\cQ^\BBH$ contract $G_k$ to a point.
\end{cor}

\begin{proof}
Resolve the two-parameter graph of \eqref{eq:ts5r} to the initial compactification $\widehat{B}$ of the full quintic family \emph{prior} to choosing ray heights, selecting over the generic point of $A$ a regular corner adjoining the strict transform of $\{r = 0\}$. In local coordinates at that corner, $(r, s)$ have valuation vectors $(a, 0)$ and $(b, c)$ ($a, c > 0$) whose positive span contains $(21k - 5, 1)$ in its interior for all $k \gg 0$, so monomial arcs $r = s^{21k - 5}$ (i.e.\ $t = s^5 r = s^{21k}$) lift into the interior of that corner sector. Because the two-dimensional initial cone on $\widehat{B}$ at the image of this corner is finitely subdivided, for $k \gg 0$ the rational vector
\[
N_0 = (21k - 5)N + P_s = 21k N + R
\]
lies in the relative interior of a two-dimensional initial cell $\beta$. Applying Lemma~\ref{lem:prescribe} to $(\beta, N_0)$ with $t_0 = k$ and evaluating \eqref{eq:G-ell-quintic} fixes the global supporting plane on a full-dimensional cell around $N_0$ to be
\[
h(vN + wR) = k\,\ell_{N_0}(vN + wR) = v + k w, \qquad h(N_0) = 21k + k = 22k.
\]
Along the lifted boundary prime $G_k$ over $s = 0$ on the resolved surface for \eqref{eq:s21k}, the meridian logarithm is $e N_0$ (mapping into the interior of the chosen linearity cell), so linearity with contact orders gives $\ord_{G_k}(g^*E) = h(e N_0) = 22 k e$. Because the untwisted limiting flag along the arc $r = s^{21k - 5}$ agrees with the crossing flag up to commuting carrier exponentials by \eqref{eq:untwist}, the graded pieces \eqref{eq:total-gradeds}, extension \eqref{eq:bridge-ext}, vanishing \eqref{eq:HomHS-vanish}, and $\Delta = 0$ carry over unchanged, so \eqref{eq:bridgedeg} with $\kappa = k$ and $\deg_{G_k} g^*\LB = 0$ yields $\deg_{G_k} g^*(d\LB - E) = k d_A$. (Notice how the codimension-one multiplicity $22ke$ and the self-intersection/adjacent-curvature degree $kd_A$ measure genuinely distinct geometric invariants; treating \eqref{eq:s21k} alone via Proposition~\ref{prop:surfacethm} would instead normalize the curve degree to $1$ on an SNC surface model.)
\end{proof}

\subsection{Prime level and an embedded elliptic curve}\label{subsec:embedded-elliptic}

At odd prime level $n = \ell$ dividing $k$, we compute the exact Galois group of local level markings and show that the adjacent period map embeds $G_k$ isomorphically onto a smooth elliptic curve.

\begin{thm}\label{thm:embedded}
Take full symplectic level $n = \ell$ for an odd prime $\ell$. For every sufficiently large multiple $k$ of $\ell$ in Corollary~\ref{cor:explicitquintic}, with the orders chosen for that $k$, the ramification index and projection of $G_k$ satisfy
\[
e = \ell, \qquad (G_k \longrightarrow A) \simeq \big([\ell] : A \longrightarrow A\big)
\]
upon choosing an origin on $G_k$, and the induced morphisms from $G_k$ into $\overline{B}$, $X$, $\barY^+$, $\barY$, and the adjacent period image $Z_{I,1}$ are all closed embeddings onto smooth elliptic curves. At level $\ell = 3$ in particular,
\begin{equation}\label{eq:level3-bridge}
\ord_{G_k}(g^*E) = 66k, \qquad (d\LB - E)\cdot g(G_k) = 9k \qquad (3 \mid k,\; k \gg 0),
\end{equation}
while both $\LB$ and $\MB$ have degree zero on $g(G_k)$.
\end{thm}

\begin{proof}
\emph{Step 1: Uniform punctured neighborhood over $A \setminus \{o\}$.}
Because the discriminant of \eqref{eq:quartic-bridge} is constant and nonzero and the inverse rational map $\xi = \tfrac{1}{2}(Y_1 - a + X_1^2)$, $\eta = X_1(\xi - a) - b$ sends the $Y_1 = -X_1^2 + 3a + 4b X_1^{-1} + O(X_1^{-2})$ branch to $(a, b)$ even when $b = 0$ (and the $+X_1^2$ branch to $o$), the labelled semistable curve identification \eqref{eq:central-bridge} and the uniform smoothness bounds of Lemma~\ref{lem:length12} hold across all of $A_0 = A \setminus \{o\}$, yielding a smooth punctured tubular neighborhood in \eqref{eq:s21k} over $A \setminus \{o\}$ with fundamental group $\pi_1(A \setminus \{o\}) \times \ZZ$ whose normal circle maps to $(21k - 5, 1)$ in the $(r, s)$-torus.

\medskip
\noindent\emph{Step 2: Unimodular integral middle quotient.}
Let $H_\ZZ=H^3(Q_5,\ZZ)_{\free}$ on a smooth quintic fiber. Intersect the rational weight filtrations with $H_\ZZ$ to obtain saturated subgroups. At fixed small $s\ne0$, integral Mayer--Vietoris for $X_0=\mathrm{Bl}_{C_{s,p}}L_0\cup_S T_4$ surjects onto the two component lattices in degree three, since $H^3(S,\ZZ)=0$. Retraction-specialization to a nearby fiber lands in $\ker N$. The ambiguity in lifting a component class lies rationally in $W_{r,2}$ by \eqref{eq:tyurin-mv}, hence integrally in its saturated intersection with $H_\ZZ$. We obtain the map of lattices
\begin{equation}\label{eq:middle-lattice}
H^3(T_4, \ZZ)_{\free} \oplus H^1(C_{s,p}, \ZZ)(-1) \xrightarrow{\ \sim\ } \Gr^{W_r}_3(H_\ZZ).
\end{equation}
To check the isometry, take a small neighborhood retracting onto the compact central fiber, using triangulation of the pair. Restriction to a nearby fiber realizes integral specialization. Both the nearby fiber and the reduced central divisor represent the pullback of the compactly supported point class on the parameter disk. Hence a cup product in top degree evaluates on the nearby fiber as the sum of its evaluations on the two components, each of multiplicity one. The blowup pairing on the curve summand has the Tate sign in \eqref{eq:tyurin-gradeds}. This proves the claimed isometry. The source is unimodular and has full rank by \eqref{eq:tyurin-gradeds}. The target pairing is integral because $W_{r,2}$ is the radical on $\ker N$. An integral overlattice of a unimodular lattice equals it, proving \eqref{eq:middle-lattice} integrally.

Choose symplectic bases on $C^*$ and $A$ away from the two necks and complete them by $(e_v,f_v)$. The action of $R$ on \eqref{eq:middle-lattice} is $2R_0$ with $R_0(e_v)=f_v$, nonzero modulo every odd prime. Taking the saturation of the image line and the kernel of this curve logarithm gives $W_2(H_\ZZ)/W_{r,2}(H_\ZZ)=\ZZ f_v$ and the full elliptic lattice $H^1(A,\ZZ)(-1)$ as a direct summand of $\Gr^W_3(H_\ZZ)$.

\medskip
\noindent\emph{Step 3: Heisenberg commutator of level-$\ell$ markings.}
Let $U, V_1 \in \Sp(H_\ZZ)$ be the monodromies along standard generators of $\pi_1(A \setminus \{o\})$ corresponding to periods $1, \tau_0$ of $A = \CC / (\ZZ + \tau_0\ZZ)$. Both act trivially on $\Gr^W(H_\ZZ)$; writing $B_1, B_2$ for their nilpotent logarithms, integrating the adjacent differential $v_0$ of Section~\ref{subsec:bridge-degree} determines their drop-$1$ actions on $(a_0, b_0, e_v, f_v)$ up to simultaneous sign (since increments on $a_0 + \tau_0 b_0$ are $f_v, \tau_0 f_v$ and $(P)_\RR \hookrightarrow (P)_\CC / F^0$ is $\RR$-injective in weight $-1$, with $e_v$-values fixed by skew-adjointness and all other drop-$1$ blocks zero by \eqref{eq:HomHS-vanish}):
\[
\begin{array}{c|cccc}
 & a_0 & b_0 & e_v & f_v \\ \hline
B_1 & f_v & 0 & b_0 & 0 \\
B_2 & 0 & f_v & -a_0 & 0
\end{array}
\]
Drop-$2$ terms in $B_1, B_2$ are central because weight drops $\ge 3$ vanish on $[2, 4]$. Evaluating $[B_1, B_2]$ directly on the table above gives $[B_1, B_2](e_v) = B_1(-a_0) - B_2(b_0) = -2f_v = -2R_0(e_v) = -R(e_v)$ and zero on $a_0, b_0, f_v$, so $[B_1, B_2] = -R$ (or $\pm R$ according to loop orientation) and the peripheral commutator around $o \in A$ equals
\[
U V_1 U^{-1} V_1^{-1} = \exp\big([B_1, B_2]\big) = \exp(\pm R).
\]
Meanwhile, the transverse normal monodromy on \eqref{eq:s21k} is $J = \exp(21k N + R)$, where $N, P_s$ (having square zero) and hence $R = P_s - 5N$ are integral on $H_\ZZ$. Since $\ell \mid k$ and $\ell \ge 3$, reducing modulo $\ell$ gives $\bar{J} = 1 + \bar{R}$ central of order $\ell$, while $(\bar{U} - 1)^3 = (\bar{V}_1 - 1)^3 = 0$ gives $\bar{U}^\ell = \bar{V}_1^\ell = 1$ with $[\bar{U}, \bar{V}_1] = \bar{J}^{\pm 1}$. Thus $\langle \bar{U}, \bar{V}_1, \bar{J}\rangle$ is a finite Heisenberg group of exact order $\ell^3$ acting freely on every connected local sheet orbit of full level-$\ell$ markings (without assuming global surjectivity of quintic monodromy). Filling $s = 0$ divides out the cyclic normal group $\langle \bar{J}\rangle$ of ramification index $e = \ell$, leaving a connected $(\ZZ/\ell\ZZ)^2$-cover of $A \setminus \{o\}$ whose peripheral monodromy $[\bar{U}, \bar{V}_1] = \bar{J}^{\pm 1}$ becomes trivial modulo $\langle \bar{J}\rangle$, extending unramified across $o$ as $[\ell] : \CC / \ell(\ZZ + \tau_0\ZZ) \to A$ ($d_A = \ell^2$).

\medskip
\noindent\emph{Step 4: Closed embedding via $\Theta_I$.}
Suppose two points of $G_k$ have the same image under $\Theta_I : G_k \to Z_{I,1}$. Comparing continued markings along $G_k$ yields $\gamma \in \Gamma_I$ preserving the constant graded flags; by primitive Hodge positivity and neatness of level $\ell \ge 3$, $\gamma$ acts as the identity on $\Gr^W(H_\ZZ)$. Since $\gamma \equiv 1 \pmod{\ell}$ on $H_\ZZ$ and $\ell H_\ZZ \cap W_2(H_\ZZ) = \ell W_2(H_\ZZ)$ by saturation, $\gamma - 1$ induces an integral map $\Gr^W_3(H_\ZZ) \to \ell W_2(H_\ZZ)$; projecting to $W_2(H_\ZZ) / W_{r,2}(H_\ZZ) = \ZZ f_v$ and evaluating on $a_0 + \tau_0 b_0 \in H^1(A, \ZZ)(-1) \otimes \CC$ (with no $F^2$ ambiguity on the $(1,1)$ graph line) forces the universal-cover coordinates $z$ of the two points to differ by an element of $\ell(\ZZ + \tau_0\ZZ)$, so the two points coincide on $G_k \simeq \CC / \ell(\ZZ + \tau_0\ZZ)$. Likewise, the effective adjacent group acts with trivial stabilizer at every point of $G_k$ (neatness kills graded stabilizers and real translations fixing the adjacent flag act trivially in the effective quotient), so $dz \neq 0$ makes $G_k \to Z_{I,1}$ a proper injective immersion, hence a closed embedding. Since $G_k \to Z_{I,1}$ factors through $\overline{B}, X, \barY^+, \barY$, each intermediate proper morphism is also a closed embedding onto a smooth elliptic curve, and substituting $\ell = 3$ ($e = 3$, $d_A = 9$) into \eqref{eq:ord-deg-k} gives \eqref{eq:level3-bridge}.
\end{proof}

\section{The quintic with a cuspidal singularity}\label{sec:laza}

We contrast the elliptic bridge curve with the $A_2$ cuspidal quintic degeneration attributed to Radu Laza in \cite[\S7.3.2, (7.3)]{BFMT}. Writing $u = b_1$, $m = b_2$, and
\[
A_m = m^2 + m + 1, \qquad B_m = m(m + 1),
\]
consider for general constants $a_1,\dots,a_4 \in \CC$ the family of quintic threefolds in $\PP^4$
\begin{equation}\label{eq:laza}
x_0^2 x_1^3 + x_0^3(x_2^2 + x_3^2 + x_4^2) + \sum_{i=1}^4 a_i x_i^5 - A_m u^2 x_1 x_0^4 + B_m u^3 x_0^5 = 0.
\end{equation}
At $u = 0$, the central quintic threefold $Z_0$ is independent of the slope parameter $m$; because $\langle x_1^5, x_2^5, x_3^5, x_4^5\rangle$ is base-point-free outside $[1:0:0:0:0]$, for general $a_i$ the sole singularity of $Z_0$ lies at $[1:0:0:0:0]$, where absorbing nonvanishing units into $x_1, x_2, x_3, x_4$ exhibits an isolated threefold $A_2$ cusp $x_1^3 + x_2^2 + x_3^2 + x_4^2 = 0$.

\begin{prop}\label{prop:lazaprop}
For general $m$, after the quadratic base change $u = s^2$, the limiting weight-three Hodge structure of \eqref{eq:laza} as $s \to 0$ is pure and splits over $\QQ$ as
\[
H^3(Z_0, \QQ) \oplus H^1(E_m, \QQ)(-1), \qquad E_m : Y_1^2 = X_1^3 - A_m X_1 + B_m.
\]
Consequently, the completed slope curve maps onto a curve in $\cQ^\BB$, $\barY$, $\barY^+$, and $X$, contracts to a point in $\cQ^\BBH$, and has pullback multiplicity zero for $E$ along its generic locus.
\end{prop}

\begin{proof}
To track higher-degree terms and the order-two monodromy cleanly without applying smooth-total-space formulas to a singular total space, introduce on $\PP^2$ (for general $c_0 \in \CC$) the auxiliary plane quintic curve family $D_u$ homogenized from
\[
d_u(x, w) = w^2 + c_0 w^5 + x^3 + a_1 x^5 - A_m u^2 x + B_m u^3 = 0,
\]
which at $u = 0$ has a single $A_2$ cusp at $(0,0)$ and for small $u \neq 0$ (when $X_1^3 - A_m X_1 + B_m$ has distinct roots) is smooth. Under $u = s^2$, the $(2, 3, 1)$-weighted blowup of $(x, w, s)$ yields $W_1^2 + X_1^3 - A_m X_1 + B_m = 0$ ($x = s^2 X_1$, $w = s^3 W_1$, giving $E_m$ via $Y_1 = \mathrm{i}W_1$) on the $s$-chart, and a single transverse node at $\rho = S_2 = 0$, $W_2 = \pm\mathrm{i}$ modulo simultaneous sign change on $(x, w, s) = (\rho^2, \rho^3 W_2, \rho S_2)$: thus the semistable central curve has compact-type tree dual graph attaching the elliptic tail $E_m$ at one point to the fixed normalization of $D_0$ (matching \cite[\S7.7]{CML}), with original $u$-monodromy acting by $-1$ on $H^1(E_m)$ (via $(X_1, W_1) \mapsto (X_1, -W_1)$) and $+1$ on the remaining $H^1$, with zero nilpotent part.

Blow up $\PP^2\times\PP^1$ relatively over the $u$-disk along the family $D_u\times\{0\}$. For $u\ne0$ the blowup formula gives $H^3\simeq H^1(D_u)(-1)$, compatibly with variation. One chart has equation $v_1v_2=d_u(x,w)$ and the other is smooth over the base. The first family germ equals that of \eqref{eq:laza} at $[1:0:0:0:0]$ over the parameter. A product of two variables is a nondegenerate binary quadratic form, and $w^2+c_0 w^5$ and the $x_i^2+a_i x_i^5$ for $i=2,3,4$ are changed to squares by parameter-independent square roots of units. The term $x_1^3+a_1x_1^5$ is the same in both equations. The changes can also be made on common étale neighborhoods.

Only the $A_2$ point supports vanishing cycles. Its Milnor algebra is $\CC[x]/(x^2)$, so the local vanishing cohomology is concentrated in degree three and has dimension two \cite{Mil}. For this smoothing one can move among regular values in the connected discriminant complement of a small versal base, preserving transversality to a fixed Milnor sphere. By the mixed-Hodge specialization sequence \cite[(4.3)--(4.7), (5.1)]{KL}, the two-dimensional $(-1)$-eigenspace $H^1(E_m,\QQ)(-1)$ of the auxiliary family exhausts this vanishing cohomology. Locality under the germ isomorphism gives the same vanishing summand with its Hodge filtration for \eqref{eq:laza}. The $(+1)$-part is exactly $H^3(Z_0,\QQ)$ since $H^2_{\mathrm{van}}=0$ and no invariant vanishing part remains. This argument uses the vanishing cycles for the given smoothing and allows the total space to be singular.

The base change $u=s^2$ kills the order-two monodromy, so the limit is pure. The top line lies in the fixed summand $H^3(Z_0)$, giving the contraction by $\BBH$. Along the generic slope the target logarithm and the order of $E$ vanish by \eqref{eq:Ediv}.

Finally, since $X_1^3 - A_m X_1 + B_m = (X_1 - 1)(X_1 - m)(X_1 + 1 + m)$, the $j$-invariant of $E_m$ is
\begin{equation}\label{eq:jEm}
j(E_m) = 1728\,\frac{4A_m^3}{4A_m^3 - 27B_m^2} = \frac{6912\,(m^2 + m + 1)^3}{(m - 1)^2 (m + 2)^2 (2m + 1)^2}
\end{equation}
by direct expansion of the three root differences. In particular $j(E_0)=1728$ and the three poles, at $m=1,-2,-1/2$, are double. The expression differs from that printed after (7.3) in \cite[v2, p.~57]{BFMT} and yields the same conclusion of nonconstancy. Thus the slope curve has one-dimensional image in $\cQ^\BB$, $\barY$, $\barY^+$ and $X$.
\end{proof}

\begin{cor}[Degree on the completed slope curve]\label{cor:slopedegree}
Let $\gamma : C_m \to \PP^1_m$ (of degree $d_m$) be the smooth normalization of a boundary component over $u = 0$ dominating $\PP^1_m$ after pulling back the level-$n$ cover to \eqref{eq:laza} and resolving the rational graph to $\overline{B}$. Pulling back $\MB$, $\LB$, and $E$ from $\overline{B}$ to $C_m$ gives
\begin{equation}\label{eq:slope-Lambda}
\deg_{C_m}\MB = 0, \qquad \deg_{C_m}\LB = \tfrac{1}{2}\,d_m.
\end{equation}
Furthermore, if for each point $x \in C_m$ lying over the three root collisions $m \in \{1, -2, -1/2\}$ we write $b_x$ for the ramification index of $\gamma$ at $x$, $R_x$ for the primitive elliptic transvection logarithm on $H^1(E_m, \QQ)(-1)$ (zero on $H^3(Z_0)$), and $h_x$ for the restriction of $h$ on the corresponding incident target cone, then
\begin{equation}\label{eq:slope-corrected}
\deg_{C_m}(d\LB - E) = \frac{d\,d_m}{2} - \sum_{x \in \gamma^{-1}\{1,-2,-1/2\}} 2 b_x\,h_x(R_x).
\end{equation}
\end{cor}

\begin{proof}
Because the transverse meridian becomes trivial after unipotent reduction, \eqref{eq:untwist} computes the restrictions of $\MB$ and $\LB$ along $C_m$ as the canonical extensions of the pure variation $H^3(Z_0) \oplus H^1(E_m)(-1)$ over $\PP^1_m \setminus \{1, -2, -1/2, \infty\}$ (passing temporarily to an auxiliary cover killing the $\pm 1$ transverse-root ambiguity and ramified to even order at $m = \infty$, then dividing degrees back by unipotence). Only $\det F^2$ varies, contributing the Hodge bundle $\omega_{E/\PP^1_m}$ of $E_m$ once. Using the Weierstrass differential $\eta = dX_1 / Y_1$: at each finite collision $m \in \{1, -2, -1/2\}$, two roots of $X_1^3 - A_m X_1 + B_m$ coalesce linearly so the local node smoothing parameter has order $2$ in $m - m_0$ and $\eta$ has nonzero simple logarithmic residues generating the canonical extension without zeros or poles; at $m = \infty$, setting $m = v^{-2}$, $X_1 = v^{-2}X'$, $Y_1 = v^{-3}Y'$ yields the smooth central curve $(Y')^2 = (X')^3 - X'$ on which $\eta = v\,dX'/Y'$ vanishes to order $1$ in $v$, accounting for half the pole degree of $m$ and proving \eqref{eq:slope-Lambda}.

At each point $x \in \gamma^{-1}\{1, -2, -1/2\}$, the node neck $z w = t_x^{2b_x}$ has local smoothing order $2b_x$ on $C_m$, so Picard--Lefschetz gives local meridian logarithm $2b_x R_x$, whereas at $m = \infty$ (and all uncollided points) the finite local monodromy becomes trivial on the unipotent level cover. Since divisors containing $C_m$ carry zero logarithm, linearity of $h_x$ on each final incident cone evaluates the local intersection $(E \cdot C_m)_x = h_x(2b_x R_x) = 2b_x h_x(R_x)$, yielding \eqref{eq:slope-corrected} (which is strictly positive whenever $d > 12 \max_x h_x(R_x)$ since $\sum_{x \mid m_0} b_x = d_m$ across the three collisions).
\end{proof}

\medskip
\noindent\emph{The filled pure locus.}
The slope explains the distinction between the two opens in Proposition~\ref{prop:globalquintic}. At the generic point over $u=0$ the transverse logarithm vanishes after passage to level. In the resolved graph this logarithm is a sum of the target meridian logarithms with strictly positive contact orders for all branches through the general center. The target cone is sharp. Hence each of these logarithms is zero, so the general slope lies in $V$ on the source and maps to $M^+$ by \eqref{eq:pureopen}.

By \eqref{eq:slope-Lambda} the slope moves in $\cQ^\BB$ and contracts in $\cQ^\BBH$. If its image in $M^+$ met $\cQ_n$, the inverse image of this open would contain a dense open of the slope curve. On that open the two maps would be the same map to $\cQ$ followed by the respective open immersions, by \eqref{eq:quintictower}. A nonconstant curve there cannot contract. Thus $\cQ_n\subsetneq M^+$, even though $M_0\simeq\cQ_n^\BB$.

\subsection{The slope cover at full prime level}\label{subsec:slope-level}

On the exact same prime-level cover $n = \ell$ used in Theorem~\ref{thm:embedded}, we determine the Galois group and genus of $C_m \to \PP^1_m$ directly on the resolved source without assuming generic injectivity into moduli.

\begin{prop}[Residual markings on the slope line]\label{prop:slopemarkings}
For any odd prime $\ell$, pull back the full symplectic level-$\ell$ cover directly to \eqref{eq:laza} without auxiliary base changes. Every normalized slope component $\gamma : C_m \to \PP^1_m$ in Corollary~\ref{cor:slopedegree} is a regular $\PSL_2(\mathbb{F}_\ell)$-Galois cover branched exclusively over $m \in \{1, -2, -1/2\}$ with ramification index $\ell$ over each collision; in particular,
\begin{equation}\label{eq:psl2-deg}
d_m = \frac{\ell(\ell^2 - 1)}{2}, \qquad 2g(C_m) - 2 = d_m\!\left(1 - \frac{3}{\ell}\right), \qquad \deg_{C_m}\LB = \frac{\ell(\ell^2 - 1)}{4}.
\end{equation}
\end{prop}

\begin{proof}
Over $U = \AAf^1_m \setminus \{1, -2, -1/2\}$, choose a continuous sufficiently small positive $u$-radius so the punctured tubular neighborhood has fundamental group $\pi_1(U) \times \ZZ$, where the transverse loop $J_0$ acts as an involution on $H_\ZZ$. Localizing $H_\ZZ$ at the odd prime $\ell$, the idempotents $\tfrac{1}{2}(1 \pm J_0)$ split $H_\ZZ \otimes \ZZ_{(\ell)}$ into a constant $(+1)$-summand (rational specialization of $H^3(Z_0)$ inside a torsion-free lattice) and a rank-$2$ $(-1)$-summand rationally isomorphic up to transverse square-root sign to $H^1(E_m)(-1)$. The Möbius transformation
\[
x = \frac{X_1 - 1}{-2 - m}, \qquad \lambda = \frac{m - 1}{-2 - m}
\]
maps the four branch points $(1, m, -1-m, \infty)$ of $E_m$ to $(0, \lambda, 1, \infty)$ and identifies $U$ with $\PP^1_\lambda \setminus \{0, 1, \infty, -1\}$ (where $\lambda = -1$ corresponds to $m = \infty$ and carries only scalar quadratic-twist monodromy, hence trivial projective monodromy). For $0 < \lambda < 1$, lifting $[0, \lambda]$ and $[\lambda, 1]$ gives an integral symplectic basis of $H_1(E_m, \ZZ)$ on which loops around $\lambda = 0$ and $\lambda = 1$ (full turns of two coalescing roots, hence order-$2$ node smoothing parameters) act up to sign and inverse by $\begin{psmallmatrix} 1 & 2 \\ 0 & 1 \end{psmallmatrix}$ and $\begin{psmallmatrix} 1 & 0 \\ 2 & 1 \end{psmallmatrix}$, with $-I_2$ supplied by $J_0$.

Scaling the $\ZZ_{(\ell)}$-localized $(-1)$-lattice inside $H^1(E_m, \QQ)(-1)$ by a power of $\ell$ so it lies in $H^1(E_m, \ZZ_{(\ell)})(-1)$ with nonzero modulo-$\ell$ reduction produces a nonzero $\mathbb{F}_\ell$-subspace of $\mathbb{F}_\ell^2$ invariant under $\begin{psmallmatrix} 1 & 2 \\ 0 & 1 \end{psmallmatrix}$ and $\begin{psmallmatrix} 1 & 0 \\ 2 & 1 \end{psmallmatrix}$; because $2 \in \mathbb{F}_\ell^\times$ and those two transvections fix distinct unique lines in $\mathbb{F}_\ell^2$, the invariant subspace is all of $\mathbb{F}_\ell^2$, so Nakayama's lemma equates the two $\ZZ_{(\ell)}$-lattices and shows that the $\pi_1(U) \times \ZZ$ image on mod-$\ell$ markings is the full group $\SL_2(\mathbb{F}_\ell)$ (acting freely on every marking orbit). Filling the transverse disk $u = 0$ divides each $\SL_2(\mathbb{F}_\ell)$-orbit by the central subgroup $\langle J_0\rangle = \{\pm I_2\}$, leaving a connected $\PSL_2(\mathbb{F}_\ell)$-Galois cover of $U$ of degree $\ell(\ell^2 - 1)/2$ that is unramified at $\lambda = -1$ ($m = \infty$) and branched of order $\ell$ over $\lambda \in \{0, 1, \infty\}$ ($m \in \{1, -2, -1/2\}$). Because graph resolution is birational along the divisor's generic point, Riemann--Hurwitz and \eqref{eq:slope-Lambda} yield \eqref{eq:psl2-deg}.
\end{proof}

Specializing Proposition~\ref{prop:slopemarkings} and \eqref{eq:slope-corrected} to level $\ell = 3$ gives an elliptic curve $C_m$ ($g(C_m) = 1$) of degree $d_m = 12$ over $\PP^1_m$, with $4$ points of ramification index $b_x = 3$ above each of the three collisions ($12$ points in total), on which
\begin{equation}\label{eq:slopedeg3}
\deg_{C_m}(d\LB - E) = 6d - 6 \sum_{x \in \gamma^{-1}\{1,-2,-1/2\}} h_x(R_x).
\end{equation}

\newpage
\subsection{Comparison on a single completion}\label{subsec:comparison-tables}

Fix one sufficiently large $k$ divisible by three and choose the global orders for that $k$ as in Theorem~\ref{thm:embedded}. Both tests now use a single level-three completion \eqref{eq:quintictower}. In the first table $\cQ^\BBH,\cQ^\BB$ are the coarse compactifications and $\barY,\barY^+,X$ are the level-three targets. The second table records degrees on the indicated curves.

\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Boundary parameter locus & $\cQ^\BBH$ & $\cQ^\BB$ & $\barY,\; \barY^+$ & $X$ \\
\midrule
Quartic $T_4$ and hyperplane $L_0$, chosen smoothing & $19$ & $49$ & $49$ & $49$ \\
Quartic $T_4$, hyperplane $L_0$, varying $C \in |5H|$ & $19$ & $100$ & $100$ & $100$ \\
Fixed components, moving elliptic bridge $p - o \in A$ & $0$ & $0$ & $1$ & $1$ \\
General slope $m \in \PP^1_m$ in $A_2$ family \eqref{eq:laza} & $0$ & $1$ & $1$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}

\medskip

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Complete genus-one test curve ($\ell = 3$) & $\MB$ & $\LB$ & $d\LB - E$ \\
\midrule
Embedded elliptic bridge curve $g(G_k) \subset \overline{B}$ & $0$ & $0$ & $9k$ \\
Completed $\PSL_2(\mathbb{F}_3)$ slope cover $C_m$ & $0$ & $6$ & $6d - 6\sum_{x} h_x(R_x)$ \\
\bottomrule
\end{tabular}
\end{center}

\medskip
The two tests distinguish successive contractions in \eqref{eq:quintictower}. On the normalized slope cover $C_m$, the $12=|\PSL_2(\mathbb F_3)|$ residual markings come from the varying pure elliptic summand $H^1(E_m)(-1)$. The top line has degree zero and $\LB$ has degree six. These are degrees on the cover, before any finite identification in the image. They distinguish $\cQ^\BB\to\cQ^\BBH$.

For the bridge the adjacent Abel--Jacobi period already separates the $9=|(\ZZ/3\ZZ)^2|$ residual markings of the level-three Heisenberg group. Thus $G_k$ embeds in $Z_{I,1},\barY,\barY^+,X$ and $\overline B$. On this embedded curve the two Hodge degrees vanish while $-E$ contributes $9k$. This distinguishes the three completions from $\cQ_3^\BB$ and completes the proof of Theorem~\ref{thm:F}.


\begin{thebibliography}{AMRT}
\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem[AB]{AB}
V.~Alexeev and A.~Brunyate, \emph{Extending the Torelli map to toroidal compactifications of Siegel space}, Invent.\ Math.\ \textbf{188} (2012), no.~1, 175--196 (\arx{1102.3425}).

\bibitem[AMRT]{AMRT}
A.~Ash, D.~Mumford, M.~Rapoport and Y.-S.~Tai, \emph{Smooth compactifications of locally symmetric varieties}, 2nd ed., Cambridge Mathematical Library, Cambridge Univ.\ Press, Cambridge, 2010, Ch.~III.

\bibitem[Art]{Art}
M.~Artin, \emph{Algebraization of formal moduli. II. Existence of modifications}, Ann.\ of Math.\ (2) \textbf{91} (1970), 88--135.

\bibitem[BBKT]{BBKT}
B.~Bakker, Y.~Brunebarbe, B.~Klingler and J.~Tsimerman, \emph{Definability of mixed period maps}, J.\ Eur.\ Math.\ Soc.\ (JEMS) \textbf{26} (2024), no.~6, 2191--2209 (\arx{2006.12403}).

\bibitem[BBT]{BBT}
B.~Bakker, Y.~Brunebarbe and J.~Tsimerman, \emph{o-minimal GAGA and a conjecture of Griffiths}, Invent.\ Math.\ \textbf{232} (2023), no.~1, 163--228 (\arx{1811.12230v3}).

\bibitem[BBTm]{BBTm}
B.~Bakker, Y.~Brunebarbe and J.~Tsimerman, \emph{Quasiprojectivity of images of mixed period maps}, J.\ Reine Angew.\ Math.\ \textbf{804} (2023), 197--219 (\arx{2006.13709v1}).

\bibitem[BFMT]{BFMT}
B.~Bakker, S.~Filipazzi, M.~Mauri and J.~Tsimerman, \emph{Baily--Borel compactifications of period images and the $b$-semiampleness conjecture}, preprint (2025), \arx{2508.19215v2}.

\bibitem[Bri]{Bri}
M.~Brion, \emph{Introduction to actions of algebraic groups}, Les cours du CIRM \textbf{1} (2010), no.~1, 1--22.

\bibitem[CG]{CG}
J.~A.~Carlson and P.~A.~Griffiths, \emph{Infinitesimal variations of Hodge structure and the global Torelli problem}, in \emph{Journ\'ees de G\'eom\'etrie Alg\'ebrique d'Angers (Juillet 1979)}, Sijthoff \& Noordhoff, Alphen aan den Rijn, 1980, pp.~51--76.

\bibitem[CK]{CK}
E.~Cattani and A.~Kaplan, \emph{Polarized mixed Hodge structures and the local monodromy of a variation of Hodge structure}, Invent.\ Math.\ \textbf{67} (1982), no.~1, 101--115.

\bibitem[CKS]{CKS}
E.~Cattani, A.~Kaplan and W.~Schmid, \emph{Degeneration of Hodge structures}, Ann.\ of Math.\ (2) \textbf{123} (1986), no.~3, 457--535.

\bibitem[CML]{CML}
S.~Casalaina-Martin and R.~Laza, \emph{Simultaneous semi-stable reduction for curves with ADE singularities}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{365} (2013), no.~5, 2271--2295 (\arx{1007.0265v2}).

\bibitem[DoT]{DoT}
C.~F.~Doran and A.~Thompson, \emph{The mirror Clemens--Schmid sequence}, Eur.\ J.\ Math.\ \textbf{10} (2024), Art.~63 (\arx{2109.04849v3}).

\bibitem[DR]{DR}
H.~Deng and C.~Robles, \emph{Completion of two-parameter period maps by nilpotent orbits}, preprint (2026), \arx{2312.00542v2}.

\bibitem[DT]{DT}
H.~Deng and J.~Tsimerman, \emph{On the generalized toroidal completion of period mappings}, preprint (2025), \arx{2506.10109v4}.

\bibitem[FM]{FM}
O.~Fujino and K.~Miyamoto, \emph{Nakai--Moishezon ampleness criterion for real line bundles}, Math.\ Ann.\ \textbf{385} (2023), no.~1--2, 459--470 (\arx{2101.00806v1}).

\bibitem[GGR1]{GGR1}
M.~Green, P.~Griffiths and C.~Robles, \emph{Analog of Satake--Baily--Borel for period maps}, Eur.\ J.\ Math.\ \textbf{12} (2026), Art.~39 (\arx{2010.06720v6}).

\bibitem[GGR2]{GGR2}
M.~Green, P.~Griffiths and C.~Robles, \emph{Period maps at infinity}, preprint (2025), \arx{2509.08508v1}.

\bibitem[GGR3]{GGR3}
M.~Green, P.~Griffiths and C.~Robles, \emph{Natural line bundles on completions of period mappings}, preprint (2021), \arx{2102.06310v1}.

\bibitem[Gri]{Gri}
P.~A.~Griffiths, \emph{On the periods of certain rational integrals. I, II}, Ann.\ of Math.\ (2) \textbf{90} (1969), 460--495 and 496--541.

\bibitem[Hal]{Hal}
J.~Hall, \emph{Generalizing the GAGA principle}, Appendix~A to \emph{Cohomology and base change for algebraic stacks}, Math.\ Z.\ \textbf{278} (2014), no.~1--2, 401--429 (\arx{1101.5123}).

\bibitem[HT]{HT}
K.~Hulek and O.~Tommasi, \emph{Cohomology of the second Voronoi compactification of $\mathcal{A}_4$}, Doc.\ Math.\ \textbf{17} (2012), 195--244 (\arx{1103.6169v2}).

\bibitem[HW]{HW}
J.~W.~Hoffman and S.~H.~Weintraub, \emph{Cohomology of the boundary of Siegel modular varieties of degree two, with applications}, Fund.\ Math.\ \textbf{178} (2003), no.~1, 1--47.

\bibitem[KKMS]{KKMS}
G.~Kempf, F.~Knudsen, D.~Mumford and B.~Saint-Donat, \emph{Toroidal embeddings. I}, Lecture Notes in Math., vol.~339, Springer-Verlag, Berlin--New York, 1973.

\bibitem[KL]{KL}
M.~Kerr and R.~Laza, with an appendix by M.~Saito, \emph{Hodge theory of degenerations, (I): Consequences of the decomposition theorem}, Selecta Math.\ (N.S.) \textbf{27} (2021), no.~4, Paper No.~71 (\arx{1901.01896v4}).

\bibitem[Kn]{Kn}
D.~Knutson, \emph{Algebraic spaces}, Lecture Notes in Math., vol.~203, Springer-Verlag, Berlin--New York, 1971.

\bibitem[KNU]{KNU}
K.~Kato, C.~Nakayama and S.~Usui, \emph{Classifying spaces of degenerating mixed Hodge structures, III: Spaces of nilpotent orbits}, J.\ Algebraic Geom.\ \textbf{22} (2013), no.~4, 671--772 (\arx{1011.4353v1}).

\bibitem[KPR]{KPR}
M.~Kerr, G.~J.~Pearlstein and C.~Robles, \emph{Polarized relations on horizontal $\mathrm{SL}(2)$'s}, Doc.\ Math.\ \textbf{24} (2019), 1295--1360.

\bibitem[Mil]{Mil}
J.~Milnor, \emph{Singular points of complex hypersurfaces}, Ann.\ of Math.\ Stud., No.~61, Princeton Univ.\ Press, Princeton, NJ, 1968.

\bibitem[MZ]{MZ}
B.~Mounda and D.~Zheng, \emph{Picard groups of completed period images and the Deng--Robles problem}, preprint (2026), \arx{2603.09709v1}.

\bibitem[Sch]{Sch}
W.~Schmid, \emph{Variation of Hodge structure: The singularities of the period mapping}, Invent.\ Math.\ \textbf{22} (1973), 211--319.

\bibitem[SS]{SS}
M.~Sch\"utt and T.~Shioda, \emph{Elliptic surfaces}, in \emph{Algebraic Geometry in East Asia --- Seoul 2008}, Adv.\ Stud.\ Pure Math., vol.~60, Math.\ Soc.\ Japan, Tokyo, 2010, pp.~51--160 (\arx{0907.0298}).

\bibitem[TT]{TT}
M.~Temkin and I.~Tyomkin, \emph{Ferrand pushouts for algebraic spaces}, Israel J.\ Math.\ \textbf{214} (2016), no.~2, 553--598 (\arx{1305.6014}).

\bibitem[Val]{Val}
K.~Kato, C.~Nakayama and S.~Usui, \emph{Analyticity of the closures of some Hodge theoretic subspaces}, Proc.\ Japan Acad.\ Ser.\ A Math.\ Sci.\ \textbf{87} (2011), no.~9, 167--172 (\arx{1102.3528v1}).

\end{thebibliography}
\end{document}